\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype,needspace}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext}
\usepackage{newtxmath}
\hypersetup{pdftitle={Vershik’s partition function for Young diagrams},pdfauthor={Zirun Nie},pdflang={en}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries Vershik’s partition function for Young diagrams\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 2.1, 1 January 2027
\end{center}

\noindent\textbf{Abstract.}
We prove Vershik’s 1987 conjecture on the existence of the free
energy of normalized symmetric-group degrees for every power
$\beta>0$. We also prove Nwabuisi’s conjecture on the gap between
the largest degree and the degree obtained by single-threshold
rounding. The logarithmic gap has order $(\log n)^4$ and is
asymptotic to the correction to the maximal log degree.
The free energy jumps at zero, with right-hand expansion
\[
 F(\beta)=\frac{4}{\pi}\operatorname{Si}(\pi)
       -\frac{4}{\pi^2}\,\beta\log(1/\beta)-C_*\beta+o(\beta)
\]
for an explicit constant $C_*$. It is continuously differentiable
and locally strongly convex on $(0,\infty)$. Our variational
formula gives almost-sure convergence of the normalized log degree,
joint large deviations of the empirical boundary and extreme parts,
and a spin free energy of $F(\beta)/\sqrt2$. We extend the
positive correction of order $(\log n)^4$ for the maximal log
degree, known for ordinary representations from the work of Luo,
Song and Xiong, to spin representations.

\section{The free energy and its jump at zero}

Let $f^\lambda$ be the degree of the irreducible complex
representation of $\mathfrak S_n$ indexed by $\lambda\vdash n$.
For $\beta\ge0$ put
\[
 Z_n(\beta)=\sum_{\lambda\vdash n}
            \left(\frac{f^\lambda}{\sqrt{n!}}\right)^\beta,
 \qquad
 F_n(\beta)=n^{-1/2}\log Z_n(\beta).
\]
Vershik \cite[p.~20, equations (1)--(3)]{V} conjectured that
$F_n(\beta)$ has a finite limit for every $\beta>0$. On p.~24
he also asked about continuity of the limit at zero.
The classical values at $0,1,2$ are respectively $\pi\sqrt{2/3}$,
$1$ and $0$, by the partition asymptotic, the enumeration of
involutions and the dimension of the regular representation.
In the appendix to \cite[p.~27]{V}, numerical data at small
positive powers suggested continuity at zero. The two limits in
rank and power turn out to give different answers.

The largest degree poses a related question at the opposite
end of the parameter range. Nwabuisi \cite[\S7.2]{Nwa}
conjectured that the degree obtained by rounding a smooth
boundary falls short of the maximum by a factor tending to
infinity. Write $M_n=\max_{\lambda\vdash n} f^\lambda$,
$\lambda_{\rm rnd}$ for that rounding partition, and $d_*$
for the limiting constant of \cite[Theorem~1]{Nwa}.
We prove
\begin{align*}
  \log M_n-\log f^{\lambda_{\rm rnd}} &\asymp (\log n)^4,\\
  \log M_n-\tfrac12\log(n!)+d_*\sqrt n &\asymp (\log n)^4.
\end{align*}
In fact the ratio of the first quantity to the second is
$1+O(1/\log n)$. This follows from Theorems~\ref{th:ground},
\ref{th:quartic} and \ref{th:threshold-cost}.

Luo, Song and Xiong \cite[Theorems~1.1 and~1.2]{LSX} previously
proved the second estimate for ordinary degrees and obtained an
expansion through order $(\log n)^3$. Their comparison uses a
common random phase for the unperturbed profile
\cite[\S\S2.1 and~3]{LSX}. For the first estimate we need
control at the particular threshold that gives exactly $n$ boxes.
Combining that control with their expansion gives the first two
terms of the rounding loss in Corollary~\ref{cor:rounding-gap}.
We give a common proof of the order bounds for ordinary degrees
and for the weighted spin problem in Section~\ref{sec:spin}.

At the center, alternating the boundary steps fills exactly half
of every interval of even length. This saves order $(\log n)^2$
in the logarithmic cost. At density $u/q$ the same principle
favors intervals whose lengths are multiples of $q$. We perturb
the reference density on a geometric sequence of scales about
each of many rational densities. Summing over these scales
and then over the reduced fractions gives two more logarithms.
For a single threshold we find a smaller correction,
$O((\log n)^3)$, by comparing the rounding phases to complete
rational grids at the discontinuities of the interval cost.

\begin{theorem}\label{th:main}
For every $\beta>0$ there is a finite $F(\beta)$ with
\[
 F_n(\beta)=F(\beta)+O_\beta(n^{-1/4}\log^3 n).
\]
The error is uniform on compact subintervals of $(0,\infty)$.
The function $F$ is continuously differentiable and strongly convex
on each such interval. Writing $\operatorname{Si}(x)=\int_0^x\sin(u)\,du/u$, one has
\begin{equation}\label{eq:jump}
 F(\beta)=\frac{4\operatorname{Si}(\pi)}{\pi}
  -\frac4{\pi^2}\beta\log(1/\beta)+O(\beta)
       \qquad(\beta\downarrow0).
\end{equation}
In particular $F(0+)<F(0)=\pi\sqrt{2/3}$.
\end{theorem}

The right limit is the entropy of binary strings with the local
density of the Plancherel limit shape. To see why it arises,
consider an interval of $h$ consecutive boundary steps at density
$p$. Independent steps have count variance $hp(1-p)$.
The logarithmic hook interaction charges this variance with a
weight asymptotic to $h^{-2}$. The total charge diverges.
For small $\beta$ we preserve essentially the entropy of independent
steps up to lengths $1/\beta$ and control the counts beyond that
scale. This produces the logarithm in \eqref{eq:jump}.
Theorem~\ref{th:linear} evaluates the next term by comparing
the long interval counts with a Gaussian process.

\subsection{A variational formula and finite approximations}

Put $\Omega=\{0,1\}^{\mathbb Z}$ with the product topology and
write $S$ for the left shift. Let $\mathcal M_p$ consist of the
stationary laws $\sigma$ on $\Omega$ with $\mathbb E_\sigma\eta_0=p$.
For $\sigma\in\mathcal M_p$ let $H_m(\sigma)$ denote the Shannon
entropy of the first $m$ coordinates, in natural units, and set
\[
 h(\sigma)=\inf_{m\ge1}\frac{H_m(\sigma)}m,\quad
 v_j(\sigma)=\mathbb E_\sigma
       \left(\sum_{i=0}^{j-1}(\eta_i-p)\right)^2,\quad
 c_j=-\log(1-j^{-2})\quad(j\ge2).
\]
The entropy rate is the limit of $H_m/m$ by subadditivity.
Write $E(\sigma)=\sum_{j\ge2}c_jv_j(\sigma)$ and define
\begin{align}
 P_\beta(p)&=\max_{\sigma\in\mathcal M_p}
                \{h(\sigma)-\tfrac{\beta}{2}E(\sigma)\},
                    \label{eq:P}\\
 P_{\beta,m}(p)&=\max_{\sigma\in\mathcal M_p}
    \left\{h(\sigma)-
       \frac{\beta}{2}\sum_{j=2}^m c_jv_j(\sigma)\right\}.
                    \label{eq:Pm}
\end{align}
The latter is a finite concave maximization over probabilities of
$m$-letter words, with the entropy term replaced by
$H_m-H_{m-1}$ and the prefix and suffix laws of length $m-1$
required to agree. We prove this assertion in Section~\ref{sec:finite}.
Set
\[
   p(x)=\pi^{-1}\arccos(x/2)\quad(-2\le x\le2),\qquad
   B_0=8\pi^{-2}\log\pi .
\]
Extend $p$ by one on the left and zero on the right.

\begin{theorem}\label{th:formula}
For every $\beta>0$,
\[
     F(\beta)=-\tfrac{\beta}{2}B_0+
           \int_{-2}^{2}P_\beta(p(x))\,dx .
\]
Uniformly for $0\le p\le1$ and $m\ge3$,
\[
     0\le P_{\beta,m}(p)-P_\beta(p)
          \le O_\beta(m^{-1}\log^2 m).
\]
\end{theorem}

We use the hook-energy identity of Nwabuisi
\cite[Proposition~3.1]{Nwa}, who restated the free energy problem
in \S7.3. Aggarwal and Elboim \cite[Theorem~1]{AE} proved
convergence for the maximal degree with error $O(1/\log n)$.
Nwabuisi evaluated the limiting constant there and obtained
an almost-sure limit for Plancherel information. Those results
concern the ground state and the power two, respectively.
For the $O((\log n)^4)$ upper bound in both settings, we separate two
contributions to the discrepancy in height. The integer excess
of the interval counts controls one part in a Sobolev seminorm.
In density coordinates its coefficient is a quadrature error,
whose Fourier transform counts divisors. The other part is
large only near rational slopes. For this part we estimate the
overlap of two rational grids directly.
For a finite positive power the local entropy and the count
variances have to be optimized together. The passage from local
processes to diagrams at a fixed rank is a main point of the proof.

\subsection{The empirical boundary and degree concentration}

Set $t=\sqrt n$ and encode $\lambda$ by the sequence
$\eta_i=\mathbf 1_{\{i=\lambda_j-j\ \text{for some }j\ge1\}}$,
with zero parts appended to $\lambda$. For a finite measure on
$[-2,2]\times\Omega$ use the weak topology. Consider
\[
     \Xi_n=\int_{-2}^2
       \delta_{(x,S^{\lfloor tx\rfloor}\eta)}\,dx .
\]
A field is a measure of the form $dx\,\sigma_x$ with a measurable
family $\sigma_x\in\mathcal M_{p(x)}$ for almost every $x$.
Give $\lambda$ probability proportional to $(f^\lambda)^\beta$,
denoted by $\mathbb P_{n,\beta}$.

\begin{theorem}\label{th:ldp}
For $\beta>0$, $\Xi_n$ satisfies a large deviation principle
of speed $\sqrt n$ with good rate function
\[
 \mathcal I_\beta(dx\,\sigma_x)=
   \int_{-2}^2
   \left[P_\beta(p(x))-h(\sigma_x)
              +\tfrac{\beta}{2}E(\sigma_x)\right]dx ,
\]
and rate $+\infty$ off the fields.
Thus a field has rate zero precisely when its local process
maximizes \eqref{eq:P} almost everywhere.
\end{theorem}

We prove that for each positive $\beta$ the rate function has a
unique zero. The key issue is to show that two optimal path laws
of the same irrational density agree. We first couple them so that
all interval counts differ by at most one. Shifting one path then
allows the two paths to exchange their futures at almost no energy
cost. If their laws differed, the locations of these exchanges
would be detectable from either output. This would increase the
entropy beyond the optimum.

In particular we obtain the almost-sure convergence discussed in
\cite[p.~2]{AE} for every positive power.

\begin{corollary}\label{cor:as}
For every $\beta>0$, under any coupling of
the laws $\mathbb P_{n,\beta}$ across ranks,
\[
       \frac1{\sqrt n}\log\frac{f^\lambda}{\sqrt{n!}}
                   \longrightarrow F'(\beta)
                     \qquad\text{almost surely}.
\]
\end{corollary}
\begin{proof}
The exponential moment at $u\sqrt n$ of the displayed random variable
is $Z_n(\beta+u)/Z_n(\beta)$. For each fixed positive deviation,
choose small fixed $u$ of each sign and use Theorem~\ref{th:main}
and differentiability. Both tails are $O(e^{-c\sqrt n})$ for some
$c>0$. Apply Borel--Cantelli.
\end{proof}

Proposition~\ref{prop:fluctuations} bounds the probability of
finding $\log f^\lambda$ in any interval of length $w\ge n^{-A}$
by $O_{\beta,A}(wn^{-1/4})$ for every fixed $A>0$.
Exchanging the words $1001$ and $0110$ preserves the number of
boxes. To control the characteristic function at high frequencies
we use longer words with several matching moments.
Corollary~\ref{cor:spectrum} counts the degrees above a prescribed
threshold with logarithmic loss $a\sqrt n$ for every $a$ greater
than the maximal-degree constant.
Theorem~\ref{th:spin} answers the question in \cite[\S7.3]{Nwa}
about crystallization for projective representations.
Theorem~\ref{th:edge} treats deviations of the boundary jointly
with all the extreme parts.

\section{Entropy and count discrepancies in finite blocks}\label{sec:finite}

We work first at a constant density. The maxima in
\eqref{eq:P}--\eqref{eq:Pm} exist by compactness and upper
semicontinuity. They are bounded above by $\log2$ and below by a
constant depending only on $\beta$. Indeed, for a uniform
$\theta\in[0,1)$ the sequence
\[
   \lfloor(i+1)p+\theta\rfloor-\lfloor ip+\theta\rfloor,\qquad
   i\in\mathbb Z,
\]
is stationary with every count discrepancy at most one in absolute
value. In particular the truncated energies at maximizers of
\eqref{eq:Pm} are $O_\beta(1)$.

\begin{lemma}\label{lem:continuity}
For $d=|p-p'|$ and $m\ge2$,
\[
 |P_{\beta,m}(p)-P_{\beta,m}(p')|
       \le H_{\rm b}(d)+C\beta d\log(2m) ,
\]
where $H_{\rm b}(r)=-r\log r-(1-r)\log(1-r)$ is binary entropy.
\end{lemma}
\begin{proof}
Thin the ones or zeros of a stationary process independently at
the rate giving the new density. The probability of a change at
each site is $d$, so the entropy of any word of length $l$
changes by at most $lH_{\rm b}(d)$ by encoding the changed
positions. Divide by $l$ and pass to the entropy rate. If the
thinning probability on the chosen symbol is $q$, conditioning on
the original word gives $v'_j=(1-q)^2v_j+jd(1-q)\le v_j+jd$.
Use $c_j\le2/j^2$ and reverse the roles of the two densities.
\end{proof}

\subsection{Finite range and count fluctuations}

Write $E_m(\sigma)=\sum_{j=2}^m c_jv_j(\sigma)$ and recall
the truncated pressure in \eqref{eq:Pm}.
This maximum is unchanged on replacing $h(\sigma)$ by
$H_m(\sigma)-H_{m-1}(\sigma)$. Indeed, conditioning on the last
$m-1$ symbols gives an upper bound for the entropy rate. Every
$m$-word law with equal prefix and suffix laws of length $m-1$
has a stationary Markov extension attaining this bound. Use the
prefix law as the initial distribution and the conditional last
symbol to append each new letter. This preserves the density and
every term in $E_m$.

The same conditional entropy controls an arbitrary word of length
$b\ge m$. If $\sigma_J$ is the stationary law obtained by periodic
repetition of the random word $Z$ and a uniform cyclic shift, then
\begin{equation}\label{eq:wordconditional}
 H(Z)\le (m-1)\log 2+
         b\big(H_m(\sigma_J)-H_{m-1}(\sigma_J)\big).
\end{equation}
Pay $\log 2$ for each of the first $m-1$ letters in the chain rule.
For each later letter condition only on its $m-1$ predecessors.
Include the missing nonnegative conditional entropies of the cyclic
windows, then use concavity of conditional entropy.

\begin{lemma}\label{lem:logvar}
The maximizer for $P_{\beta,m}(p)$ is unique. Uniformly in
$p\in[0,1]$ and $1\le j\le m$, it satisfies
\[
                   v_j\le C_\beta\log^2(2j).
\]
In fact, if $M_j$ is a median of the count $N_j$ in $j$ consecutive
sites, then for absolute constants $c,C>0$,
\[
 \mathbb P(|N_j-M_j|\ge u)\le
          4\exp\left(-\frac{c\beta u^2}{\log(2j)}\right),
          \qquad u\ge C\log(2j).
\]
One may take $C_\beta=O(1+1/\beta)$.
\end{lemma}
\begin{proof}
The endpoint densities are deterministic. For $0<p<1$ we first
realize the maximizing law as a limit of finite chains. On a word
$z=(z_0,\ldots,z_{n-1})$ put
\[
 \mathcal E(z)=
  \sum_{\substack{0\le a<b\le n\\2\le b-a\le m}}
      c_{b-a}\left(\sum_{i=a}^{b-1}z_i-(b-a)p\right)^2.
\]
Give this word probability proportional to
$\exp(\theta\sum_i z_i-\beta\mathcal E(z)/2)$, with a real field
$\theta$. Consider the matrix $T$ on words of length $m-1$.
For the transition from $u$ to $v$ obtained by appending a bit and
dropping the first letter, $T_{uv}$ is the exponential weight of
that bit and all the interval terms ending there. All other entries
are zero. The matrix $T^{m-1}$ is strictly positive.

Let $\Lambda$ and $r$ be the Perron eigenvalue and a positive right
eigenvector of $T$. The transition probabilities
$K_{uv}=T_{uv}r_v/(\Lambda r_u)$ define a stationary Markov law
when started at the unique invariant distribution. For any
stationary input with one-step transition probabilities $q_u$
given the last $m-1$ symbols, we have
\[
 H_m-H_{m-1}+\mathbb E\log T_{uv}
   =\log\Lambda-\mathbb E\,D_{\rm KL}(q_u\Vert K_u).
\]
Here $D_{\rm KL}$ is relative entropy, and the two terms in
$\log r$ cancel by stationarity. Thus this Markov law uniquely
maximizes entropy rate plus mean log weight. Equality also requires
that the conditional law given the entire past depend only on the
last $m-1$ symbols.

The density varies continuously with $\theta$ by Perron--Frobenius
theory. It tends to zero and one at the two ends of the real line,
by comparison with the constant words, since the remaining terms
are bounded for fixed $m,\beta,p$. Choose $\theta$ to give density
$p$. The field term is now constant on $\mathcal M_p$, so the law
maximizes the desired functional. It is the bulk limit of the
finite chains above. Indeed the first $m-1$ letters carry a positive
initial weight and all subsequent weights multiply as entries of
$T$. On both sides of any fixed central window, powers of
$T/\Lambda$ converge to the Perron projection.

We prove the count bound directly for these finite chains, with
constants independent of $n,m,p,\theta$. Fix a window of length
$j\le m$ and two positive-probability events $A,B$ on which the
counts are separated by at least $u$. Let $\nu$ denote the chain
law. Couple $\nu(\cdot\mid A)$ and $\nu(\cdot\mid B)$, generating
the two words $X,Y$ from left to right. At each site use a common
fresh uniform random variable for their two conditional Bernoulli
laws, each given its own preceding letters.

Write $x_i=\sum_{s<i}X_s$, $y_i=\sum_{s<i}Y_s$ for the cumulative
counts from site zero. Take the two new words $X',Y'$ with
cumulative counts $\lfloor(x_i+y_i)/2\rfloor$ and
$\lceil(x_i+y_i)/2\rceil$. Their increments are again bits.
Conditional on the joint past, these bits are the minimum and
maximum of the original bits in some order, determined by the
parity of $x_i+y_i$. Their two success probabilities are therefore
the two original conditional probabilities in some order. Their own
pasts are functions of the joint past, so the chain rule gives
\[
                  H(X')+H(Y')\ge H(X)+H(Y).
\]
The field term is preserved. For $D_i=x_i-y_i$, the decrease
$\Delta=\mathcal E(X)+\mathcal E(Y)-\mathcal E(X')-\mathcal E(Y')$
is the sum, over the pairs in $\mathcal E$, of the nonnegative terms
\[
 \Delta_{ab}=\frac{c_{b-a}}2
 \left((D_b-D_a)^2-\mathbf1_{\{D_b-D_a\ {\rm odd}\}}\right).
\]
This follows since the two counts on $[a,b)$ retain their sum,
and their new difference is zero or has absolute value one.
The Gibbs variational inequality now gives
\begin{equation}\label{eq:logvar-cost}
     -\log\big(\nu(A)\nu(B)\big)
                     \ge \tfrac{\beta}{2}\mathbb E\Delta .
\end{equation}
Indeed the deficits of the two conditional laws from the
unrestricted log partition function are $-\log\nu(A)$ and
$-\log\nu(B)$, and the two new laws can gain at most their sum.

It remains to estimate $\Delta$ from a difference of counts.
For the chosen window $[l,l+j)$ we have
\begin{equation}\label{eq:logvar-dyadic}
 u\le |D_{l+j}-D_l|
      \le C\log(2j)+C\sqrt{\Delta\log(2j)} .
\end{equation}
To see this put $\Delta_{a,a+1}=0$. Since consecutive $D$'s differ
by at most one and $c_s\ge s^{-2}$ for $s\ge2$,
\[
       |D_b-D_a|\le1+\sqrt2\,(b-a)\sqrt{\Delta_{ab}}
                   \qquad(1\le b-a\le j).
\]
For two ordered disjoint sets $I,J$ of $k$ sites in
$[l,l+j]$ with all mutual distances at most $4k$, the difference
of the two averages of $D$ is consequently at most
\[
          1+4\sqrt2\,\left(\sum_{a\in I,\ b\in J}
                                     \Delta_{ab}\right)^{1/2}
\]
by Cauchy--Schwarz. From each endpoint take inward intervals of
lengths $1,2,4,\ldots,k_*$, where $k_*$ is the largest power of
two at most $(j+1)/2$. Compare the average on each interval with
that on its double by comparing the two halves. Finally compare
the two intervals of length $k_*$, using $j<4k_*$. The sets of
pairs used at all these comparisons are disjoint. Summing the
$O(\log(2j))$ bounds by Cauchy--Schwarz gives
\eqref{eq:logvar-dyadic}.

If $u\ge C'\log(2j)$, this implies
$\Delta\ge c'u^2/\log(2j)$. Take one event to be a tail at distance
$u$ from a median and the other to be the opposite half of mass at
least $1/2$. Apply \eqref{eq:logvar-cost} in both directions. The
same pair-of-events inequality passes to the bulk limit for every
fixed window, so the stated tail bound holds for any median of its
limiting count law. Integrating the tail gives
$\mathbb E(N_j-M_j)^2=O(\log^2(2j)+\beta^{-1}\log(2j))$.
The variance is no larger.
\end{proof}

\begin{proof}[Proof of the finite approximation in Theorem~\ref{th:formula}]
Truncation gives $P_{\beta,m}\ge P_{\beta,m+1}\ge P_\beta$.
Any weak limit of a subsequence of maximizing laws at fixed density
attains at least the limiting value for each fixed truncation, by
upper semicontinuity. Letting the truncation grow shows that
the pressures converge to $P_\beta$.
For the maximizing law at range $m$, stationarity and
Lemma~\ref{lem:logvar} give $v_j\le2(v_m+v_{j-m})=O_\beta(\log^2 m)$
for $m<j\le2m$. Testing this law at range $2m$ gives
\[
 0\le P_{\beta,m}(p)-P_{\beta,2m}(p)
       \le\frac{\beta}{2}\sum_{j=m+1}^{2m}c_jv_j
       =O_\beta(m^{-1}\log^2 m).
\]
Sum over the successive doublings of $m$. The bound is uniform
in density. In particular $P_\beta$ is continuous, with modulus
$O_\beta(d\log(2/d))$ by Lemma~\ref{lem:continuity} applied at
$m=\lceil1/d^2\rceil$ for small $d$.
\end{proof}

For every maximizer of \eqref{eq:P} the omitted energy
$\sum_{j>m}c_jv_j$ is at most
$2(P_{\beta,m}-P_\beta)/\beta$. Thus $v_j=O_\beta(\log^2(2j))$
also for every such maximizer. Indeed, average
$v_j\le2(v_r+v_{r+j})$ over $2j\le r<3j$ and use the tail bound
with $m=j$.

\subsection{Prescribing the number of particles}

We need a word with a prescribed total and typical short intervals.
Replacing a word by its conditional law at the prescribed total
would require lower bounds on individual probabilities. Instead
we change a uniform subset of one of its two symbols.

\begin{lemma}\label{lem:edit}
Let $Y$ be a length $k$ sample of $\sigma\in\mathcal M_p$ and
let $r\in[0,k]$ be an integer with $|r-kp|\le3$.
To obtain $Y'$ of total $r$, choose uniformly without replacement
the excess ones or the missing number of zeros and switch them.
Write $D=|\sum_iY_i-r|$. Then
\[
 H(Y')\ge H_k(\sigma)-kH_{\rm b}(\mathbb E D/k),\qquad
 \mathbb E D\le\sqrt{v_k(\sigma)}+3.
\]
For a subinterval $I$ of length $j\le k$, let $D_I$ denote the
number of changes in it. The second moment of its discrepancy
from $jp$ after the edit is at most
\begin{equation}\label{eq:edit}
    \left(\sqrt{v_j(\sigma)}
          +\frac jk(\sqrt{v_k(\sigma)}+3)\right)^2+\mathbb E D_I .
\end{equation}
\end{lemma}
\begin{proof}
The changed-position mask has entropy at most
$kH_{\rm b}(\mathbb E D/k)$ by subadditivity and Jensen's inequality.
For the second assertion let $z$ be the original count in the
interval, $b$ the word total, and $z'$ the new count. Conditional
on the word,
\[
   \mathbb E(z'-jr/k\mid Y)=a(z-jb/k),\qquad 0\le a\le1 ,
\]
where $a=r/b$ for deletion, $a=(k-r)/(k-b)$ for addition,
and $a=1$ if $D=0$. Use $|a|\le1$ and the triangle inequality
in $L^2$ for the conditional mean after subtracting $jp$.
The hypergeometric conditional variance is at most
$\mathbb E(D_I\mid Y)$, proving \eqref{eq:edit}.
\end{proof}

For the abbreviations $v_j=v_j(\sigma)$ put
\[
 D_k^*=\frac1{\sqrt k}\sum_{j=1}^k\frac{v_j}{j^{3/2}},\qquad
 A_k=D_k^*+\frac{\log(2k)}{\sqrt k}.
\]
Stationarity gives $v_k\le2(v_j+v_{k-j})$, so summing over
$j=1,\ldots,k$ gives $v_k/k\le4D_k^*$.
\begin{lemma}\label{lem:block}
Assume $\sum_{j=1}^k v_j/j^2\le C_1$. For the edited word of
Lemma~\ref{lem:edit}, its entropy divided by $k$ is at least
$H_k(\sigma)/k-O_{C_1}(\log(2k)/\sqrt k)$. Write $X_I$ for
the count in $I$ minus $|I|p$. Then
\begin{align}
  \frac1k\sum_{j=2}^k c_j\!
        \sum_{I\ {\rm inside},\ |I|=j} \mathbb E X_I^2
       &\le\sum_{j=2}^k c_jv_j+C D_k^*+O_{C_1}(\log(2k)/\sqrt k),\label{eq:inside}\\
 \frac1k\sum_{j=1}^k
      \frac{1+\mathbb E X_{[0,j)}^2+\mathbb E X_{[k-j,k)}^2}{j}
       &\le C D_k^*+O_{C_1}(\log(2k)/\sqrt k).\label{eq:boundary}
\end{align}
The coefficient $C$ is absolute. The same estimates hold if the centering $p$ is replaced at each site
by a number at distance at most $1/k$ from $p$.
\end{lemma}
\begin{proof}
By $v_k=O_{C_1}(k)$ the entropy bound follows from the editing lemma.
In the last assertion of the lemma one may replace $3$ in
\eqref{eq:edit} by $4$: only the conditional mean changes.
Put $R_k=\sqrt{v_k}+4$. For intervals inside the block,
$\sum_{|I|=j}D_I\le jD$, so the variance terms from the edits
cost $O_{C_1}(k^{-1/2}\log(2k))$ in \eqref{eq:inside}.
The other error terms there cost at most
\[
  C\left(\frac{R_k^2}{k}
          +\frac{R_k}{k}\sum_{j=1}^k\frac{\sqrt{v_j}}j\right)
     =O(D_k^*+1/k),
\]
since Cauchy--Schwarz bounds the sum by
$(\sum_{j\le k}j^{-1/2})^{1/2}
 (\sum_{j\le k}v_j/j^{3/2})^{1/2}
 \le C\sqrt{kD_k^*}$.
For the two end intervals use $D_I\le D$ and bound the square
in \eqref{eq:edit} by $2v_j+2j^2R_k^2/k^2$. Now
$k^{-1}\sum_{j\le k}v_j/j\le D_k^*$.
\end{proof}

The boundary estimate treats all intervals crossing block boundaries,
even when neighboring blocks have different lengths.
Suppose the centering is a given sequence of densities and on each
union of complete consecutive blocks the total count differs from
the sum of the densities by at most $C_2$. For an interval crossing
a cut the discrepancy is the sum of two end discrepancies and
a term bounded by $C_2$. Charge the square to the two ends using
$(x+y+z)^2\le3(x^2+y^2+z^2)$. An end at distance $j\ge1$ from
its outgoing boundary is charged with total weight at most
$\sum_{h\ge\max(2,j)} c_h\le C/j$. Thus the cost of crossing
intervals is bounded by the sum of $O_{C_1,C_2}(kA_k)$ over blocks.
Use the block of the first and last site, so that an interval
starting at a boundary uses a whole block for its first end.

\begin{corollary}\label{cor:blocklog}
If $v_j\le C_3\log^2(2j)$ for $1\le j\le k$, all the per-site
errors in Lemma~\ref{lem:block}, including the entire left side of
\eqref{eq:boundary}, are $O_{C_3}(k^{-1}\log^3(2k))$.
\end{corollary}
\begin{proof}
Now $R_k=O_{C_3}(\log(2k))$. The entropy loss per site is
$O_{C_3}(k^{-1}\log^2(2k))$, by $H_{\rm b}(u)\le u\log k+1/k$.
The same bound applies to the edits' conditional variances in
both estimates, by $\mathbb E D\le R_k$ and the harmonic sum.
For the mixed term and the two ends use
$\sum_{j\le k}\sqrt{v_j}/j=O_{C_3}(\log^2(2k))$ and
$\sum_{j\le k}v_j/j=O_{C_3}(\log^3(2k))$, respectively.
\end{proof}

\section{The hook energy and the rank constraint}

For the vacuum $\eta_i^0=\mathbf 1_{\{i<0\}}$, a binary sequence
agreeing with the vacuum outside a finite set represents a partition
of $n$ exactly when
\begin{equation}\label{eq:charge}
 \sum_i(\eta_i-\eta_i^0)=0,\qquad
 \sum_i i(\eta_i-\eta_i^0)=n.
\end{equation}
Indeed the occupied sites in decreasing order are $\lambda_j-j$.
The first condition makes the reconstructed sequence of parts
eventually zero and the second gives its sum.

Set $\rho_i=\int_i^{i+1}p(y/t)\,dy$ and
\[
 U_j=\sum_{i<j}(\eta_i-\rho_i),\qquad
 Q_t(\eta)=\sum_{h=2}^{\infty}c_h
                \sum_{j\in\mathbb Z}(U_{j+h}-U_j)^2,
 \qquad I_n(\lambda)=\log\frac{n!}{(f^\lambda)^2}.
\]
The reference has charge zero by symmetry. We use the following
input of Nwabuisi \cite[Proposition~3.1]{Nwa}. For a fixed $C$
and partitions with $\max(\lambda_1,\lambda'_1)\le Ct$,
\begin{equation}\label{eq:hook}
 I_n(\lambda)=B_0t+Q_t(\eta)+W_t(\eta)
       +O_C\big((1+\|U\|_\infty)\log(2t)\big).
\end{equation}
Here
\begin{equation}\label{eq:W}
 W_t=-2\sum_{|j|>2t}\operatorname{arcosh}(|j|/(2t))\,U_j ,
\end{equation}
so $W_t\ge0$ and $W_t=0$ for configurations agreeing with the
vacuum outside $[-\lfloor2t\rfloor,\lfloor2t\rfloor)$.
Moreover $I_n=O(t)$ on such bounded diagrams implies
$Q_t=O(t)$ and $\|U\|_\infty=O(\sqrt{t\log(2t)})$.
We shall retain the exterior term when estimating large rows and columns.

For the upper bound we may restrict to $I_n\le At$ with a fixed
large $A$. Indeed the number of partitions is $\exp(O(t))$,
whereas at least one has $I_n=O(t)$ by the sum of squared degrees.
The omitted total weight is exponentially negligible uniformly on
compact positive $\beta$ intervals for $A$ sufficiently large.
The restriction itself implies the side bound in \eqref{eq:hook}.
Deleting a first row of length $r$ and recording its entries gives
\[
 \frac{f^\lambda}{\sqrt{n!}}\le
 \binom nr\frac{\sqrt{(n-r)!}}{\sqrt{n!}}
          \le (et/r)^r.
\]
Apply the same argument to the transpose.

\subsection{An exact size correction}

Put $a=\lfloor2t\rfloor$. Take $m=\lfloor\sqrt t\rfloor$ for the
free energy estimate. For the lower bound on open sets we shall
also use $m=\lfloor t^{1/5}\rfloor$. Starting at a central block
$[-4m,4m)$, tile the two sides of $[-a,a)$ outwards by regular
blocks of length $m$, stopping when less than $m$ sites remain.
At each block boundary $b$ use cumulative count
\[
    R(b)=\left\lfloor\sum_{-a\le i<b}\rho_i\right\rfloor .
\]
Prescribe $R(b')-R(b)$ ones to the block $[b,b')$.
The number lies between zero and the block length, and
$R(a)=a$ by symmetry. Complete block discrepancies are bounded by
one, even on a union of consecutive blocks.

\begin{lemma}\label{lem:correct}
Fill the blocks with these counts and keep the vacuum elsewhere.
Use the alternating word in $[-4m,4m)$, whose prescribed count
equals $4m$ by symmetry. At the two ends fill any remainder by
the successive increments of $R$. There is a deterministic map
to diagrams of size $n$ changing at most $O(m)$ sites inside
$[-a,a)$. Write
\[
   L=1+\frac1t\sum_{|i|\le a+1}\|U_i\|_{L^2}
\]
for a random input sequence. The output entropy is at least the
input entropy minus $O(L\log t)$. If $\mathbb E Q_t=O(t)$, then
\begin{align*}
  \mathbb E I_n(\lambda)&\le B_0t+\mathbb E Q_t(\text{input})\\
    &\quad+O\big(L\sqrt{t\log t}+(L^2+m)\log t\big).
\end{align*}
\end{lemma}
\begin{proof}
The charge is correct and $\|U\|_\infty=O(m)$, including the two
possible partial reference sites just outside $[-a,a)$.
Integration by parts gives
$\int_{\mathbb R} x(p(x)-\mathbf1_{x<0})\,dx=1$.
Thus $\sum_i i(\rho_i-\eta_i^0)=n+O(t)$, by rounding coordinates
down to integers. Summing the height discrepancy shows that the
integer error in the second condition of \eqref{eq:charge} is
$O(mt)$ and that its $L^2$ norm is $O(Lt)$.

In each of the intervals $[-1.40t,-1.37t]$ and
$[-1.22t,-1.20t]$ there are $\Omega(t)$ particles and holes, by
the prescribed totals and the bounds on $p$ there. While the
remaining absolute error exceeds $t/4$, exchange a particle and a
hole in the two intervals, in the required direction. Each step
reduces the error by an amount between $t/8$ and $t/4$. This
takes $O(m)$ exchanges. If the absolute error already lies below
$2m$, go directly to the central block. Otherwise fix a particle within $2m$ of $0.8t$
and move it by the remaining signed adjustment to within $2m$ of
its desired position $i+e$, using a hole, where $i$ is the chosen site and $e$ the required signed correction. Such choices exist because
each regular block in $[0.5t,1.1t]$ has both symbols for large $t$.
The remaining error is at most $2m$.

Every odd adjustment of absolute value at most $2m$ can be made in
either half of the central block by moving one particle through
the required signed distance. For a nonzero even adjustment split
it into two odd adjustments of the same sign and use one in each
half. Thus the total number $N$ of exchanges is $O(m)$ and
$\|N\|_{L^2}=O(L)$. Resolve all choices in a fixed order. Recording
$N$ and the pairs of sites recovers the input and costs at most
$O((1+\mathbb E N)\log t)$ in entropy.

For the energy, a single exchange has squared discrepancy sum at
most
\[
  2\sum_{h\ge2} c_h\min(h,2a)=O(\log t),
\]
since only
intervals containing exactly one of the two sites contribute.
The triangle inequality in the weighted Euclidean norm bounds the
norm of the whole change by $O(N\sqrt{\log t})$. Apply
Cauchy--Schwarz in expectation to the cross term, then use \eqref{eq:hook}.
In particular,
the final height bound is still $O(m)$ and $W_t=0$.
\end{proof}

When using the block estimate \eqref{eq:boundary} on this finite
construction, include the two partial reference sites as exceptional
singletons, taking $C_2=3$. Intervals wholly covering the enlarged region have zero
discrepancy, by charge conservation. If one end is outside the
enlarged region, charge the discrepancy to the other end, with the
same bound $C/j$ for its total weight. Every interval within the central block has bounded discrepancy.
Indeed the reference density there is $1/2+O(m/t)$ and $m^2\le t$.
The terminal pieces have bounded discrepancy as well by rounding.
In total the exceptional blocks cost $O(m)$ by summing the
weights internally and using the end estimate above.

\section{Free energy at fixed rank}

Set $\mathcal P_\beta=-\beta B_0/2+\int_{-2}^2P_\beta(p(x))\,dx$.
We prove $F_n(\beta)=\mathcal P_\beta+
O_\beta(n^{-1/4}\log^3 n)$, uniformly on compact positive intervals
of $\beta$. Recall $m=\lfloor\sqrt t\rfloor$.

We will use two bounds on the variation of the reference density.
For disjoint site intervals $J$ in $[-a,a)$ of lengths at most $b$,
put $\omega_J=\sup_{J/t}p-\inf_{J/t}p$. Then
\begin{equation}\label{eq:oscillation}
 \sum_J |J|\omega_J\le b,\qquad
 \sum_J |J|\omega_J^2\le C\frac{b^2}{t}\log(2t)
 \qquad(1\le b\le t).
\end{equation}
The first bound follows by monotonicity. Intervals within distance
$b$ of either endpoint $\pm2t$ have total length $O(b)$ and
oscillation $O(\sqrt{b/t})$. On the remaining intervals use
Cauchy--Schwarz in $\omega_J=\int_{J/t}|p'(x)|\,dx$ and
$|p'(x)|^2=1/(\pi^2(4-x^2))$.

\subsection{Upper bound}

Restrict to $I_n\le At$ as above and let $\nu$ be the Gibbs law
on this set. Its log normalizing sum is
\begin{equation}\label{eq:var}
                 H(\nu)-\tfrac{\beta}{2}\mathbb E_\nu I_n .
\end{equation}
For any other law on diagrams of rank $n$ the same expression
is a lower bound for the unrestricted log normalizing sum, by
nonnegativity of relative entropy. On the restricted set the error
in \eqref{eq:hook} is $O_A(\sqrt t\log^{3/2}t)$. The exterior
of $[-a,a)$ contributes at most this order to the entropy.
Indeed $U$ at the two endpoints bounds the number of exceptions
to the vacuum by $O_A(\sqrt{t\log t})$, and the side bound leaves
only $O_A(t)$ possible sites.

We compare a block with a stationary process by concatenating
independent copies of its word. Intervals crossing a join then
have two end discrepancies. To pay for them we average over
the location of the joins and retain slightly less energy at
larger distances. Put
\[
 \delta_j=\frac{j}{2m},\qquad
 w_j=(1-\delta_j)c_j\quad(2\le j\le m),\qquad
 L_m(\sigma)=h(\sigma)-\frac{\beta}{2}\sum_{j=2}^m w_jv_j(\sigma).
\]
This functional is half the range $m$ functional in \eqref{eq:Pm}
plus $1/(2m)$ times the sum of the functionals of ranges
$0,\ldots,m-1$, with ranges zero and one both interpreted as $h$.
Hence for any $\sigma\in\mathcal M_p$ and any $q\in[0,1]$,
\begin{equation}\label{eq:weightedpressure}
 L_m(\sigma)\le P_\beta(q)+
 O_\beta\left(\frac{\log^3(2m)}{m}+|p-q|\log(2m)\right).
\end{equation}
Indeed apply Lemma~\ref{lem:continuity} to each finite pressure,
using $H_{\rm b}(d)\le d\log m+1/m$, then sum the finite
approximation bounds of Theorem~\ref{th:formula} at $q$.

Take $b=64m$. Choose a residue uniformly modulo $b$, keeping all
blocks $J$ of length $b$ starting in this residue and contained
in $[-a,a)$. The discarded ends have length at most $2b$.
Write $\mathbb E_*$ for averaging over this choice. For each $J$
let $Z_J$ have the $\nu$-law of the word on $J$, and let $\sigma_J$
be the stationary law obtained by concatenating independent copies
of $Z_J$ with a uniform phase. Then
\[
 h(\sigma_J)=H(Z_J)/b,\qquad
 p_J=\mathbb E_{\sigma_J}\eta_0,\qquad
 q_J=b^{-1}\sum_{i\in J}\rho_i .
\]
For the entropy identity, condition a long sample on its phase.
The complete words contribute their independent entropies, with
at most two partial words and a phase of entropy $\log b$.
Define
\[
 B_J=b\sum_{j=2}^m w_j
           \big(v_j(\sigma_J)+j^2(p_J-q_J)^2\big).
\]
This is the weighted squared discrepancy about $q_J$ summed over
the $b$ possible starts, in expectation. We claim
\begin{equation}\label{eq:joins}
 \mathbb E_*\sum_J B_J
    \le \mathbb E_\nu Q_t+O_A(\sqrt t\log^2 t).
\end{equation}

For an interval $I$ of length $j$ inside $J$ put
$X_I=\sum_{i\in I}(\eta_i-\rho_i)$. Its discrepancy about $q_J$
is $X_I+y$ with $|y|\le j\omega_J$. Use
\[
 (1-\delta_j)(X_I+y)^2
      \le (1-\delta_j/2)X_I^2+2y^2/\delta_j .
\]
If the interval instead crosses the join, its two pieces are a
suffix and a prefix of lengths $r$ and $j-r$ in independent words.
Bound its square by three times the sum of the two $X_I^2$ terms
and $j^2\omega_J^2$, using the reference sites of the respective
pieces. On each block the total cost of the $\omega_J^2$ terms
in both bounds is at most
\[
 C\omega_J^2\sum_{j=2}^m c_j
             \big(bj^2/\delta_j+j^3\big)
       \le C b m\log(2m)\omega_J^2 .
\]
Summing and applying \eqref{eq:oscillation} gives
$O(\sqrt t\log^2 t)$.

Write $A_r=\sum_i\mathbb E_\nu(U_{i+r}-U_i)^2$.
Any given interval of length $r$ is selected as a prefix with
probability at most $1/b$, and likewise as a suffix. Thus the
expected contribution of the two pieces at joins is at most
\[
 \frac6b\sum_{r=1}^{m-1}A_r\sum_{j=r+1}^m c_j
       \le \frac6b\sum_{r=1}^{m-1}\frac{A_r}{r},
\]
since $\sum_{j>r}c_j=\log(1+1/r)$. The first term is $O_A(t/b)$
by the side bound. For $r\ge2$ we have
$6/(br)\le \delta_r c_r/2$. The internal intervals contribute
at most $\sum_{j=2}^m(1-\delta_j/2)c_j A_j$ before the variation
error, proving \eqref{eq:joins}.

Finally $\sum_{j=2}^m w_j j^2\ge(m-1)/2$. For $x\in J/t$ apply
\eqref{eq:weightedpressure} with $q=p(x)$ and use
$|p_J-p(x)|\le |p_J-q_J|+\omega_J$. Completing the square in
$|p_J-q_J|$ gives
\[
 H(Z_J)-\tfrac{\beta}{2}B_J
 \le bP_\beta(p(x))+
 O_\beta\left(b\omega_J\log(2m)+\frac{b\log^3(2m)}m\right).
\]
Average over $x\in J/t$, sum over blocks and use
\eqref{eq:oscillation}. The omitted ends cost $O_\beta(b+1)$
in entropy and in the integral multiplied by $t$.
By subadditivity of entropy, \eqref{eq:var}, \eqref{eq:hook}
and \eqref{eq:joins}, averaging over the residue gives
$F_n(\beta)\le\mathcal P_\beta+O_\beta(t^{-1/2}\log^3 t)$.

\subsection{Lower bound}

Use the tiling of Lemma~\ref{lem:correct}. For every regular block
$J$, let $q_J=m^{-1}\sum_{i\in J}\rho_i$. Take independent words
of length $m$ sampled from the maximizing laws $\sigma_J$ for
$P_{\beta,m}(q_J)$, and edit them to their prescribed totals.
The latter differ from $mq_J$ by at most one.
By Lemma~\ref{lem:logvar} and Corollary~\ref{cor:blocklog} the
entropy and energy errors per site with constant centering $q_J$
are $O_\beta(m^{-1}\log^3(2m))$. In fact every subinterval $I$
of $J$ satisfies
\[
      \left\|\sum_{i\in I}(\eta_i-q_J)\right\|_{L^2}
                \le C_\beta\log(2m)
\]
by \eqref{eq:edit} and $\mathbb E D_I\le\mathbb E D$.

For the actual centering $\rho_i$, a length $j$ discrepancy changes
by at most $j\omega_J$. The increase in expected internal energy
on $J$ is therefore bounded by
\begin{align*}
  C_\beta m\sum_{j=2}^m c_j
       \big(j\omega_J\log(2m)+j^2\omega_J^2\big)
       &\le C'_\beta m\big(\omega_J\log^2(2m)+m\omega_J^2\big).
\end{align*}
The end estimate per block, before division by $m$, costs at most
$O_\beta(\log^3(2m)+m^2\omega_J^2)$ by summing
$O_\beta(\log^2(2m)+j^2\omega_J^2)$ with weights $1/j$.
Using \eqref{eq:oscillation} with $b=m$ and the complete-block
bound, all these errors sum to $O_\beta(\sqrt t\log^3 t)$.
The exceptional blocks cost $O(m)$.

Denote the entropy of this input law by $H_{\rm in}$. We obtain
$\mathbb E Q_t=O_\beta(t)$ and
\[
 H_{\rm in}-\tfrac{\beta}{2}\mathbb E Q_t
   \ge \sum_{J\ {\rm regular}} mP_{\beta,m}(q_J)
                   -O_\beta(\sqrt t\log^3 t),
\]
using $H_m(\sigma_J)/m\ge h(\sigma_J)$.
By Lemma~\ref{lem:continuity}, $H_{\rm b}(d)\le d\log m+1/m$
and \eqref{eq:oscillation}, the sum on the right is at least
$t\int_{-2}^2P_\beta(p(x))\,dx-O_\beta(\sqrt t\log t)$.
Moreover $\|U_i\|_{L^2}=O_\beta(\log(2m)+m\omega_J)$ for $i\in J$
by the bound on subintervals and the prescribed totals.
Thus $L=O_\beta(\log t)$ in Lemma~\ref{lem:correct}.
Apply that lemma and use \eqref{eq:var} as a lower bound for
the resulting law on diagrams. We get
$F_n(\beta)\ge\mathcal P_\beta-O_\beta(t^{-1/2}\log^3 t)$.
This proves Theorem~\ref{th:formula} and the convergence assertion
of Theorem~\ref{th:main}.

\section{Large deviations for the boundary field}

We prove Theorem~\ref{th:ldp}. The space of measures of mass four
on $[-2,2]\times\Omega$ is compact and metrizable. Fields form a
closed subset. Indeed, for measures with the prescribed first
marginal, the conditions are linear identities against continuous
functions of $x$ times cylinder functions: local stationarity and
the mean constraint. Disintegration gives the converse using a
countable dense family of tests.

The integral of the entropy rate is upper semicontinuous on fields.
For a finite dyadic partition $\mathcal J$ of $[-2,2]$ put
$\sigma_J=|J|^{-1}\int_J\sigma_x\,dx$. Then
\begin{equation}\label{eq:entropyfield}
 \int h(\sigma_x)\,dx=
 \inf_{\mathcal J,m}
       \sum_{J\in\mathcal J}|J|H_m(\sigma_J)/m .
\end{equation}
The right side bounds the left by concavity. For each fixed $m$
take refining partitions and apply martingale convergence, then
let $m$ tend to infinity. Each expression on the right is
continuous on fields since the interval endpoints have zero mass.
Similarly the integrated energy is lower semicontinuous by taking
finite positive sums of continuous integrals with centering $p(x)$.
This proves goodness of the proposed rate function.

\subsection{Upper bound on closed sets}

Fix $A$ and restrict to diagrams with $I_n\le At$. Every
subsequential limit of their empirical measures is a field.
Translating the site index by one changes each continuous cylinder
test by $o(1)$ after spatial averaging, proving local stationarity.
Integrating the single-site test on an interval gives the integral
of $p(x)$ in the limit, by the uniform bound on $U$.

For any sequence of probability laws on these diagrams under which
$\Xi_n$ converges in probability to a fixed field $\xi=dx\,\sigma_x$,
we claim
\begin{align}
   \limsup_n t^{-1}H(\lambda)&\le\int h(\sigma_x)\,dx,\label{eq:entupper}\\
   \liminf_n t^{-1}\mathbb E I_n
                   &\ge B_0+\int E(\sigma_x)\,dx.\label{eq:energyupper}
\end{align}
For the first inequality repeat the cyclic-window entropy bound
on the site ranges $tJ$ of any fixed partition $\mathcal J$.
With $m$ fixed the cyclic $m$-word laws converge to those of
$\sigma_J$ since the end errors are negligible. Since $H_m-H_{m-1}\le H_m/m$, equation
\eqref{eq:wordconditional} gives the needed bound. The exterior
sites contribute $o(t)$. Apply \eqref{eq:entropyfield}.
For the second keep finitely many lengths in \eqref{eq:hook} and
starts in $[-a,a)$, replacing the centering by $p(x)$ at each start.
The resulting terms divided by $t$ converge in mean by bounded
continuity for each fixed length. Then let the length cutoff grow.

For a closed set take the sum of Gibbs weights over the restricted
diagrams whose field lies in that set. Cover the compact space by
sets of diameter tending to zero slowly enough that the logarithm
of their number is $o(t)$. Restrict further to one of largest
weight. Unless the original sum is zero, its normalized logarithm
changes by $o(1)$. Along a subsequence realizing the upper limit,
extract a further subsequence converging to a single field in the
closed set. Use the conditional Gibbs law in \eqref{eq:var},
apply \eqref{eq:entupper}--\eqref{eq:energyupper} and subtract
$F_n(\beta)$. This proves the upper bound after letting $A$
increase, since the discarded probability is bounded by
$\exp((C_\beta-\beta A/2)t)$.

\subsection{Realization of an arbitrary field of finite rate}

Let $\xi=dx\,\sigma_x$ have finite rate. Use the tiling of
Lemma~\ref{lem:correct} with regular blocks of identical length
$k=m=\lfloor t^{1/5}\rfloor$. In each block with spatial interval $J$ of length $k/t$,
choose $x$ uniformly in $J$ and sample the first $k$ symbols
from $\sigma_x$. Edit to the prescribed total. All random choices
are independent across blocks. The entropy of the edited block
is at least the average of its entropies conditional on $x$.

Write $v_j(x)=v_j(\sigma_x)$. We have
\[
    \int\sum_{j\ge1} v_j(x)/j^2\,dx<\infty,\qquad
    \int D_k^*(x)\,dx\longrightarrow0,
\]
the latter by dominated convergence, since the factor on
$v_j(x)/j^2$ in $D_k^*$ is $\sqrt{j/k}\,\mathbf1_{\{j\le k\}}$.
The estimates in Lemma~\ref{lem:block} can be used in the mean
even when the pointwise energy is unbounded. Indeed
$\mathbb E(D\mid x)\le2\sqrt{kD_k^*(x)}+3$.
Using $H_{\rm b}(u)\le u\log k+1/k$ for $0\le u\le1$
and the estimates in that proof, each error per site is bounded by
\[
     C\left[D_k^*(x)+
      (1+\sqrt{D_k^*(x)})\frac{\log(2k)}{\sqrt k}\right].
\]
This has integral $o(1)$. The variation of $p$ on $J$ is at most
$1/k$ for large $t$. Thus the entropy bound and the internal
and boundary estimates, followed by Lemma~\ref{lem:correct}
with the deterministic bound $L=O(m)$,
give a law $\nu_n$ on exact diagrams satisfying
\begin{align*}
   \liminf_n t^{-1}H(\nu_n)&\ge\int h(\sigma_x)\,dx,\\
   \limsup_n t^{-1}\mathbb E_{\nu_n} I_n
                 &\le B_0+\int E(\sigma_x)\,dx .
\end{align*}
For the first inequality use $H_k(\sigma_x)/k\ge h(\sigma_x)$.
For the second use the nonnegativity of the omitted terms in
the target energy. Terminal and central errors are $o(t)$.

Moreover $\Xi_n$ converges to $\xi$ in probability under $\nu_n$.
For a continuous test depending on finitely many coordinates,
ignore windows meeting a block boundary and the exceptional
blocks, of total relative length $o(1)$. Before editing, stationary
sampling gives the desired integral up to the spatial modulus of
continuity on length $k/t$. Independence bounds the variance by
$O(k/t)$. Editing changes an expected $o(t)$ sites by the preceding
estimate and the correction changes only $O(k)$ more. A countable
dense set of tests suffices.

For an open neighborhood $\mathcal O$ of $\xi$, let $A_n$ be the
event $\Xi_n\in\mathcal O$. Binary relative entropy gives
\[
   \nu_n(A_n)\log\frac1{\mathbb P_{n,\beta}(A_n)}
   \le \log Z_n(\beta)+\frac{\beta}{2}\mathbb E_{\nu_n} I_n
                      -H(\nu_n)+\log2.
\]
Divide by $t$ and use $\nu_n(A_n)\to1$. This gives the lower bound
at $\xi$, completing the proof of Theorem~\ref{th:ldp}.

\section{The singularity at zero}

We prove a uniform local estimate as $\beta\downarrow0$:
\begin{equation}\label{eq:localzero}
 P_\beta(p)=H_{\rm b}(p)
      -\tfrac{\beta}{2}p(1-p)\log(1/\beta)+O(\beta).
\end{equation}
Write $v=p(1-p)$ and $k=\lceil1/\beta\rceil$.
The assertion is immediate when $v=0$.

\subsection{The entropy cost of smaller count variances}

Let $\sigma\in\mathcal M_p$ and $d=H_{\rm b}(p)-h(\sigma)$.
The relative entropy of its $j$-word law $P$ with respect to
the independent Bernoulli law $Q$ is
$jH_{\rm b}(p)-H_j(\sigma)\le jd$. For the normalized squared
discrepancy $Z=(\sum_{i<j,\ i\ge0}\eta_i-jp)^2/j$ we have
$\mathbb E_Q Z=v$ and $\mathbb E_Q Z^2=O(1)$ by expanding the
fourth moment. For $r>0$ the entropy inequality gives
\[
 -r\mathbb E_P Z \le jd+\log\mathbb E_Q e^{-rZ}
                  \le jd-rv+Cr^2,
\]
using $e^{-u}\le1-u+u^2/2$ for $u\ge0$.
Take $r=\sqrt{jd}$, or pass to the limit for $d=0$.
It follows that $v_j(\sigma)\ge j(v-C\sqrt{jd})$, and hence
\[
 E(\sigma)\ge v\log k-C-C\sqrt{kd}
\]
by summation through $k$. Maximizing
$-d+C\beta\sqrt{kd}$ gives an error $O(\beta)$,
proving the upper bound in \eqref{eq:localzero}.

\subsection{Blocks with random endpoint heights}

A fixed count in each block would lose entropy of order
$(\log k)/k$. To avoid this loss, let
\[
 b=\lfloor\sqrt{kv}/4\rfloor,\qquad
 Y_i=\lfloor(i+1)kp+\theta\rfloor-\lfloor ikp+\theta\rfloor,\qquad
 Z_i=Y_i+C_i-C_{i-1},
\]
where $\theta$ is uniform on $[0,1)$ and the $C_i$ are independent
uniform on $\{0,\ldots,b\}$, independent of $\theta$.
The $Z_i$ lie in $[0,k]$: if $b\ge1$ both $kp$ and $k(1-p)$
are at least $kv\ge16b^2$. We have $\mathbb E Z_i=kp$ and
$\operatorname{Var}Z_i=O(kv)$ since
$\operatorname{Var}Y_i\le k\min(p,1-p)\le2kv$.
Given the counts, independently choose uniform words of length
$k$ with these totals. Apply a uniform shift within a block to
obtain a stationary law.

Given $\theta,C_0$, the first $l$ counts determine $C_1,\ldots,C_l$.
Thus the entropy per block is at least
\[
  \log(b+1)+\mathbb E\log\binom{k}{Z_i}.
\]
For $z\in\{0,\ldots,k\}$ and $r=z/k$, Stirling's bounds give
\[
  \log\binom{k}z
      \ge kH_{\rm b}(r)-\tfrac12\log(1+kr(1-r))-O(1).
\]
The relative entropy of Bernoulli $r$ against Bernoulli $p$ is
at most $(r-p)^2/v$ by $\log u\le u-1$. Taking expectations
and using concavity of $r(1-r)$ and of the logarithm gives
\[
   \mathbb E\log\binom{k}{Z_i}
   \ge kH_{\rm b}(p)-\tfrac12\log(1+kv)-O(1).
\]
The term $\log(b+1)$ pays for the logarithmic loss up to $O(1)$.
Conditioning on the shift gives entropy rate at least
$H_{\rm b}(p)-O(1/k)$.

For an interval of length $j\le k$, its at most two pieces have
hypergeometric conditional counts. Their conditional variances
sum in expectation to at most $jv$. The variance of the conditional
mean is $O(j^2/k)$ by the variance bound on $Z_i$ and
Cauchy--Schwarz. For $j>k$ the discrepancy over full blocks is
bounded by $1+b$ by telescoping and the two end pieces have
second moments $O(k)$. Hence the energy is at most
\[
   \sum_{j=2}^k c_j(jv+Cj^2/k)+Ck\sum_{j>k}c_j
                 \le v\log k+O(1).
\]
This proves the lower bound in \eqref{eq:localzero}.

Finally substitute $x=2\cos(\pi p)$ and integrate by parts:
\[
 \int_{-2}^{2}H_{\rm b}(p(x))\,dx
        =\frac{4}{\pi}\operatorname{Si}(\pi),\qquad
 \int_{-2}^{2}p(x)(1-p(x))\,dx=\frac8{\pi^2}.
\]
For the first identity use
$\int_0^1 \log p\cos(\pi p)\,dp=-\operatorname{Si}(\pi)/\pi$.
The alternating series of $\operatorname{Si}$ gives
$4\operatorname{Si}(\pi)/\pi<2.36<\pi\sqrt{2/3}$.
Theorem~\ref{th:formula} now gives \eqref{eq:jump}.

\section{The linear term at zero}\label{sec:linear}

The logarithmic term comes from short intervals whose counts are
close to those of independent bits. Intervals of length comparable
to $1/\beta$ also contribute at order $\beta$. We compute this
contribution by comparing the joint law of many block counts with
a Gaussian law. The comparison must preserve the density exactly.
For this reason we restore the one-block variances before passing
from Gaussian variables back to integer counts.

\begin{theorem}\label{th:linear}
Let $\gamma$ denote Euler's constant. For fixed $0<p<1$ put
$v=p(1-p)$. As $\beta\downarrow0$,
\begin{equation}\label{eq:lin-local}
 P_\beta(p)=H_{\rm b}(p)-\frac{\beta v}{2}
   \left(\log(1/\beta)+1+\log(2/\pi)-\gamma-\log v\right)+o(\beta).
\end{equation}
Writing $v(x)=p(x)(1-p(x))$, put
\begin{equation}\label{eq:lin-C}
 C_*=\frac4{\pi^2}(1+\log 2-\gamma)
          -\frac12\int_{-2}^2 v(x)\log v(x)\,dx .
\end{equation}
Then
\begin{align}
 F(\beta)&=\frac4\pi\operatorname{Si}(\pi)
   -\frac4{\pi^2}\beta\log(1/\beta)-C_*\beta+o(\beta),
                                      \label{eq:lin-global}\\
 F'(\beta)&=-\frac4{\pi^2}\log(1/\beta)
                  +\frac4{\pi^2}-C_*+o(1). \label{eq:lin-der}
\end{align}
\end{theorem}

\subsection{Short intervals and block counts}

In the proof of \eqref{eq:lin-local} constants may depend on $p$.
Set
\[
 L=\log(1/\beta),\qquad
 m=\lfloor\beta^{-1}L^4\rfloor,\qquad
 r=\lfloor\beta^{-1/4}\rfloor,\qquad
 k=\lfloor\beta^{-1/10}\rfloor .
\]
By Lemma~\ref{lem:logvar} the bound on the variances used in
the doubling argument carries a factor $O(1+1/\beta)$. Thus
\[
  0\le P_{\beta,m}(p)-P_\beta(p)
       \ll (1+\beta)\log^2(2m)/m=o(\beta).
\]
For $\sigma\in\mathcal M_p$ write $d=H_{\rm b}(p)-h(\sigma)$.
Testing with independent bits shows that the minimum of
$d+\beta E_m/2$ is $O(\beta L)$.

Whenever $d=O(\beta L)$, the relative entropy of a $j$-word
against independent bits is at most $jd$. Pinsker's inequality
and the bound $j^2$ on the squared discrepancy give
\begin{equation}\label{eq:lin-short}
 \sum_{j=2}^r c_j v_j(\sigma)
   =v\sum_{j=2}^r jc_j+O(\sqrt d\,r^{3/2})
   =v\sum_{j=2}^r jc_j+o(1).
\end{equation}
For $r<j\le m$ divide the line into blocks of $k$ sites
and keep only complete blocks in each interval. At most $2k$
sites are lost. In the sum of expected squares with weights $c_j$
the discarded pieces alone cost $O(k^2/r)$ per site. If either
the original or the shortened long-interval energy per site is
$O(L)$, their difference is therefore
$O(k^2/r+k\sqrt{L/r})=o(1)$ by Cauchy--Schwarz.

Take a circle of $N$ blocks with $Nk>2m$ sites and consider all
starting sites. For the number $S_i$ of ones in block $i$ put
$A_i=(S_i-kp)/\sqrt k$. Write $A^\top M A$ for the total
shortened long-interval energy, using $\sqrt k A_i$ for each
complete block. The matrix $M$ is positive semidefinite and
circulant, with
\begin{equation}\label{eq:lin-mat}
        \|M\|\ll m,\qquad \operatorname{tr} M\ll NkL .
\end{equation}
For each $j$ at most $j$ starts cover any given block, and
a covered block contributes at most $j$ to the corresponding
row sum before multiplication by $c_j$. For the trace use that
the squared coefficient norm at each start is at most $j$.

\subsection{A Gaussian comparison with prescribed marginals}

Let $\zeta$ be the law of $(\operatorname{Bin}(k,p)-kp)/\sqrt k$
and $\Gamma$ the centered normal law of variance $v$. For a
positive semidefinite matrix $H$ write
\[
 \mathcal G(H)=\tfrac12\log\det(I+\beta v H).
\]
This is the negative logarithm of the Gaussian integral of
$\exp(-\beta Z^\top H Z/2)$ for independent coordinates of law
$\Gamma$, by orthogonal diagonalization.

\begin{lemma}\label{lem:lin-comp}
Uniformly in $N$ as $\beta\downarrow0$,
\begin{equation}\label{eq:lin-a}
 -\log\mathbb E_{\zeta^{\otimes N}}\exp(-\beta A^\top M A/2)
       \ge \mathcal G(M)-o(Nk\beta).
\end{equation}
There is a law $\tau$ on $N$ coordinates, each of law $\zeta$,
such that
\begin{equation}\label{eq:lin-b}
 D_{\rm KL}(\tau\Vert\zeta^{\otimes N})
      +\tfrac\beta2\mathbb E_\tau A^\top M A
       \le \mathcal G(M)+o(Nk\beta).
\end{equation}
\end{lemma}

\begin{proof}
Let $T$ be the increasing quantile map from $\Gamma$ to $\zeta$.
For $Z$ of law $\Gamma$ take $R=\sqrt{200v\log k}$ and
$\pi_0=\mathbb P(|Z|>R)\le2k^{-100}$. We will use
\begin{equation}\label{eq:lin-quantile}
       |T(z)-z|\le\delta=C_p k^{-1/2}\log^2 k
                         \qquad (|z|\le R).
\end{equation}
Indeed at a lattice point $u$ with $|u|\le2R+1$, Stirling's
formula gives the Gaussian density times the mesh $k^{-1/2}$,
with relative error $O_p(k^{-1/2}(1+|u|^3))$. This follows by
expanding the binary relative entropy at $p$ to second order.
The Gaussian mass of the cell centered at $u$ satisfies the same
estimate. Outside $2R$ both tails have mass $O_p(k^{-300})$,
using the exponential moment bound for the binomial and the
same expansion. Summing cells in the shorter tail at $|u|\le R+1$
therefore gives relative error $O_p(k^{-1/2}\log^{3/2} k)$,
since that Gaussian tail is at least $k^{-101}$ for large $k$.
The absolute logarithmic derivative of the Gaussian right tail
is bounded below on $[-1,\infty)$, by the Gaussian tail bound
at infinity and continuity on compact intervals. The left tail
has the reflected bound. Inverting the comparison and allowing
one mesh step proves \eqref{eq:lin-quantile}.

Set $\epsilon=L^{-2}$. For any positive semidefinite $H$ of
dimension at most $N$ satisfying \eqref{eq:lin-mat}, and independent
errors $e_i$ with $|e_i|\le\delta$ and
$|\mathbb E e_i|\ll\sqrt{\pi_0}$, we have
\begin{equation}\label{eq:lin-mgf}
 \log\mathbb E\exp\!\left(\frac{\beta e^\top H e}{2\epsilon^2}\right)
 \ll\frac{\beta}{\epsilon^2}
       \left(\delta^2\operatorname{tr}H+mN\pi_0\right).
\end{equation}
Separate the mean from the centered vector and bound the squared
norm by twice the sum of the two squared norms. For the centered
part use $\exp(\|y\|^2/2)=\mathbb E\exp(g^\top y)$ with a
standard normal vector $g$ and
$y=\sqrt{2\beta}\,H^{1/2}(e-\mathbb E e)/\epsilon$.
Conditional on $g$, Hoeffding's bound on the centered independent
coordinates gives at most $\exp(C\beta\delta^2g^\top H g/\epsilon^2)$.
The Gaussian log integral is $O(\beta\delta^2\operatorname{tr}H/
\epsilon^2)$ since $\beta\delta^2\|H\|/\epsilon^2=o(1)$.

For \eqref{eq:lin-a} couple $A_i=T(Z_i)$ using independent $Z_i$
of law $\Gamma$. Let $B=\{i:|Z_i|>R\}$ and $G$ its complement.
Minimize the quadratic form over arbitrary real entries on $B$.
The resulting matrix $H$ on $G$ satisfies $0\le H\le M_{GG}$,
and its extension $H^0$ by zeros satisfies
$M-H^0\ge0$, $\operatorname{rank}(M-H^0)\le|B|$.
Indeed project the columns of $M^{1/2}$ onto the orthogonal
complement of the span of its columns in $B$ and take their
Gram matrix. Consequently
\[
 A^\top M A\ge (1-\epsilon)Z_G^\top H Z_G-\epsilon^{-1}e^\top H e,
                 \qquad e=T(Z_G)-Z_G .
\]
Given $B$, these errors satisfy \eqref{eq:lin-mgf}, since
$T(Z_i)-Z_i$ has unconditional mean zero and bounded second moment.
Apply H\"older's inequality with exponents $1/(1-\epsilon)$ and
$1/\epsilon$. In the Gaussian factor drop the restriction to the
good coordinates' truncation intervals at cost
$(1-\pi_0)^{-|G|}$ before taking its power. Multiplying back by
the probability of $B$, its contribution is at most
\[
 \pi_0^{|B|}\exp\left(-(1-\epsilon)\mathcal G(H)
      +O\left(\frac{\beta}{\epsilon}
           (\delta^2 NkL+mN\pi_0)\right)\right).
\]
By the rank bound,
$\mathcal G(M)-\mathcal G(H)\le
 |B|\log(1+C\beta m)/2$, as is seen by conjugating the
added matrix by $(I+\beta vH^0)^{-1/2}$.
Summing over $B$ costs at most a factor
$(1+\pi_0\sqrt{1+C\beta m})^N$.
Its logarithm is $o(Nk\beta)$, as are the displayed error and
$\epsilon\mathcal G(M)$ since $\mathcal G(M)\ll\beta NkL$.
This proves \eqref{eq:lin-a}.

For \eqref{eq:lin-b} let $Z_0$ be centered Gaussian with
covariance $\Sigma=(v^{-1}I+\beta M)^{-1}$. Its coordinates
have a common variance $s^2$ by cyclic invariance. We have
$\Sigma\le vI$ and
\[
 0\le v-s^2\le\beta v^2M_{ii}\ll\beta kL .
\]
Put $W=\sqrt v\, Z_0/s$, and let $\tau$ be the law of
$A_i=T(W_i)$. All marginals are now exactly $\zeta$.
Writing relative entropy of a random vector for that of its law,
\begin{align*}
 D_{\rm KL}(\tau\Vert\zeta^{\otimes N})
   &\le D_{\rm KL}(W\Vert\Gamma^{\otimes N})
    \le D_{\rm KL}(Z_0\Vert\Gamma^{\otimes N})\\
   &=\mathcal G(M)-\tfrac\beta2\mathbb E Z_0^\top M Z_0 .
\end{align*}
The first step is data processing. The second removes the sum
of the marginal relative entropies, since rescaling preserves
relative entropy to the product of the vector's own marginals.

Set $e_i=(T(W_i)-W_i)\mathbf1_{\{|W_i|\le R\}}$.
Under the reference product Gaussian law these errors satisfy
\eqref{eq:lin-mgf}. The relative entropy inequality transfers the
estimate to the law of $W$, giving
\[
 \frac{\mathbb E e^\top M e}{Nk}
 \ll\epsilon^2 L+\delta^2 L+m\pi_0/k=O(L^{-3}).
\]
The discarded errors have expected square per coordinate
$O_p(k\pi_0)$ by the bounded range of $T$ and the Gaussian tail.
Their energy per site is $O_p(m\pi_0)$ by the operator norm bound.
Rescaling $Z_0$ to $W$ costs $O_p((\beta kL)^2 L)$ in the
energy per site of the difference, since
$\mathbb E Z_0^\top M Z_0\le v\operatorname{tr}M$.
It follows that
\[
  \frac{\mathbb E(A-Z_0)^\top M(A-Z_0)}{Nk}=O_p(L^{-3}).
\]
The cross term with $Z_0$ is $O_p(1/L)$ per site by
Cauchy--Schwarz, proving \eqref{eq:lin-b}.
\end{proof}

\subsection{From the block comparison to a Fourier integral}

Take $Nk$ successive sites of a maximizing law at range $m$.
The relative entropy of these sites against independent bits of
density $p$ is at most $Nk\,d$. Passing to the block counts
can only decrease it. Apply the finite Gibbs variational inequality
and \eqref{eq:lin-a} to the shortened long intervals.
For the reverse comparison take the block totals from
\eqref{eq:lin-b}, using independent uniform arrangements within
blocks given their counts. Concatenate independent copies of
the resulting $Nk$-word and take a uniform phase. Its density is
$p$, and its entropy deficit per site is exactly
$D_{\rm KL}(\tau\Vert\zeta^{\otimes N})/(Nk)$, since the conditional
arrangements agree with those under independent bits.
Both terms on the left of \eqref{eq:lin-b} are nonnegative.
Thus the deficit is $O(\beta L)$ and the shortened energy per
site is $O(L)$.

In both directions we take $N\to\infty$ at fixed $\beta$ first,
so windows crossing the circular seam cost $o_N(1)$ per site
at fixed range. We can therefore apply \eqref{eq:lin-short} and
the long-interval replacement estimate. We obtain
\begin{equation}\label{eq:lin-block}
 H_{\rm b}(p)-P_{\beta,m}(p)
   =\frac{\beta v}{2}\sum_{j=2}^r jc_j
      +\lim_{N\to\infty}\frac{\mathcal G(M)}{Nk}+o(\beta).
\end{equation}
The determinant limit exists by diagonalizing the circulant
matrix, whose finite list of convolution coefficients at fixed
$k,m$ is independent of $N$ for all sufficiently large $N$.

To combine the two terms, realize each independent Gaussian block
variable as a sum of $k$ independent variables of law $\Gamma$
divided by $\sqrt k$. This embeds $M$ as a matrix $M_0$ on $Nk$
coordinates with the same nonzero eigenvalues. Let $K$ be the
matrix of the full energy on the circle with all sites retained
and all lengths $2,\ldots,m$. We claim that
\[
 \frac{\mathcal G(K)-\mathcal G(M_0)}{Nk}
             =\frac{\beta v}{2}\sum_{j=2}^r jc_j+o(\beta).
\]
Indeed test the Gaussian Gibbs law of each matrix in the variational
formula for the other. For either $H=K$ or $H=M_0$ the covariance
$\Sigma_H=(v^{-1}I+\beta H)^{-1}$ satisfies
$0\le vI-\Sigma_H\le\beta v^2 H$. The omitted ends of the long
intervals have expected squared sum $O(k)$ per window under
either law. Their weighted cost per site is $O(k/r)$, and the
cross term costs $O(\sqrt{Lk/r})$ by the trace bounds. Both
are $o(1)$. Every entry of either matrix is $O(L)$ since at
most $j$ intervals at each length include a given site. Thus
the deficit from $jv$ of the variance on a short interval of
length $j$ is $O(\beta j^2 L)$ under either law, giving total
error $O(\beta rL)=o(1)$ per site before multiplication by
$\beta/2$. This proves the claim.

The Fourier eigenvalue of $K$ at angle $\theta=2\pi a/(Nk)$
is $\sum_{j=2}^m c_j(1-\cos(j\theta))/(1-\cos\theta)$, with
its continuous value at zero. Let $N\to\infty$ in
\eqref{eq:lin-block}. Extending the symbol to all lengths costs
$O(\sqrt{\beta/m})=o(\beta)$, by integration of
$\log(1+C\beta/(m\theta^2))$ on $[0,\pi]$.
With the finite-range pressure estimate this yields
\begin{equation}\label{eq:lin-integral}
 H_{\rm b}(p)-P_\beta(p)
   =\frac1{2\pi}\int_0^\pi\log(1+\beta v\Lambda(\theta))\,d\theta
          +o(\beta),
\end{equation}
where
\[
 \Lambda(\theta)=\sum_{j\ge2} c_j
                \frac{1-\cos(j\theta)}{1-\cos\theta}.
\]

\subsection{Evaluation of the constant}

\begin{proof}[Proof of Theorem~\ref{th:linear}]
On $0<\theta\le\pi$ the difference $\Lambda(\theta)-\pi/\theta$
is bounded. Indeed, the Fourier series of a quadratic gives
\[
 A(\theta)=\sum_{j\ge1}\frac{1-\cos(j\theta)}{j^2}
              =\pi\theta/2-\theta^2/4 .
\]
The series from replacing $j^{-2}$ by $c_j$ for $j\ge2$
converges uniformly after division by $1-\cos\theta$, since
$c_j-j^{-2}=O(j^{-4})$ and
$1-\cos(j\theta)\le j^2(1-\cos\theta)$.
Integrating by parts with
$1/(1-\cos\theta)=-(\cot(\theta/2))'$ gives
\begin{align*}
 \int_b^\pi\frac{A(\theta)}{1-\cos\theta}\,d\theta
   &=A(b)\cot(b/2)-(\pi-b)\log\sin(b/2)\\
   &\quad+\int_b^\pi\log\sin(\theta/2)\,d\theta
      =\pi(1-\log b)+o(1)
\end{align*}
as $b\downarrow0$, using
$\int_0^\pi\log\sin(\theta/2)\,d\theta=-\pi\log2$.
The mean of $(1-\cos(j\theta))/(1-\cos\theta)$ on $[0,\pi]$
is $j$ by orthogonality of exponentials. Removing the $j=1$
term, we obtain
\begin{align*}
 \frac1\pi\int_0^\pi(\Lambda(\theta)-\pi/\theta)\,d\theta
   &=-\log\pi+\sum_{j\ge2}j(c_j-j^{-2})\\
   &=\log(2/\pi)-\gamma,
\end{align*}
where we used
$\sum_{j=2}^m jc_j=\log 2+(m+1)\log m-m\log(m+1)$.

For $a=\beta v$,
\[
 \frac1\pi\int_0^\pi\log(1+a\pi/\theta)\,d\theta
                 =(1+a)\log(1+a)-a\log a .
\]
The difference of the logarithms in this integral and
\eqref{eq:lin-integral}, divided by $a$, is bounded in absolute
value by $|\Lambda(\theta)-\pi/\theta|$. Dominated convergence
now gives \eqref{eq:lin-local}.

The bound \eqref{eq:localzero} is uniform in $p$. It permits
another application of dominated convergence to integrate
\eqref{eq:lin-local} after subtracting the entropy and the
logarithmic term and dividing by $\beta$. Theorem~\ref{th:formula},
$\int_{-2}^2v(x)\,dx=8/\pi^2$ and $B_0=8\log\pi/\pi^2$
give \eqref{eq:lin-global}. Finally, bound the one-sided derivatives
by the secant slopes to $(1-\epsilon)\beta$ and $(1+\epsilon)\beta$
using convexity. First let $\beta\downarrow0$ for fixed
$0<\epsilon<1$ after subtracting the leading logarithm, then
let $\epsilon\downarrow0$. This gives \eqref{eq:lin-der} for both
one-sided derivatives. Differentiability for positive $\beta$
is proved independently below.
\end{proof}

One may also write the coefficient as
\[
 C_*=\frac{2\operatorname{Si}(\pi)}{\pi}
   +\frac4{\pi^2}\big(\log(2\pi)-2-\operatorname{Ci}(\pi)\big)
       =1.08341731418\ldots ,
\]
where $\operatorname{Ci}(a)=\gamma+\log a+
\int_0^a(\cos u-1)\,du/u$ for $a>0$. Indeed let $A(a),B(a)$
be the integrals on $[0,1]$ of $\log u$ times $\sin(au)$ and
$\cos(au)$, respectively. Integration by parts gives
$aA(a)=\operatorname{Ci}(a)-\gamma-\log a$ and
$aB(a)=-\operatorname{Si}(a)$. Substitution $x=2\cos(\pi p)$
and reflection $p\mapsto1-p$ give
$\int_{-2}^2 v(x)\log v(x)\,dx=4\pi(A''(\pi)-B'(\pi))$.
Differentiation and \eqref{eq:lin-C} give the displayed value.

\section{Uniqueness at irrational density}

The result needed for the derivative of the free energy is
uniqueness for almost every density at each fixed positive power.

\begin{theorem}\label{th:unique}
For every $\beta>0$ and every irrational $p\in(0,1)$, the maximum
in \eqref{eq:P} is attained by a unique stationary law.
\end{theorem}

\subsection{A joining with count differences at most one}

Fix a density $p$ and two ergodic maximizers $\sigma,\tau$.
Such ergodic maximizers suffice. Indeed by ergodic decomposition
the energy with centering $p$ integrates the component energies
with that same centering. Every component of density $q\ne p$
has infinite such energy since its $j$th second moment is at least
$j^2(q-p)^2$. Thus almost every component has density $p$.
The entropy rate is affine under ergodic decomposition, so almost
every component of a maximizing process maximizes as well.

\begin{lemma}\label{lem:join}
There is an ergodic stationary joining $(X,Y)$ of $\sigma,\tau$
such that at every site, conditional on the joint strict past, each
coordinate has its own one-step conditional law given its own past,
and the two Bernoulli variables are coupled by a common uniform
threshold. Moreover, almost surely for every $a<b$ in $\mathbb Z$,
\[
       \left|\sum_{a\le i<b}(X_i-Y_i)\right|\le1 .
\]
If $\sigma\ne\tau$, there is a stationary process $D_i\in\{0,1\}$,
measurable from the joint strict past at $i$, satisfying
$D_{i+1}-D_i=X_i-Y_i$.
\end{lemma}

\begin{proof}
Write $g_\sigma,g_\tau$ for the conditional probabilities of a one
given the infinite past, chosen measurably. Start at time zero with
independent pasts and generate each next pair by comparing a common
fresh uniform variable to these two probabilities. Both full
marginals are their prescribed stationary laws. Take a weak limit
of Ces\`aro averages under forward shifts. The conditional rule
holds in this stationary limit: test against any cylinder of the
past, replacing each $g$ by its conditional expectation given the
last $k$ symbols. The four conditional pair probabilities are
Lipschitz functions of the two parameters. The resulting error
tends to zero in $L^1$ uniformly in the shifts, by the fixed
marginals and martingale convergence. The finite tests pass to the
weak limit.

Select an ergodic component. The marginals are unchanged almost
surely by their ergodicity. The conditional rule also persists:
invariant events are measurable modulo null sets in the joint strict
past, by approximating with cylinders and shifting these into the
past. Disintegrate the countable collection of cylinder tests
against the invariant sigma field.

Use a fair independent parity at zero and update it in both
directions by
$R_{i+1}=R_i+X_i+Y_i\pmod2$, $R_i\in\{0,1\}$.
The augmented process is stationary, with each $R_i$ independent
of the entire pair. Set
\[
 A_i=\left\lfloor\frac{R_i+X_i+Y_i}{2}\right\rfloor,\qquad
 B_i=X_i+Y_i-A_i.
\]
Both outputs have density $p$. Given the joint strict past and
$R_i$, each output past is determined, and the two conditional
Bernoulli parameters of the outputs are precisely the original
two parameters in some order. This follows because, under the
common threshold, the minimum and maximum of the input bits
have the smaller and the larger parameter, respectively.
By conditioning, $h(A)+h(B)\ge h(\sigma)+h(\tau)$.

On any interval the two new counts have the original sum and
differ by at most one, by telescoping the parity recursion.
Their sum of squared discrepancies therefore never increases
and decreases strictly whenever the original counts differ by
at least two. All weights $c_j$ for $j\ge2$ are strictly positive.
Maximality forces the stated bound on all intervals simultaneously.

For distinct marginals the increments $X_i-Y_i$ are nonzero with
positive probability. Define
\[
       D_i=\sup_{a\le i}\sum_{j=a}^{i-1}(X_j-Y_j).
\]
The empty sum is included. By the bound just proved the two-sided
partial sums have range of width one, and by ergodicity both levels
have already occurred in each infinite past. Thus $D_i$ records
height above the lower level and has the required increments.
\end{proof}

\subsection{Entropy from exchanges at equal heights}\label{sec:switch}

We show that the two ergodic maximizers in the preceding coupling
must agree if $p$ is irrational. The key point is the cost of changing
from one path to the other. A random choice of the place of change in
a block of length $L$ can contribute almost $\log L$ to the entropy of
each new path. The change in energy also has logarithmic order, but
its coefficient depends on the \emph{mean} height difference. We can
make this mean arbitrarily small by translating one path.

Suppose, then, that $\sigma\ne\tau$ are ergodic maximizers of
$h-\beta E/2$ at density $p$. Use the stationary ergodic coupling
$X,Y$ just constructed, and write
\[
 \mathcal F_i=\sigma(X_j,Y_j:j<i),\qquad
 D_{i+1}-D_i=X_i-Y_i,\qquad D_i\in\{0,1\}.
\]
Here $D$ is stationary with the pair, and $D_i$ is
$\mathcal F_i$-measurable. The two conditional entropies
$H(X_i\mid\mathcal F_i)$ and $H(Y_i\mid\mathcal F_i)$ are $h(\sigma)$
and $h(\tau)$, respectively. We use natural logarithms throughout.

Choose integers $d\ge0$ and $b$ so that
\[
 a=\mathbb E D_0-dp+b,\qquad |a|<1,\qquad \beta a^2<2.
\]
This is possible by irrationality. Put
\[
 W_i=Y_{i+d},\qquad
 F_i=D_i-\sum_{j=i}^{i+d-1}Y_j+b.
\]
Then $F$ is a bounded stationary ergodic integer process with mean
$a$ and increments $F_{i+1}-F_i=X_i-W_i$. Write $K$ for a bound on
$|F_i|$. We have $\mathbb P(F_0=0)>0$. Otherwise the path, with
increments in $\{-1,0,1\}$, has constant strict sign, deterministic
by ergodicity, contradicting $|a|<1$.

Fix
$0<\varepsilon<\rho<1/2$ small enough that
\begin{equation}\label{eq:switch-gap}
  2\left(1-\frac{H_{\rm b}(\rho)}{\log 2}\right)>
      \beta(a^2+K^2\varepsilon).
\end{equation}
By ergodicity choose a fixed positive integer $R$ such that
\[
 \mathbb P(F_i\ne0\text{ for all }0\le i<R)\le\varepsilon.
\]
We keep $d,b,\varepsilon,\rho,R$ fixed as $L$ tends to infinity
through powers of two.

\subsubsection{The exchange process}
Divide $\mathbb Z$ into consecutive blocks of length $L$ with a
uniform random offset. In every block independently choose a candidate
$T$ uniformly among its middle $L/2$ sites. The offset and candidate
choices are independent of the input pair. If there is a zero of $F$
in $[T,T+R)$, switch at the first such zero. Otherwise skip this
candidate. Take $L>4(R+d+1)$, so these searches stay inside their
blocks. Conditional on the entire candidate schedule, the probability
that any specified search fails is at most $\varepsilon$.

Let $S_{-1}$ be an independent uniform sign, and extend it to the
whole line by changing the sign from $S_{i-1}$ to $S_i$ exactly at
the switch sites $i$. Set
\[
 (A_i,B_i)=
 \begin{cases}
 (X_i,W_i)&S_i=1,\\
 (W_i,X_i)&S_i=-1 .
 \end{cases}
\]
Given the inputs and schedule, each $S_i$ is a uniform sign, so this
construction is stationary and both outputs have density $p$.
The condition $F_i=0$ at switches gives the identity
\[
       A_i-B_i=S_{i+1}F_{i+1}-S_iF_i.
\]

\subsubsection{Energy of the two outputs}
Write $v_j(A)$ for the variance of the number of particles in the
first $j$ sites of $A$, and similarly for the other processes. The
two counts have the same sum before and after switching. Using their
differences $F_j-F_0$ and $S_jF_j-S_0F_0$ gives exactly
\[
 v_j(A)+v_j(B)-v_j(X)-v_j(W)
   =2\mathbb E\!\left[F_0F_j\mathbf 1_{\{S_0\ne S_j\}}\right].
\]
In particular the two output energies are finite. Let $I_j$ indicate
an odd number of \emph{candidates} in $(0,j]$. For $j\le L$,
\[
 \mathbb E I_j=\frac jL+O(j^2/L^2),\qquad
 \mathbb P\big(I_j\ne\mathbf 1_{\{S_0\ne S_j\}}\big)
       \le\varepsilon j/L+2R/L .
\]
Indeed the expected number of candidates is $j/L$ by stationarity.
The interval meets at most two blocks, and conditional on the offset
the chance of hitting both is at most $(2j/L)^2$. For the second
bound count failed candidates inside the interval and candidates
within $R$ sites before either endpoint. These are the only ways to
change the parity.

The ideal indicator $I_j$ is independent of $F$. By ergodicity the
Ces\`aro means of $\mathbb E[F_0F_j]$ tend to $a^2$. Since
$c_j=-\log(1-j^{-2})=j^{-2}+O(j^{-4})$, summation by parts yields
\[
    \sum_{j=2}^L jc_j\mathbb E[F_0F_j]
          =a^2\log L+o(\log L).
\]
The terms with $j>L$ cost $O(K^2/L)$, and the quadratic error in
$\mathbb E I_j$ and the endpoint errors together cost
$O(K^2(1+R)/L)$. We obtain
\begin{equation}\label{eq:switch-energy}
 E(A)+E(B)-E(\sigma)-E(\tau)
    \le 2\big(a^2+K^2\varepsilon+o(1)\big)\frac{\log L}{L}.
\end{equation}

\subsubsection{Entropy conditional on the schedule}
For this calculation fix the offset so that the blocks start at
multiples of $L$. This gives the same entropy rates as the stationary
construction. Indeed the finitely many offset laws are translates,
and removing the conditioning costs at most $\log L$ in the entropy of
any finite string. Use $m$ consecutive blocks starting at zero, and
denote their candidate positions by $\mathcal T=(T_1,\ldots,T_m)$.
We claim
\begin{equation}\label{eq:switch-base}
\begin{split}
 &H(A_{[0,mL)}\mid\mathcal T)+H(B_{[0,mL)}\mid\mathcal T)\\
 &\hspace{10mm}\ge mL\big(h(\sigma)+h(\tau)\big)
                    -2m(R+d+1)\log 2 .
\end{split}
\end{equation}
To see this, fix the schedule and use the chain rule. Omit the sites
in $[T,T+R+d]$ for every candidate. At any other site $i$, all
searches started by time $i$ finished before $i-d$. Each tested
$F_j$ is measurable with respect to $\mathcal F_{j+d}$. Hence $S_i$
and all preceding signs from time zero are determined by
$\mathcal F_i$ and the initial sign. In particular the last $d$
sites before $i$, to the extent present in our string, have the same
sign as at $i$.

For the output currently reading $X_i$, its whole past in the string
is therefore known from $\mathcal F_i$ and the initial sign. Any
earlier reading of $W_j=Y_{j+d}$ in this output has $j+d<i$.
For the output currently reading $W_i$, its past is known from
$\mathcal F_{i+d}$ and the initial sign. In the chain rule first
condition further on $S_i$ and the initial sign, and then, on each
of the two sign events, condition further on the indicated past of
the input pair. The sign event is already measurable given either
of these pasts and the initial sign. Thus the sum of the two lower
bounds, averaged over the sign events, is
\[
 H(X_i\mid\mathcal F_i)+H(Y_{i+d}\mid\mathcal F_{i+d})
     =h(\sigma)+h(\tau).
\]
Here we used independence of the schedule and initial sign from the
inputs. The omitted sites cost at most $2\log 2$ each, proving
\eqref{eq:switch-base}.

\subsubsection{Information in the switch position}
For either one of the outputs, let $Z$ be its restriction to a given
block and $T$ the candidate in that block. We show that
\begin{equation}\label{eq:switch-info}
 I(Z;T)\ \ge\
 \left(1-\frac{H_{\rm b}(\rho)}{\log 2}\right)\log L-O(1).
\end{equation}
The two distinct ergodic input laws differ on a cylinder event.
Thresholding its empirical frequency on a string of length $w$
identifies the law with error tending to zero under either input as
$w\to\infty$. We will apply this test to the raw input strings at
deterministic locations, with no conditioning on successful switches.

Reveal the binary digits of the candidate's index in the middle
half of the block from most to least significant. Conditional on
any prefix, $T$ is uniform on an interval $[u,u+M)$ of dyadic length
$M$, independently of the inputs. To predict the next bit, use the
test on two output strings of length $w=\lfloor\alpha M\rfloor$
starting at $u$ and $u+M/2$, where $0<\alpha<1/4$ is fixed and small.
Predict the first half if the two classifications differ and the
second half otherwise.

Except for at most $2w+R+2$ candidate positions, a successful
switch for a first-half candidate lies between the two strings, and
a successful switch for a second-half candidate comes after both.
No other block can switch here. The error probability is at most
\[
    \varepsilon+2\alpha+(R+2)/M+o_{M\to\infty}(1).
\]
The last term bounds the probability of any wrong classification
among the four raw input strings at the two specified locations.
This union bound applies regardless of how the identities of the
observed strings depend on the inputs. Choose $\alpha$ so that
$\varepsilon+2\alpha<\rho$. All but a bounded number of the final
bits now have prediction error at most $\rho$, uniformly in the
prefix and the block. The binary entropy bound for each such bit
and the chain rule prove \eqref{eq:switch-info}.

The candidates are independent. Consequently the mutual information
of the whole output string with $\mathcal T$ is at least the sum of
the blockwise mutual informations, by subadditivity of conditional
entropy. Apply this to each output and combine with
\eqref{eq:switch-base}. Dividing by $mL$ and letting $m\to\infty$ gives
\[
 h(A)+h(B)-h(\sigma)-h(\tau)
 \ge 2\left(1-\frac{H_{\rm b}(\rho)}{\log 2}\right)\frac{\log L}{L}
       -O(1/L).
\]
By \eqref{eq:switch-gap} and \eqref{eq:switch-energy}, for large $L$
the two outputs have larger total value of $h-\beta E/2$ than the
two maximizers. This contradiction proves uniqueness among ergodic
maximizers and completes the proof of Theorem~\ref{th:unique}.

\begin{corollary}\label{cor:finite-phases}
At a reduced rational density $p=r/q$ in $(0,1)$, the set of
maximizers of \eqref{eq:P} is a simplex with at most
\[
       \max\left\{1,\left\lfloor\frac{1}{q}
                                  \sqrt{\frac{\beta}{2}}\right\rfloor
           \right\}
\]
ergodic vertices. Thus the maximizing law is unique for
$\beta<8q^2$. For fixed $\beta$ only finitely many densities can
have more than one maximizer, and for $\beta<32$ there are none.
\end{corollary}
\begin{proof}
Take any $m\ge2$ distinct ergodic maximizers. Couple all $m$
processes by the construction of Lemma~\ref{lem:join}, starting
with independent pasts and using the same uniform variable for
all $m$ coordinates at each step. The construction passes to
stationary limits and ergodic components as before, since the
probability of each output vector is a Lipschitz function of the
$m$ input parameters. Each ordered pair $u,v$ then has a height
$D^{uv}$ as in the lemma. Put $D^{uu}=0$.
For every triple the integer
$D_i^{uv}+D_i^{vw}-D_i^{uw}$ has zero increments, so it is
constant almost surely by ergodicity. Consequently, writing
$\theta_u=\mathbb E D_0^{u1}$, we have
\[
      \mathbb E D_0^{uv}=\theta_u-\theta_v\pmod 1.
\]
For each distinct pair the switching argument precludes
$|\mathbb E D_0^{uv}-dp+b|<\min\{1,\sqrt{2/\beta}\}$
for integers $d\ge0,b$. The set of values of $dp-b$ is
$q^{-1}\mathbb Z$. Since each point is within $1/(2q)<1$
of this lattice, the $\theta_u$ on the circle of circumference
$1/q$ must have pairwise distance at least $\sqrt{2/\beta}$.
Summing the successive circular gaps gives
$m\sqrt{2/\beta}\le 1/q$.
This bounds every finite collection. The assertion about the
simplex follows by uniqueness of ergodic decomposition and
affinity of the objective on measures of finite energy and
fixed density.
\end{proof}

\section{The degree under a positive power}

\subsection{A conditional exchange law}

We show that for $0<p<1$ no maximizing law can be shared by two
different positive powers. This will give strict convexity of
the free energy.

\begin{lemma}\label{lem:gibbs}
Let $\sigma$ maximize \eqref{eq:P} with $0<p<1$. Condition on the
sum of $\eta_0,\eta_1$ and all other sites. On the event
$\eta_0+\eta_1=1$, the probability of $10$ is
\begin{equation}\label{eq:gibbs}
   (1+e^{\beta D/2})^{-1},\qquad
   D=2\sum_{j\ge2}c_j
      \left(\sum_{i=-j+1}^{-1}\eta_i-\sum_{i=2}^{j}\eta_i\right).
\end{equation}
\end{lemma}
\begin{proof}
The series converges absolutely almost surely and in $L^1$
by Cauchy--Schwarz, since $\sum_j c_j\sqrt{v_{j-1}}<\infty$.
The two intervals of length $j$ separating sites 0 and 1 end
at 0 and start at 1 respectively. The change of their total
squared discrepancy from replacing $01$ by $10$ is twice the
difference of counts in parentheses.

Write $\mathcal G$ for the conditioning sigma field,
$B=\mathbf1_{\{\eta_0+\eta_1=1\}}$, $Z=\mathbf1_{\{10\}}$ and
$r=\mathbb P(Z=1\mid\mathcal G)$.
Fix a cylinder function $q$ of this environment taking values
in $[0,1]$. At the pairs starting at multiples of $L$, for $L$
larger than twice its range plus four, keep the pair sums and,
when the sum is one, redraw the order with probability $q$ of
$10$. Draw independently given the untouched sites and pair sums,
then apply a uniform offset modulo $L$. The new law $\sigma'$ is
stationary with density $p$.

The entropy gain, multiplied by $L$, is at least
\[
      \mathbb E[B(H_{\rm b}(q)-H_{\rm b}(r))]-o_{L\to\infty}(1).
\]
Indeed in a long finite string record the untouched sites and
selected pair sums first. Their law is unchanged. For the original
pairs, bound the remaining entropy above by the sum of their
conditional entropies given the individual environments out to
distance $\lfloor L/3\rfloor$. For the redrawn pairs conditioning
on all untouched sites and pair sums gives exactly the individual
new entropies. Boundary losses vanish per site at fixed $L$.
Then use martingale convergence and note that a random offset
does not affect entropy rate.

For the energy,
\[
    L\big(E(\sigma')-E(\sigma)\big)
          =\mathbb E[B(q-r)D]+o_{L\to\infty}(1).
\]
In a given interval only cut pairs at its two ends can change
its count. Adding the single-pair differences leaves at most
one cross term bounded by two, possible only for lengths at least
$L$ and for at most one residue of the starting site modulo $L$.
Thus after multiplication by $L$ the error is bounded by
$2\sum_{j\ge L} c_j$. The single-pair terms are absolutely
summable in expectation as above.

By maximality, replacing $r$ by $q$ cannot increase the expectation
of $B[H_{\rm b}(r)-\beta rD/2]$. Approximation by cylinder
functions gives the same assertion for measurable $q$. The
pointwise maximizer is unique and given by \eqref{eq:gibbs}.
\end{proof}

If a law maximized for two different positive $\beta$, then
$D=0$ whenever the pair sum is one, and the conditional order
would be fair. Stationarity would imply invariance under all
adjacent transpositions. In an exchangeable binary process the
common covariance of distinct sites is nonnegative by considering
the variance of arbitrarily long sums. Thus $v_j\ge jp(1-p)$,
contradicting finite energy. Since the supremum of affine functions
can be affine on an interval only if an interior maximizer also
maximizes at the endpoints, $P_\beta(p)$ is strictly convex in
$\beta$ for every $0<p<1$.

\subsection{Differentiation and degree counts}

By Theorem~\ref{th:unique} and Corollary~\ref{cor:finite-phases}
the local maximizer $\sigma_{\beta,p}$ is unique except possibly
at a finite set of densities for each $\beta>0$. It is continuous
at all points of uniqueness as a function of the two parameters,
in the sense that every choice of maximizing laws at converging
parameters tends to it. Indeed, $P_\beta(p)$ is jointly continuous
by Lemma~\ref{lem:continuity}, Theorem~\ref{th:formula} and uniform
energy bounds at maximizers on compact positive $\beta$ intervals.
Every subsequential weak limit maximizes by upper semicontinuity
of entropy and lower semicontinuity of energy. Both quantities must
converge individually, since their weighted difference converges.
The local maximizing law therefore defines a measurable field,
unique up to null sets.

The derivative of the local pressure with respect to $\beta$ at
a point of uniqueness equals $-E(\sigma_{\beta,p})/2$:
use the maximizing laws at the two ends of a difference quotient
to bound it from both sides. Since $p(x)$ is irrational for almost
every $x$, dominated convergence gives
\begin{equation}\label{eq:der}
    F'(\beta)=-\tfrac12\left(
          B_0+\int_{-2}^2 E(\sigma_{\beta,p(x)})\,dx\right).
\end{equation}
The derivative is continuous by the same argument. Strict convexity
follows from the local result, and Proposition~\ref{prop:fluctuations}
below gives a quantitative lower bound on curvature.
By Theorem~\ref{th:ldp}, the complement of any neighborhood of
$dx\,\sigma_{\beta,p(x)}$ has probability at most $e^{-c\sqrt n}$
for some $c>0$ for large $n$. Thus $\Xi_n$ converges to that field
almost surely under any coupling across ranks.

\subsection{Local laws on shrinking spatial windows}

The variational formula determines local statistics on intervals
whose macroscopic length tends to zero. A spatial average is
essential to the statement below.

\begin{proposition}\label{prop:local}
Fix $-2<x<2$ at which the maximizing law $\sigma_{\beta,p(x)}$
is unique. Let $J_n$ be an interval of $w_n$ sites centered at
$\lfloor tx\rfloor$, where
\[
       \sqrt t\log^3 t=o(w_n),\qquad w_n=o(t).
\]
For any neighborhood $\mathcal O$ of this law,
\[
 \mathbb P_{n,\beta}\left\{\frac1{w_n}\sum_{i\in J_n}\delta_{S^i\eta}
                    \notin\mathcal O\right\}\le e^{-c w_n}
\]
for some $c>0$ and all large $n$.
\end{proposition}
\begin{proof}
Restrict first to $I_n\le At$ as in Section~4. Every subsequential
limit of such window measures is stationary, with density $p(x)$
by the height bound and the hypotheses on $w_n$. On the compact
set of these candidate laws outside $\mathcal O$, the value of
$h-\beta E/2$ is bounded strictly below $P_\beta(p(x))$.
We may take $\mathcal O$ open. The continuous functions
\[
  \sigma\longmapsto H_l(\sigma)/l
       -\tfrac\beta2\sum_{j=2}^l c_jv_j(\sigma)
\]
decrease to this objective on stationary laws. Compactness gives
the same strict bound, with a smaller gap, for one fixed $l$.
Cover the compact set by finitely many small neighborhoods
specified by the $l$-word probabilities, with convex constraints
on these probabilities, throughout which this gap persists.
Here the variances may be evaluated with the fixed center $p(x)$.
For large $n$ these sets cover all exceptional window measures
under consideration by subsequential compactness.

Use the Gibbs law conditioned on one such set and on $I_n\le At$.
The entropy of the word on $J_n$ is at most $w_n H_l/l+O(l)$
by \eqref{eq:wordconditional}, with $H_l$ taken under its averaged
cyclic law. This law has the required word probabilities up to
$O(l/w_n)$ by convexity. For the energy keep only lengths through
$l$ inside $J_n$. Replacing the centering by $p(x)$ and restoring
end windows costs $o(w_n)$. Thus the contribution to log weight is
at most $w_n(P_\beta(p(x))-c)$ for some $c>0$, apart from the
global constant in \eqref{eq:hook}.

Apply the upper bound of Section~4 separately on the two remaining
intervals. In the join estimate take $A_r$ only over intervals
contained in the corresponding region, since every prefix and
suffix counted there is such an interval. The two costs do not
use any term inside $J_n$. The total error is
$O_\beta(\sqrt t\log^3t)=o(w_n)$, and the integral removed from
the pressure multiplied by $t$ is $w_nP_\beta(p(x))+o(w_n)$.
Subtract the unrestricted log partition function using
Theorem~\ref{th:main}, sum the finite cover and restore the
exponentially small discarded probability.
\end{proof}

At $\beta=2$ the maximizing process is the discrete sine process
at every density. Its kernel at separation $j\ne0$ is
$\sin(\pi pj)/(\pi j)$, with diagonal $p$. Indeed the bulk limit
of Borodin, Okounkov and Olshanski \cite[Theorem~3]{BOO} gives
this limit for the expected field by dominated convergence.
The unique zero of the rate function identifies the maximizing
law almost everywhere, and continuity extends the identity to all
densities since $\beta<32$. At fixed $p$ the maximizing laws tend
to the independent Bernoulli law as $\beta\downarrow0$, since
their entropy rates tend to $H_{\rm b}(p)$ by \eqref{eq:localzero}.
As $\beta\to\infty$ their energies approach the minimum by
comparison with the rounded law. At irrational $p$ this forces
convergence to that law by the count argument in Section~\ref{sec:spin}.

\subsection{Fourier decay and concentration on short intervals}

\begin{proposition}\label{prop:fluctuations}
Write $X=\log f^\lambda$, $t=\sqrt n$. Fix a compact interval
$K\subset(0,\infty)$, $A>0$ and an integer $m>\max(1,A)$.
For all large $n$, $\beta\in K\cup\{0\}$ and $0<|u|\le 2n^A$,
\begin{equation}\label{eq:fourier}
 \left|\mathbb E_{n,\beta} e^{iuX}\right|
       \le\exp\left[-ct\min\{u^2,|u|^{-1/(2m)}\}\right],
\end{equation}
where $c>0$ depends only on $K,A,m$. Consequently
$F_n''(\beta)=\operatorname{Var}_{n,\beta}(X)/t\ge 2c$, and
$F$ is strongly convex on $K$. For $w\ge n^{-A}$,
\[
 \sup_{a\in\mathbb R}\mathbb P_{n,\beta}\{X\in[a,a+w]\}
                         \le C_{K,A} w n^{-1/4}.
\]
In every fixed base $b>1$ the significand of $f^\lambda$ has
limiting density $1/(x\log b)$ on $[1,b)$.
\end{proposition}
\begin{proof}
We use exchanges preserving rank. For instance $0110$ and $1001$
have the same number of particles and the same first moment.
For higher frequencies we need exchanges whose interaction decays
faster with distance. Take the complementary words of length
$q=2^m$ with entries $(1\pm a_j)/2$, where
\[
       \sum_{j=0}^{q-1} a_j z^j=\prod_{h=0}^{m-1}(1-z^{2^h}).
\]
The coefficients are signs. The moments $M_k=\sum_j a_j j^k$
vanish for $k<m$, with $M_m\ne0$. Hence these words too may
be interchanged without changing rank.

Each interchange changes $X$ by $O_m(1)$. Indeed use the dimension
formula $n!\prod_{a<b}(x_a-x_b)/\prod_a(x_a+M)!$ with
$x_a=\lambda_a-a$, $1\le a\le M$. The factorial ratio tends to
one as $M\to\infty$ by $M_0=M_1=0$. The internal contribution
is fixed and an exterior particle at relative position $y$
contributes $\sum_j a_j\log|y-j|=O_m(|y|^{-m})$ at infinity.
The mixed difference for two interchanges at distance $r$ is
\begin{equation}\label{eq:mixed}
 J(r)=\sum_{j,k}a_j a_k\log(r+k-j)
    =\frac{(-1)^{m+1}}{2m}\binom{2m}{m}M_m^2 r^{-2m}
            +O_m(r^{-2m-1})
\end{equation}
by Taylor expansion. There are no higher mixed terms.

Use disjoint groups starting in $q\mathbb Z\cap[-t,t]$.
Except with probability $e^{-\alpha t}$ there are at least
$\alpha t$ interchangeable groups, for some fixed $\alpha>0$.
For $\beta>0$, every local maximizing law at interior density gives
positive mass to every nonempty cylinder. By Lemma~\ref{lem:gibbs}
adjacent transpositions preserve null sets, and almost surely there
are infinitely many zeros and ones, so countably many finite
permutations of the cylinder cover a set of full measure.
Form a fixed word containing disjoint copies of one exchange word
at offsets representing all residues modulo $q$. Each occurrence
starting in $[-t/2,t/2]$ supplies an interchangeable group with
overcount bounded by the word length. Exponential concentration
of $\Xi_n$ applied to this cylinder gives the claim for fixed
$\beta$. It is uniform on $K$ by compactness: along $\beta_n\to\beta$
the probability of any event at $\beta_n$ is at most the square
root of its probability at $\beta$ times
$\sqrt{Z_n(\beta)Z_n(2\beta_n-\beta)}/Z_n(\beta_n)=e^{o(t)}$
by Cauchy--Schwarz and locally uniform convergence.

For $\beta=0$, take independent bits with success probabilities
$(1+\exp(a(i+1/2)/t))^{-1}$, $a=\pi/\sqrt6$. Given zero charge
and rank $n$ the law is uniform on partitions of $n$. The probability
of the conditioning is
\[
 p(n)e^{-at}\prod_{i\ge0}(1+e^{-a(i+1/2)/t})^{-2}=e^{o(t)}
\]
by the partition asymptotic and
$\int_0^\infty\log(1+e^{-ax})\,dx=\pi^2/(12a)=a/2$.
Before conditioning, the groups are independent with probability
of interchangeability bounded away from zero, so the exponential
lower tail bound survives conditioning.

Reveal the exterior and each group up to interchange.
Put $s=\min(1,|u|)$, $R=\lceil H\max(1,|u|^{1/(2m)})\rceil$,
with $H$ large and fixed. Then $R=o(t)$ uniformly.
Partition $[-t,t]$ into boxes of length $BR$ for an integer
$B>8/\alpha$. Boxes where the interchangeable starts have diameter
below $R$ contain at most $R$ such starts apiece, hence at most
$2t/B+2R<\alpha t/2$ in total. In each remaining nonempty box
choose two interchangeable groups at distance $r\in[R,BR]$.
Retain the most numerous residue class of these boxes modulo a
large fixed integer $L$. This gives $p\gg t/(LR)$ pairs outside
the exceptional event. Make all choices by location alone and
reveal all groups except the selected pairs.

The remaining bits $v_i$ indicating the plus word have conditional
weights proportional to $\exp(\beta X(v))$, where
\[
 X(v)=C_0+\sum_i b_i v_i+\sum_{i<j}J_{ij}v_i v_j,\qquad
             J_{ij}=J_{ji}=J(|i-j|)
\]
with indices the starting sites. For paired $i,j$,
\[
 c_0s\le |uJ_{ij}|\le s,\qquad
 (1+|u|)\sum_{k\ne i,j}|J_{ik}|=O(L^{-2m})
\]
by \eqref{eq:mixed}, since the $h$th next retained box is at
distance at least $(hL-1)BR$. Here $c_0>0$ is independent of $L$.
For each pair choose $e_j\in\{0,1\}$ so that $u(b_i+J_{ij}e_j)$
has distance at least $c_0s/2$ from $\pi\mathbb Z$.
Such a choice exists since the two angles differ by at most
$1<\pi/2$ and at least $c_0s$. The other pairs can shift this
angle by at most $O(L^{-2m})s$.

Take independent conditional copies $v,v'$ and condition further
on $z=(v+v')/2$. On $D=\{i:z_i=1/2\}$ put $\xi_i=v_i-v'_i$.
Then
\[
 X(v)-X(v')=\sum_{i\in D}\xi_i
       \left(b_i+\sum_{k\ne i}J_{ik}z_k\right),\quad
 \mathbb P(\xi\mid z)\ \propto\
    \exp\left(\frac\beta2\sum_{\substack{i<j\\i,j\in D}}
                       J_{ij}\xi_i\xi_j\right).
\]
Mark $i$ in a pair $i,j$ if $z_i=1/2$ and $z_j=e_j$.
Every mark has its partner outside $D$, and the corresponding
angle has distance at least $c_0s/4$ from $\pi\mathbb Z$.
Each pair has conditional probability at least $\kappa>0$ of a
mark given all other pairs in both copies, by the bounded change
in $X$ for one interchange.

Expand each sign weight as
\[
 e^{a\xi_i\xi_j}=e^{-|a|}
  \left(1+(e^{2|a|}-1)\mathbf1_{\{a\xi_i\xi_j=|a|\}}\right).
\]
Selecting the second term defines a random edge. Given the signs,
edges are independent with probabilities at most $2|a|=\beta|J_{ij}|$.
Given the edges, isolated signs are independent fair signs independent
of the others. Let $N$ count marks and $Y$ selected edges incident
to a mark. Given $z$ and the signs, the mean of $Y$ is
$O(L^{-2m})N$ since no within-pair edge touches a mark.
At least $N-2Y$ marked signs are isolated, each giving a cosine
of modulus at most $e^{-h s^2}$ for a fixed $h>0$. Thus given $z$
the modulus of the characteristic function of $X(v)-X(v')$ is at most
\[
 e^{-h s^2N}\mathbb E[e^{2h s^2Y}\mid z]
 \le \exp[-h s^2N+O(L^{-2m})N(e^{2h s^2}-1)]
 \le e^{-h s^2N/2}
\]
by choosing $L$ large. Averaging over $z$ gives at most
$(1-\kappa+\kappa e^{-h s^2/2})^p\le e^{-c_2s^2p}$ by successive
conditioning on the pairs.

Before conditioning on $z$ the characteristic function of the
difference is the squared modulus for one copy. Taking square
roots and averaging gives $|\mathbb E e^{iuX}|\le
\mathbb E e^{-c_2s^2p/2}$. For the selected boxes at this $u$,
the function $x\mapsto\log\mathbb E e^{-c_2xp/2}$ is convex,
zero at zero and at most $-c_3t/R$ at one by the bound on $p$.
Interpolation at $x=s^2$ gives \eqref{eq:fourier}.

Expansion at zero gives the variance bound and convexity of
$F_n(\beta)-c\beta^2$ passes to the limit. For the interval estimate,
translate to center the interval at zero and bound its indicator by
$C(\sin(x/w)/(x/w))^2$. Fourier inversion gives the bound
$Cw\int_{-2/w}^{2/w}|\mathbb E e^{iuX}|\,du$. The integral over
$[-1,1]$ is $O(t^{-1/2})$. On the rest the integrand is at most
$e^{-c' n^{(1-A/m)/2}}$. Finally \eqref{eq:fourier} at every
nonzero frequency $2\pi k/\log b$ gives uniform distribution of
$\log_b f^\lambda$ modulo one for every fixed base $b>1$.
\end{proof}

\subsection{The logarithmic spectrum}

Let $\{u\}=u-\lfloor u\rfloor$ denote fractional part and set
\[
 d_*=\tfrac12\left(B_0+
   \int_{-2}^2\sum_{j\ge2} c_j\{jp(x)\}(1-\{jp(x)\})\,dx\right).
\]
This is the maximal-degree constant in \cite[Theorem~1]{Nwa}.
An integer of mean $jp$ has variance at least
$\{jp\}(1-\{jp\})$, attained simultaneously at all lengths
by the rounded process of Section~\ref{sec:finite}.
Thus $0\le F(\beta)+\beta d_*\le4\log2$.
It follows by convexity that $-F'(\beta)\to d_*$ as
$\beta\to\infty$. At the other end \eqref{eq:jump} shows that
$-F'(\beta)\to\infty$ as $\beta\downarrow0$.
Consequently for every $a>d_*$ there is a unique
$\beta_a>0$ with $-F'(\beta_a)=a$.

\begin{corollary}\label{cor:spectrum}
For every $a>d_*$,
\[
 \lim_{n\to\infty}\frac1{\sqrt n}
 \log\#\left\{\lambda\vdash n:
       f^\lambda\ge\sqrt{n!}\exp(-a\sqrt n)\right\}
       =F(\beta_a)+\beta_a a .
\]
As a function of $a$ this limit is strictly concave, with locally
Lipschitz derivative $\beta_a$.
\end{corollary}
\begin{proof}
The total weight at $\beta_a$ gives the upper bound. For the lower
bound take $d_*<b<a$ and $0<\varepsilon<a-b$. Under the law at
$\beta_b$ the normalized logarithmic loss lies in
$[b-\varepsilon,b+\varepsilon]$ with probability tending to one
by Corollary~\ref{cor:as}. Each such label has weight at most
$\exp[-\beta_b(b-\varepsilon)\sqrt n]$ before normalization.
Let $\varepsilon\downarrow0$ and $b\uparrow a$.
The displayed limit equals $\inf_{\beta>0}(F(\beta)+\beta a)$.
Its difference quotient between two points is bounded by the
corresponding two minimizing powers. These depend continuously
and strictly decreasingly on $a$. They are locally Lipschitz by
the lower curvature bound of Proposition~\ref{prop:fluctuations}.
\end{proof}

\section{Spin degrees and strict partitions}\label{sec:spin}

For a strict partition $\lambda$ of $n$ write $r=\ell(\lambda)$,
let $g_\lambda$ count the standard shifted tableaux, and put
\[
  s_\lambda=2^{\lfloor(n-r)/2\rfloor}g_\lambda,\qquad
  W_{\beta,z}(\lambda)=
      \left(\frac{s_\lambda}{\sqrt{n!}}\right)^\beta e^{zr}.
\]
The spin characters indexed by $\lambda$ have degree $s_\lambda$,
with one character when $n-r$ is even and two otherwise
\cite[\S2.2]{BNOT}. Counting both associates changes the partition
sum by at most a factor two. Up to a factor depending on $n$ and
a bounded parity correction, taking positive powers of
$g_\lambda$ with an arbitrary fixed exponential weight on the
number of parts gives exactly this family.

Degans \cite[Theorem~1]{Degans} proved the macroscopic limit shape
for these maximizers and more general near-maximizers. We determine
the next scale and the local configurations. Encode $\lambda$ by
$\eta_i=\mathbf1_{\{i\text{ is a part of }\lambda\}}$ for $i>0$,
and complete it by $\eta_{-i}=1-\eta_i$ and $\eta_0=0$.
Here $t=\sqrt{2n}$. Let $\Xi_n^+$ be the empirical field defined as
in Section~1 with this $t$ and $0\le x\le2$. Write
$\operatorname{Sturm}_p$ for the rounded process of
Section~\ref{sec:finite}.

\begin{theorem}\label{th:spin}
For $\beta>0$ and real $z$, summing over strict partitions,
\begin{align}
 \frac1{\sqrt n}\log\sum_\lambda W_{\beta,z}(\lambda)
  &=\frac{F(\beta)}{\sqrt2}+\frac{2\sqrt2}{\pi}z
       +O_{\beta,z}(n^{-1/4}\log^3 n),\label{eq:spinZ}\\
 \frac1{\sqrt n}\log\max_\lambda W_{\beta,z}(\lambda)
  &=-\frac{\beta d_*}{\sqrt2}+\frac{2\sqrt2}{\pi}z
       +o(1).\label{eq:spinM}
\end{align}
Under these weights the fields $\Xi_n^+$ satisfy the large
deviation principle of Theorem~\ref{th:ldp} with speed $\sqrt{2n}$
and the integral restricted to $[0,2]$.
If the log weight differs from its maximum by $o(\sqrt n)$,
then $\Xi_n^+\to dx\,\operatorname{Sturm}_{p(x)}$.
\end{theorem}

\begin{proof}
The completed sequence is the Maya diagram of the partition
$D(\lambda)$ of $2n$ with Frobenius coordinates
$(\lambda_1,\ldots,\lambda_r\mid\lambda_1-1,\ldots,\lambda_r-1)$.
By Bernstein, Henke and Regev \cite[Proposition~7.1]{BHR},
\[
   f^{D(\lambda)}=2^{-r}\binom{2n}{n}g_\lambda^2,\qquad
   \log W_{\beta,z}(\lambda)
          =-\tfrac{\beta}{4} I_{2n}(D(\lambda))+zr+O_\beta(\log n).
\]
The second identity follows since $2^{-n}\sqrt{\binom{2n}{n}}$
has logarithm $O(\log n)$. Reflection alone fixes the charge.
The remaining condition for rank $2n$ is
\begin{equation}\label{eq:spinrank}
                \sum_{i>0}i\eta_i=n .
\end{equation}
On $I_{2n}\le At$, the height bound at the origin gives
\[
        r=t\int_0^2p(x)\,dx+O_A(\sqrt{t\log t})
          =2t/\pi+O_A(\sqrt{t\log t}).
\]
The discarded total weight is at most
$\exp((C_{\beta,z}-\beta A/4)t)$ since $r\le t$.
Thus $z$ gives the claimed additive term once the lower bound at
$z=0$ is proved.

For the upper bound on the restricted sum at $z=0$, let $\nu$ be
its Gibbs law. The entropy of the full diagram equals that of its
restriction to either open half-line. Apply the proof of the
upper bound in Section~4 with $2H(\nu)$ in place of $H(\nu)$,
using separate cuts in the two halves and discarding the residual
ends at zero. Subadditivity still gives this doubled bound, and
all retained intervals are disjoint between the two halves for
each fixed length. Equations \eqref{eq:joins} and \eqref{eq:hook}
apply to the full energy as before. Consequently
\[
   2H(\nu)-\tfrac\beta2\mathbb E_\nu I_{2n}
       \le t F(\beta)+O_\beta(\sqrt t\log^3t).
\]
Divide by two. For the upper bound on closed sets the same entropy
argument applies in \eqref{eq:entupper}. A limiting field on the
negative half is the reflection and bit complement of that on
the positive half, up to a one-site shift. They have equal
integrated energies and entropies. Hence the rate integral reduces
to the positive half.

For the lower bound keep $1\le i<a=\lfloor2t\rfloor$ as the free
sites and reflect every choice. Fill $1\le i\le4m$ by the alternating
word. Tile the remaining positive sites by length $m$ blocks and
a possible terminal piece. Prescribe their counts as in
Lemma~\ref{lem:correct}, rounding cumulative reference counts from
the start of this tiling. The central discrepancy is bounded since
$m^2\le t$. For every reflected interval the reference count
differs from the complement of the original reference count by at
most one, since $\rho_{-i}=1-\rho_{i-1}$ and $p$ is monotone.
In particular the discrepancy on unions of complete blocks is
bounded on the full line.

For $m=\lfloor\sqrt t\rfloor$ use the edited samples of Section~4
on the positive blocks only. The entropy contribution is exactly
the one for those blocks. On a reflected block the centering
$1-q_J$ gives precisely the negatives of the original discrepancies
on reversed intervals. In changing to the reference centering one
may use $\omega_J$ enlarged by extending $J$ one site to the left.
The estimates \eqref{eq:oscillation} still hold up to absolute
constants by separating alternate blocks. Thus the total energy
bound is twice that for the positive blocks, up to the same error
$O_\beta(\sqrt t\log^3t)$. The height estimate $L=O_\beta(\log t)$
also holds on the full line. The integral of $P_\beta(p(x))$ on
the positive half equals half the original integral by complementation.

For exact size the error in \eqref{eq:spinrank} is half the
ordinary error. While its magnitude exceeds $t/4$, add or remove
a particle in $[t/8,t/5]$, reflecting the change. Either symbol
has a positive density there, and the number of steps is $O(m)$
with $L^2$ norm $O(L)$. Finish by the move near $0.8t$ of
Lemma~\ref{lem:correct} and at most two odd moves in the central
positive alternating word. For an even adjustment of magnitude
at most $2m$, use a unit move near one end and the other odd move
in the remaining sites. A reflected addition or removal is a
single exchange in the full diagram. All entropy and energy errors
of the correction therefore satisfy the same bounds as before.
The change to $r$ costs at most $O(m)$ in the logarithm, and the
original positive total was $2t/\pi+O(1)$. This proves
\eqref{eq:spinZ}. For an arbitrary finite-rate positive field,
use $m=\lfloor t^{1/5}\rfloor$ and the samples of Section~5 on the
positive side. The variation on enlarged blocks is still at most
$1/m$ for large $t$. Reflection and the same correction preserve
the two limiting estimates of that construction, with entropy
integrated on the positive half and energy on both halves.
This gives the open-set lower bound.

Finally, compare the maximum with the sum at parameters
$u\beta,uz$, then divide the logarithm by $u$. The error is at most
$O(t/u)$ by the partition bound. Let $n\to\infty$ followed by
$u\to\infty$, using $F(u\beta)/u\to-\beta d_*$, to obtain
\eqref{eq:spinM}. Any sequence satisfying the stated near-maximality
condition has $I_{2n}=O(t)$ and hence $r=2t/\pi+o(t)$.
It follows that $I_{2n}=2d_*t+o(t)$.
Thus its doubled diagrams are near-maximizers of ordinary degree.
Apply the crystallization theorem of \cite[Theorem~1]{Nwa} and
restrict to the positive half. Equivalently, the limiting
energy inequality \eqref{eq:energyupper} forces all stationary
interval counts to attain the minimum variance simultaneously,
as in the next paragraph.
\end{proof}

For clarity, at irrational $p$ these equalities force the rounded
law directly. In each sample every length $j$ count is either
$\lfloor jp\rfloor$ or $\lceil jp\rceil$, simultaneously over
integer intervals. Write $D_k$ for the cumulative count from zero
to $k$ minus $kp$, with the signed convention for negative $k$.
The $D_k$ have range of width at most one and are dense modulo one.
Their supremum $\theta$ is transformed by a shift to
$\theta+p\bmod 1$, so its law modulo one is uniform by irrationality.
Outside the null event $\theta+kp\in\mathbb Z$ for some $k$,
one has $D_k=\lfloor kp+\theta\rfloor-kp$ at all $k$.
This proves the assertion for almost every density in the field.

\section{Joint deviations of the boundary and the extreme parts}
\label{sec:edge}

An exceptional row disappears from the empirical field, but has
a cost on the same scale. We give the joint law of these deviations.
For $u\ge2$ put
\[
 \Phi(u)=\int_2^u\operatorname{arcosh}(v/2)\,dv
       =u\operatorname{arcosh}(u/2)-\sqrt{u^2-4}.
\]
Use coordinatewise convergence on nonincreasing sequences of
nonnegative reals, padding partitions with zeros. Define
$\mathcal E(x)=\sum_{k\ge1}\Phi(x_k)$ if every $x_k\ge2$, and
$\mathcal E(x)=+\infty$ otherwise. Denote by $\mathcal I_\beta^+$
the rate function on the positive half in Theorem~\ref{th:spin}.

\begin{theorem}\label{th:edge}
For $\beta>0$, under $\mathbb P_{n,\beta}$ the triple
$(\Xi_n,\lambda/t,\lambda'/t)$ with $t=\sqrt n$ satisfies a
large deviation principle of speed $t$ with good rate function
\[
  \mathcal I_\beta(\xi)+\beta\mathcal E(x)+\beta\mathcal E(y).
\]
Under the normalized spin weights $W_{\beta,z}$, $z\in\mathbb R$,
the pair $(\Xi_n^+,\lambda/t)$ with $t=\sqrt{2n}$ satisfies a
large deviation principle of speed $t$ with good rate function
\[
  \mathcal I_\beta^+(\xi)+\beta\mathcal E(x).
\]
\end{theorem}

\begin{proof}
For an integer $s$ write
\[
 A_t(s)=\sum_{2t<j\le s}\operatorname{arcosh}(j/(2t)).
\]
In the ordinary case the occupied positions in decreasing order
are $\lambda_k-k$ and the holes in increasing order are
$k-1-\lambda'_k$. The latter identity follows by transposing the
boundary, which interchanges steps and sends $i$ to $-1-i$.
For $j>2t$ the quantity $-U_j$ counts particles at sites $\ge j$
and $-U_{-j}$ counts holes at sites $<-j$. Consequently
\eqref{eq:W} gives
\begin{align*}
 W_t(\eta)&=2\sum_{k\ge1}
      \big[A_t(\lambda_k-k)+A_t(\lambda'_k-k)\big],\\
 W_t(\eta(D(\lambda)))&=2\sum_{k\ge1}
      \big[A_t(\lambda_k)+A_t(\lambda_k-1)\big]
                    \qquad\text{in the spin case}.
\end{align*}
The shift by one in the second line comes from the strict inequality
for holes. If $s/t\to u\ge2$, then $A_t(s)/t\to\Phi(u)$.

First restrict to $I_n\le At$ or $I_{2n}\le At$, respectively.
The side bound puts the scaled sequences in a compact product.
Every limiting field has density $p(x)$. In the ordinary case
there are linearly many particles just inside the right endpoint
and holes just inside the left endpoint, for any fixed positive
width in scaled coordinates. This follows by testing the one-site
occupation on these intervals. Thus every fixed limiting row
and column coordinate is at least two. The same holds for the
positive coordinates in the spin case. Keeping finitely many
terms in the displayed sums and then increasing the cutoff gives
\[
 \liminf W_t/t\ge
 \begin{cases}
  2\mathcal E(x)+2\mathcal E(y)&\text{for ordinary diagrams},\\
  4\mathcal E(x)&\text{for doubled diagrams}.
 \end{cases}
\]
Repeat the shrinking-cover argument for closed sets with the
additional compact coordinates. The entropy estimate is unchanged.
For the energy keep the above terms of $W_t$ as well as the
finite interval lengths of $Q_t$ used in
\eqref{eq:energyupper}. These bounds also hold in expectation
under the restricted laws in a shrinking set, since any fixed
truncation converges there. The coefficients of $I_n$ and
$I_{2n}$ in the negative log weights are $\beta/2$ and
$\beta/4$, respectively. This proves the desired upper bounds
as $A\to\infty$. Goodness follows from lower semicontinuity of
the partial sums on the closed domain $x_k\ge2$ and the bound
on $x_1$ from $\Phi(x_1)$, and likewise for $y$.

For the lower bound take a point of finite rate and a basic open
neighborhood testing the field and finitely many coordinates.
Use the construction for open sets with $m=\lfloor t^{1/5}\rfloor$,
before the size correction. Enlarge the tested indices to finite
prefixes. For every $x_k>2$ in the row prefix put a particle at
$\lfloor t x_k\rfloor-k$. For every $y_k>2$ in the column
prefix put a hole at $k-1-\lfloor t y_k\rfloor$. These sites are
distinct even at repeated target values, and for large $t$ they
are beyond the original support of the changes to the vacuum.
In the ordinary case perform each change by exchanging with the
opposite bit in $[1.5t,1.6t]$, which has a positive proportion of
both symbols by the prescribed block totals. In the spin case
insert only the specified positive particles and reflect each
change, creating the required holes automatically.

These finitely many exchanges preserve charge and change the
size by $O(t)$. They leave the correction regions untouched.
Apply the same size correction to the new error. The alternating
word is still available and the total number of exchanges remains
$O(m)$. All sites used lie in $[-Ct,Ct]$ for a fixed $C$ depending
on the chosen point. Thus the entropy loss is $O(m\log t)$, and
the increase in expected $Q_t$ is at most
$O(m\sqrt{t\log t}+m^2\log t)=o(t)$ by the exchange estimate in
Lemma~\ref{lem:correct}. The height remains $O(m)$ and in the
spin case the change in the number of parts is $O(m)$.
The only contributions to $W_t$ are the prescribed exterior
particles and holes. Their scaled cost converges to the corresponding
finite sums above.

The field still converges in probability, since $O(m)$ sites have
changed. Tested coordinates exceeding two converge to their
specified values. The remaining tested coordinates converge to two
by the interior density and the absence of other exterior changes.
The relative entropy bound for the open neighborhood therefore
gives the field cost plus only the finite sums of edge costs, at
most the stated rate. This completes the lower bound.
\end{proof}

For instance, for each fixed $k\ge1$ and $u>2$, either ensemble
with its respective $t$ satisfies
\[
  \lim_{n\to\infty}t^{-1}\log\mathbb P(\lambda_k\ge ut)
       =-\beta k\Phi(u).
\]
Indeed the infimum is obtained by taking the first $k$ coordinates
equal to $u$, the rest equal to two, and a zero-rate field.
The strict inequality gives the same infimum by continuity.

For ordinary diagrams at $\beta=2$ and $k=1$, this is the
classical upper-tail rate for the longest increasing subsequence
of a uniform permutation \cite{Sep,DZ}.

The cost of this constraint for the maximum is equally explicit.
Let $w_\lambda$ be the unnormalized weight in either ensemble and
put $A=\{\lambda_k\ge ut\}$. Then
\[
 \lim_{n\to\infty}\frac{\max_\lambda\log w_\lambda-
                    \max_{\lambda\in A}\log w_\lambda}{t}
      =\beta k\Phi(u).
\]
Indeed the quotient differs by $O(1/h)$ from
$(ht)^{-1}\log(\sum_\lambda w_\lambda^h/
\sum_{\lambda\in A} w_\lambda^h)$ by the partition bound.
Apply the tail formula at power $h\beta$, with tilt $hz$ in the
spin case, then let $h\to\infty$.

Consequently a log weight within $o(\sqrt n)$ of its maximum
forces every fixed $\lambda_k/t$ to tend to two. The lower bound
follows as before from the interior density, since the information
is $O(t)$. The same conclusion holds for ordinary columns by
transposition. In particular $\lambda_1/\sqrt n\to2\sqrt2$ in
the spin case. Degans \cite[after Theorem~1]{Degans} obtained
the lower limit bound under a loss of $O(\sqrt n)$. The constrained
maximum shows why this larger allowance permits an exceptional row.

\section{The maximal degree and the integer excess}
\label{sec:ground}

Nwabuisi \cite[Theorem~1 and \S7.2]{Nwa} bounded
$\log\max_{\lambda\vdash n} f^\lambda
 -\tfrac12\log(n!)+d_*\sqrt n$ between $-O(n^{1/4})$ and
$O(n^{1/3}\log n)$. For ordinary degrees the sharper expansion
in \cite[Theorem~1.1]{LSX} implies the two bounds below on the
maximum. We give an argument that also treats weighted strict
partitions and controls the heights of near-maximizers. We
keep the full excess above the integer minimum in each interval.
It controls the error of linearizing the interval cost, even
where the reference count crosses an integer.

\begin{theorem}\label{th:ground}
For $M_n=\max_{\lambda\vdash n} f^\lambda$,
\[
 -O(\log n)\le
 \log M_n-\tfrac12\log(n!)+d_*\sqrt n
 \le O(\log^4 n).
\]
For fixed $\beta>0$ and $z\in\mathbb R$ the same bounds, with
constants depending on $\beta,z$, hold for
\[
 \max_{\lambda\ {\rm strict},\,|\lambda|=n}\log W_{\beta,z}(\lambda)
       -\sqrt{n/2}\,(-\beta d_*+4z/\pi).
\]
In either case let $R\ge0$ be the loss in log degree or log weight
from the maximum. For $R\le t$, the ordinary or doubled diagram
respectively satisfies
\[
  \|U\|_\infty\ll \log^{5/2}(2t)+\sqrt{R\log(2t)},\qquad
  W_t\ll R+\log^4(2t).
\]
Here $t=\sqrt n$ or $t=\sqrt{2n}$ respectively.
\end{theorem}

Theorem~\ref{th:quartic} will improve both lower bounds to
$c\log^4 n$. The preliminary lower bounds here serve to localize
all diagrams of interest before estimating their maximal degree.

\subsection{The integer cost and the height}

Write $b(y)=\{y\}(1-\{y\})$. For the interval $[a,a+j)$
let $X_{a,j}$ be its particle count and let
$r_{a,j}=\sum_{i=a}^{a+j-1}\rho_i$. Put
\[
  D_{a,j}=(X_{a,j}-\lfloor r_{a,j}\rfloor)
              (X_{a,j}-\lfloor r_{a,j}\rfloor-1)\ge0 .
\]
For integer $X$ and real $r$, suppressing indices, the identity
of \cite[(4.1)]{Nwa}
\begin{equation}\label{eq:integercost}
 (X-r)^2=b(r)+(1-2\{r\})(X-r)+D
\end{equation}
holds also at integral $r$. Moreover $|X-r|\le1+\sqrt D$.

Suppose the sides of the diagram are bounded by $C_0t$.
Fix $T=\lceil (2C_0+10)t\rceil$ so that the support of $U$ lies
in an interval of length less than $T-2$. Define
\[
   \mathcal D=\sum_{j=2}^T c_j\sum_a D_{a,j},\qquad
   \mathcal B=\sum_{j=2}^T c_j\sum_a b(r_{a,j}).
\]
Put $L=\log(2t)$. We claim
\begin{align}
 \|U\|_\infty&\ll \log(2t)+\sqrt{\mathcal D\log(2t)},
                          \label{eq:excessheight}\\
 Q_t&\ge \mathcal B+\tfrac12\mathcal D-O(L^4).
                          \label{eq:excesslower}
\end{align}
For the first inequality take a site where $|U|$ is largest and
a site of height zero at distance at most $T$. On the intervening
interval use the dyadic comparisons of \eqref{eq:logvar-dyadic}.
For any two sites $a<a+j$ in it we have
\[
 |U_{a+j}-U_a|\le 1+j\sqrt{c_jD_{a,j}}
\]
for $j\ge2$, and the left side is at most one for $j=1$.
Consequently two adjacent halves of length $l$ have average
heights differing by at most one plus twice the square root of
the sum of $c_jD_{a,j}$ over the pairs between them, omitting
distance one. Take the successive intervals of lengths
$1,2,4,\ldots$ inward from the two endpoints, stopping at the
largest power of two at most half the number of sites.
Compare the two final intervals the same way with constant four.
All pair sets are disjoint. Cauchy--Schwarz over $O(\log(2t))$
comparisons proves \eqref{eq:excessheight}.

For the second inequality put $\alpha(y)=1-2\{y\}$ and
\[
 F_i=\sum_{j=2}^T c_j\big(\alpha(r_{i-j,j})-\alpha(r_{i,j})\big).
\]
By \eqref{eq:integercost} it suffices to control $\sum_i F_iU_i$.
At a fixed length $j$, the sawtooth has variation at most $4j$
along $i$. Its difference in $F_i$ is a shift by $j$ sites, so
the direct variation estimate costs $4j^2$ before weighting.
We will sum the oscillations at comparable lengths together.

\subsection{Density intervals and exponential sums}

Write $P(x)=p(x/t)$ and $V(x)=\int_0^x P(y)\,dy$, so
$r_{i,j}=V(i+j)-V(i)$. Work on one of the two intervals of
integer sites where $d\le2t-|i|<2d$, with $d\le2t$ dyadic,
splitting at zero. In what follows $S=\sqrt{dt}$.
On the interval and its enlargement by $d/4$,
\begin{equation}\label{eq:groundder}
 |P'|\asymp 1/S,\qquad |P''|\ll 1/(Sd),
 \qquad |P'''|\ll 1/(Sd^2).
\end{equation}
For an interior interval $I=[i,i+2l)$ of integer sites write
$I_-,I_+$ for its two halves, and $\Delta_{l,i}$ for the sum of
the interval discrepancies modulo one of $V(a)$ on the two halves.
For a set of $l$ phases the discrepancy here is the supremum over
arcs of the absolute difference between the observed proportion
and the arc length on $\mathbb R/\mathbb Z$.

Write $e(y)=\exp(2\pi\mathrm i y)$ and $\|y\|$ for distance to
the nearest integer. We use the Erd\H os--Tur\'an inequality in
the form
\[
 \operatorname{disc}(x_1,\ldots,x_l)\ll
  \frac1H+\sum_{k=1}^H\frac1k
      \left|\frac1l\sum_{a=1}^l e(kx_a)\right|.
\]
Here $H$ is any positive integer. Take $m=\lfloor H/3\rfloor$,
$H\ge6$, and
convolve an arc indicator with the square of the Fej\'er kernel
$K_m(y)=m^{-1}|\sum_{j=0}^{m-1}e(jy)|^2$ normalized to integral one.
The result has degree at most $H$ and coefficients
$O(1/|k|)$ at nonzero frequencies. The pointwise error is bounded
by the sum over the endpoints of
$C\min(1,(m\|y\|)^{-3})$, where $y$ measures displacement
from the endpoint. This follows by integrating the kernel tail,
since $\int K_m^2\asymp m$. Each such term is at most
$C'm^{-1}(K_m(y)+K_m(y+1/(2m)))$, by the sine formula for
$K_m$. The coefficients of this majorant are $O(1/m)$, proving
the inequality by averaging. Bounded $H$ is immediate.

On a real interval where a twice differentiable phase $g$
satisfies $\lambda\le |g'|\le1/2$ and
$\int |g''|\ll\lambda$, we have
$|\sum_a e(g(a))|\ll1/\lambda$ over integer points.
This follows by telescoping consecutive exponentials with the
factor $(e(g(a+1)-g(a))-1)^{-1}$, which has size and total
variation $O(1/\lambda)$. The bound also holds when $g'$ is
monotone and confined to $[b+\lambda,b+1-\lambda]$ with integer
$b$, by the same telescoping and integration of the derivative
of the reciprocal factor. In particular, if $|g''|\asymp\lambda$
with $0<\lambda\le1$ on a length $l$ interval then
\begin{equation}\label{eq:vdc}
       \left|\sum_a e(g(a))\right|\ll l\sqrt\lambda+1/\sqrt\lambda.
\end{equation}
For small $\lambda$, separate the $O(1+l\lambda)$ intervals where
$g'$ comes within $\sqrt\lambda$ of an integer, each of length
$O(1/\sqrt\lambda)$, and apply the monotone bound in each gap.

\subsection{A decomposition of the integer heights}

Write $A_l f(i)=l^{-1}\sum_{0\le h<l}f(i+h)$,
$T_l f(i)=f(i+l)$, and $B_l=(1-T_l)A_l$.
Thus $lB_l f$ is the difference of the sums on adjacent intervals
of length $l$. The identity $A_{2l}=(1+T_l)A_l/2$ gives
\[
 U=A_R^*A_R U+\frac14\sum_{l<R}B_l^*B_l U,
\]
where $R$ is a power of two with $T/16\le R<T/8$ and $l$
runs over powers of two.

For $i$ in a dyadic interval as in \eqref{eq:groundder} and
$l\le d/64$ let
\[
  G_{l,i}=\sum_{1\le k\le\min(l,S/l^2)}
       \frac1k\min\left(1,\frac1{l\|kP(i)\|}\right).
\]
At all other sites and scales let $G_{l,i}=1$.

\begin{lemma}\label{lem:split}
There are arrays $a_l(i),b_l(i)$ such that $B_l U=a_l+b_l$ and
\[
 |b_l(i)|\le C\min(1,G_{l,i}),\qquad
 \sum_{l<R} l^{-1}\sum_i |a_l(i)|^2\ll \mathcal D+L^4 .
\]
\end{lemma}

\begin{proof}
For $I=[i,i+2l)$ let
$e_{l,i}=l^{-2}\sum_{x<y,\ x,y\in I,\ y-x\ge2}D_{x,y-x}$.
We have $\sum_l l^{-1}\sum_i e_{l,i}\ll \mathcal D$
since each pair at distance $h$ enters at most $2l$ intervals of
length $2l$ and the dyadic sum $\sum_{l>h/2}l^{-2}\ll h^{-2}$.
With $\Delta_{l,i}$ the sum of the two discrepancies, we claim
\begin{equation}\label{eq:heightmeans}
 |B_l U(i)|\ll \sqrt{e_{l,i}}+\Delta_{l,i}.
\end{equation}
Here the additive one in the pairwise estimate for height
differences has been replaced by an equidistribution error.
To prove this, choose $a,b$ independently uniform in $I$.
Assign to this pair the unweighted excess $D_{\min(a,b),|a-b|}$
when $|a-b|\ge2$ and zero otherwise. Its expectation is
$e_{l,i}/2$ by definition.
Call this expectation $e_0$. The probability of
$|U_a-U_b|>1$ is at most $e_0$, by integrality.
If $e_0\ge1/64$ the direct bound $1+O(\sqrt{e_0})$ suffices.
Otherwise there is an interval of length one containing all
but $O(\sqrt{e_0})$ of the heights in $I$. Indeed the lower and
upper quantiles cutting off mass $2\sqrt{e_0}$ on each side
are at distance at most one, by independence. When $e_0=0$
choose a unit interval containing the entire range.

Reduce all heights modulo one into this interval, choosing its
left endpoint at a tie. Sites outside the original interval contribute
to the mean absolute change an amount $O(\sqrt{e_0})$ on each half. To see this,
compare each such height to a second uniform height inside
the interval. The change is bounded by two plus the square root
of their pair excess, so the assertion follows by averaging.
The mass of endpoint ties in each half is at most its discrepancy.
Indeed $U_a$ modulo one is a fixed constant minus $V(a)$ modulo
one. After reduction each half-average differs from the midpoint
by at most its discrepancy, by integrating the distribution
function. This proves \eqref{eq:heightmeans}.

Consider $l\le d/64$ in the interior. By the Erd\H os--Tur\'an
inequality, the discrepancy of either half is bounded by a
constant times $1/l$ plus the sum of the normalized exponential
sums of $kV$ in absolute value, with weights $1/k$ over
$1\le k\le l$. The first derivative estimate gives
$O(G_{l,i})$ for $k\le S/l^2$. The term $1/l$ is covered when
$S/l^2\ge1$ and is $O(\sqrt{l/S})$ otherwise. For $k>S/l$ the
second derivative estimate $O(\sqrt{k/S})$ sums with these
weights to $O(\sqrt{l/S})$.

For $S/l^2<k\le\min(l,S/l)$ take a dyadic band $k\asymp Q$
and put $v=Ql/S$. On $\|kP(i)\|\le C v$ use the normalized
bound $O(\sqrt{S/Q}/l)$. Outside use
$O(1/(l\|kP(i)\|))$. For $w\ge v$, counting intersections of
the two grids gives
\[
  S^{-1}\sum_i\left(
      \frac1Q\sum_{k\asymp Q}
          \mathbf1_{\{\|kP(i)\|\le Cw\}}\right)^2
        \ll w^2+ w L/Q .
\]
Indeed for denominators $k,h$ the grid differences have
denominator $kh/\gcd(k,h)$, each of multiplicity $\gcd(k,h)$.
Counting the pairs of centers at distance $O(w/Q)$ and
multiplying by the shorter length bounds the integral of the
two indicators by $O(w^2+w\gcd(k,h)/Q)$. For the discrete sum
integrate over disjoint intervals of length $c/S$ at the sample
points, enlarging both radii by a bounded factor since $w/Q\gg1/S$.
Finally $\sum_{k,h\asymp Q}\gcd(k,h)\ll Q^2L$ by summing
$d$ over common divisors $d$ and counting multiples.
The normalized $L^2$ norm of the central part is thus
$O(\sqrt{Q/S}+\sqrt{L/(Ql)})$.
On $2^a v<\|kP(i)\|\le C2^a v$ use the prefactor
$C/(2^a v l)$. Summing gives a norm
$O(L/l+\sqrt{L/(Ql)})$, since $1/(vl)\ll\sqrt{S/Q}/l$ and the
nonconstant part sums geometrically in $a$.

The first and last terms sum geometrically in $Q$ to
$O(\sqrt{Ll/S})$ since $Q\ll l$ and $Q\gg S/l^2$.
After squaring and multiplying by $S/l$ these cost $O(L)$ per
$l,d$. The constant term $L/l$ occurs on at most
$C(1+\log(l^3/S))$ bands when $l^3>S$ and on none otherwise.
Thus its cost is
\[
 O\left(L^2
  \sum_{l\ge S^{1/3}}\frac S{l^3}(1+\log(l^3/S))^2\right)
         =O(L^2)
\]
per $d$, using the same normalization $S^{-1}\sum_i$.
Summing the dyadic scales proves the assertion by clipping
$B_l U$ to $[-C\min(1,G_{l,i}),C\min(1,G_{l,i})]$ to form $b_l$.
\end{proof}

Write $\dot H^{1/2}$ for the homogeneous Sobolev seminorm of
order one half. On the real line its square is equivalent to the
integral of $|\xi||\widehat u(\xi)|^2$ over frequencies.
Put $u=A_R^*A_R U+\frac14\sum_{l<R}B_l^*a_l$ and extend it
to $\mathbb R$ by linear interpolation. Then
\begin{equation}\label{eq:splitnorm}
 \|u\|_{\dot H^{1/2}(\mathbb R)}^2\ll\mathcal D+L^4,\qquad
 \|u\|_\infty\ll L+\sqrt{\mathcal D L}.
\end{equation}
For the second estimate use $U-u=\frac14\sum B_l^*b_l$ at the
integers. For the first one, on the integer line use Fourier
variable $|\xi|\le1/2$. The multipliers of $B_l$ are bounded by
$C\min(l|\xi|,(l|\xi|)^{-1})$, so
$\sum_l l|\xi||\widehat B_l(\xi)|^2\ll1$. Cauchy--Schwarz gives
the required bound for $\int|\xi||\widehat u(\xi)|^2\,d\xi$
from the $a_l$ terms. For the initial average, use
$|\xi||\widehat A_R(\xi)|^4\ll1/R$ and
$\sum_i U_i^2\ll T(1+\mathcal D)$. The latter follows by
comparing each support site with $\gg T$ zero sites within
distance $T$ and averaging $|U_i|^2\le2(1+D)$ over those pairs.
Finally the interpolant has Fourier transform equal to the
periodic transform times $(\sin(\pi\xi)/(\pi\xi))^2$. Summing
over translates of $[-1/2,1/2]$ gives the displayed bound.

\subsection{Moving averages in density coordinates}

To sum $F_i u(i)$ we will replace the spatial variable by the
mean density on a moving interval. Changing the interval length
also moves the inverse function. The next lemma controls both
changes on the same scale.

\begin{lemma}\label{lem:inverse-trace}
For an interval $I$ write
\[
 [f]_I^2=\int_I\int_I\frac{|f(x)-f(y)|^2}{|x-y|^2}\,dx\,dy .
\]
Thus $[f]_I$ denotes the $\dot H^{1/2}$ seminorm on $I$.
Let $\mathcal A_h f(x)=h^{-1}\int_{x-h/2}^{x+h/2}f(u)\,du$,
$p_h=\mathcal A_h(p(\cdot/t))$ and let $X_h:(0,1)\to\mathbb R$
be the inverse of the strictly decreasing part of $p_h$.
For continuous $U$ with $[U]_{\mathbb R}<\infty$ put
$W_h=(\mathcal A_h U)\circ X_h$. Uniformly for
$0<h\le Ct$,
\[
       [W_h]_{(0,1)}+h[\partial_h W_h]_{(0,1)}
                   \ll_C [U]_{\mathbb R}.
\]
\end{lemma}

\begin{proof}
By dilation we may take $t=1$. Set $D=2+h/2$, $I=(-D,D)$,
$r=D-|x|$ and $v(u)=1/(\pi\sqrt{4-u^2})$ on $(-2,2)$,
extended by zero elsewhere. On $I$ the density satisfies
\begin{equation}\label{eq:smoothed-arcsine}
       m(x)=-p_h'(x)=\mathcal A_h v(x)\asymp_C\frac{\sqrt r}{h+r}.
\end{equation}
Indeed for $x\le0$, translate the support to $(0,4)$.
For $r\le3$ the integral over $(r-h,r)\cap(0,4)$ is comparable
to $\int_{(r-h)_+}^r s^{-1/2}\,ds$. For $r>3$ we have $h>2$
and $r-h<1$, so the integral is bounded above and below by
positive constants. The other half follows by symmetry.

We first show that
\begin{equation}\label{eq:inverse-composition}
                  [f\circ X_h]_{(0,1)}\ll_C [f]_I .
\end{equation}
After changing variables the kernel is
$m(x)m(y)/|\int_x^y m|^2$. On each half of $I$ divide the sites
into intervals $I_j^\pm$ with $R_j/2<r\le R_j=2^{-j}D$,
$j\ge0$. For two points in the same interval or in adjacent
intervals, including the two central ones, the kernel is
$O_C(|x-y|^{-2})$ by \eqref{eq:smoothed-arcsine}.
On intervals of the same half with $j\ge k+2$ the integral
between the points dominates the mass of interval $k+1$.
The mass of interval $j$ is comparable to
$R_j^{3/2}/(h+R_j)$, so the kernel is at most
$C'2^{-(j-k)/2}/(|I_j^\pm||I_k^\pm|)$.
For intervals on opposite halves other than the central pair
the integral is bounded below by the mass of a central interval,
giving instead the factor $C'2^{-(j+k)/2}$ divided by the
product of the two lengths.

To sum these bounds let $E_{J,K}$ be the average of
$|f(x)-f(y)|^2$ over $J\times K$ for partition intervals.
The sum of $E_{J,K}$ over adjacent pairs is $O([f]_I^2)$ by
comparability of their lengths. For intervals $l$ steps apart,
insert independent uniform points in all intervening intervals.
By Cauchy--Schwarz their average is at most $l$ times the sum
of the adjacent averages along the path. For fixed $l$ any
edge occurs in at most $l$ such paths. Summing with the factors
$O_C(2^{-l/2})$ proves \eqref{eq:inverse-composition}.
The first assertion follows by translation invariance and Jensen.

For the derivative put $a=x-h/2$, $b=x+h/2$ and
$\mu=\int_a^b v$. Implicit differentiation gives
\[
 \lambda(x)=(\partial_h X_h)(p_h(x))
       =\frac1\mu\int_a^b\frac{x-u}{h}\,v(u)\,du ,
             \qquad |\lambda|\le\tfrac12 .
\]
In particular, with $U_\pm(x)=U(x\pm h/2)$,
\[
 h\,\partial_h W_h
   =\left(\frac{U_++U_-}{2}-\mathcal A_hU+\lambda(U_+-U_-)\right)\circ X_h .
\]
It remains to control multiplication by $\lambda$ on this
particular difference. Write $S=\{\pm2\pm h/2\}$ and
$d(x)=\operatorname{dist}(x,S)$. Off $S$ we have
\begin{equation}\label{eq:inverse-derivative}
 \lambda'(x)=\frac1h-
   \frac{(1/2+\lambda)v(b)+(1/2-\lambda)v(a)}{\mu},
 \qquad
 |\lambda'(x)|\ll_C\frac1h+\frac1{\sqrt{h\,d(x)}} .
\end{equation}
For $r\le\min(1,h/2)$ one endpoint is outside the support and
the coefficient of the other is at most $r/h$, while its density
divided by $\mu$ is $O(1/r)$. For the remaining $r\le2h$
we have $\mu\gg_C\sqrt h$ by \eqref{eq:smoothed-arcsine},
and the endpoint densities are $O(d(x)^{-1/2})$. For $r>2h$
both are $O(r^{-1/2})$ and $\mu\gg h/\sqrt r$.
This proves \eqref{eq:inverse-derivative}.
The function $\lambda$ is locally absolutely continuous on $I$
by its integral formula. Integrating the derivative gives
$|\lambda(x)-\lambda(y)|\ll_C\sqrt{|x-y|/h}$ for $|x-y|\le h$.
Consequently, for almost every $x\in I$,
\[
 \int_I\frac{|\lambda(x)-\lambda(y)|^2}{|x-y|^2}\,dy
       \ll_C h^{-1}\big(1+\log_+(h/d(x))\big).
\]
Use the derivative bound up to distance $\min(h,d(x)/2)$,
the square-root bound up to $h$, and boundedness thereafter.

Set $f=U_+-U_-$. We have $[f]_{\mathbb R}\le2[U]_{\mathbb R}$
and $\|f\|_2^2\ll h[U]_{\mathbb R}^2$, the latter by inserting
an intermediate point uniformly between $x-h/2$ and $x+h/2$
and integrating. Also
\[
 \|f\|_4^2\ll\|\widehat f\|_{4/3}^2
       \ll h^{-1/2}\big(\|f\|_2^2+h[f]_{\mathbb R}^2\big)
       \ll\sqrt h[U]_{\mathbb R}^2.
\]
Indeed apply Hausdorff--Young and H\"older with weight
$1+h|\xi|$, using
$\int|\xi||\widehat f(\xi)|^2\,d\xi\asymp[f]_{\mathbb R}^2$
by Plancherel applied to translations. Since
$\|\log_+(h/d(\cdot))\|_{L^2(I)}\ll\sqrt h$,
the product difference and Cauchy--Schwarz give
\[
 [\lambda f]_I^2\ll_C [f]_I^2+
          h^{-1}\big(\|f\|_2^2+\sqrt h\|f\|_4^2\big)
                    \ll_C[U]_{\mathbb R}^2 .
\]
Applying \eqref{eq:inverse-composition} to the expression for
$h\,\partial_h W_h$ finishes the proof.
\end{proof}

\subsection{Summation on the density variable}

\begin{lemma}\label{lem:dual}
For the linear interpolant $u$ in \eqref{eq:splitnorm},
\[
 \left|\sum_i F_i u(i)\right|\ll
 L^2\|u\|_{\dot H^{1/2}(\mathbb R)}+L\|u\|_\infty.
\]
\end{lemma}

\begin{proof}
For each integer $2\le j\le T$ consider
$f_j(x)=\alpha(r_{x-j,j})-\alpha(r_{x,j})$, where
$r_{x,j}=\int_x^{x+j}P(v)\,dv$ for real $x$.
Its total variation is $O(j)$, including any point values at
jumps. The linear interpolant is a sum of translates of the
unit tent, each with integral one. Hence replacing the discrete
sum by $\sum_j c_j\int f_j(x)u(x)\,dx$ costs $O(L\|u\|_\infty)$.

Let $p_h(x)=h^{-1}\int_{x-h/2}^{x+h/2}P(v)\,dv$,
$X_h=p_h^{-1}$ on $(0,1)$ with one-sided limits at the endpoints,
and let $W_h(y)$ be the mean of $u$ on the interval of length $h$
centered at $X_h(y)$. The function
$x\mapsto\alpha(j p_j(x))$ increases at rate $-2j p'_j(x)$
between downward jumps of size two at $X_j(k/j)$ for
$1\le k\le j$. Thus integrating its negative differential against
the moving interval integral gives
\[
 \int f_j(x)u(x)\,dx=
    2j^2\left(\frac1j\sum_{k=1}^{j} W_j(k/j)
                         -\int_0^1W_j(y)\,dy\right).
\]
Give each endpoint half weight in the quadrature at total cost
$O(L\|u\|_\infty)$ after multiplication by $c_j$.
This symmetrized quadrature is ordinary periodic sampling after
even reflection of $W_j$ onto the circle of length two. Its
error measure $\mu_j$ has Fourier coefficients
$\mathbf1_{\{2j\mid k\}}$ for $k\ne0$, and zero at zero.
Even reflection preserves the half-derivative estimate up to an
absolute factor by the double integral for the Sobolev seminorm.
Convolve the error measures with the same even smooth probability
kernel at scale $T^{-4}$ supported within that distance of zero.
This costs $O(\|u\|_\infty)$ in total. Indeed
$|X_h(y)-X_h(y')|\ll T |y-y'|^{2/3}$ by the density estimates
in the preceding lemma, and moving an interval of length $h$
by $s$ changes its average by at most
$2\|u\|_\infty |s|/h$.

For any subset $E$ of lengths denote the smoothed sum of
$2j^2c_j\mu_j$, $j\in E$, by $\sigma_E$. For disjoint subsets
$E$ of a single dyadic band $J\le j<2J$, we have
\begin{equation}\label{eq:spectral-band}
 \sum_{E\text{ in band}}\|\sigma_E\|_{\dot H^{-1/2}}^2
      \ll L \sum_{j,j'\asymp J}\frac1{\operatorname{lcm}(j,j')}
      \ll L^2.
\end{equation}
At each nonzero frequency the sum of squares of the divisor
counts from disjoint sets is bounded by the square of their sum.
The smoothing multiplier is $O((1+|k|/T^4)^{-1})$, so the first
bound sums $1/|k|$ with this cutoff over multiples of each least
common multiple,
and the second uses
$\sum_{j,j'\asymp J}\gcd(j,j')\ll J^2 L$.

In one band use summation by parts in $h$ with \eqref{eq:spectral-band}.
By the preceding lemma,
\[
 \sup_{J\le h\le 2J}\|W_h\|_{\dot H^{1/2}}
 +\int_J^{2J}\|\partial_hW_h\|_{\dot H^{1/2}}\,dh
        \ll\|u\|_{\dot H^{1/2}(\mathbb R)}.
\]
Thus pairing all the smoothed measures with their respective
$W_j$ in this band costs $O(L\|u\|_{\dot H^{1/2}(\mathbb R)})$,
using the same bound for every initial subinterval of the band.
Summing over the $O(L)$ bands proves the claim.
\end{proof}

\subsection{The part due to short rational approximations}
We prove
\begin{equation}\label{eq:residual}
 \sum_{l<R}\sum_i |B_l F(i)|\min(1,G_{l,i})\ll L^4.
\end{equation}
No power of the height occurs in this estimate.

\paragraph{Two grids on a short interval.}
Fix a dyadic interval with $d\le 2t-|i|<2d$ and put
$\eta=d/S$. Reflect the density variable about $1/2$ on the
negative side. The values $x=P(i)$ after this reflection, and
averages over intervals within distance $d/4$ of $i$, are in
$[c\eta,C\eta]$ and stay a definite distance below one.
Write $\langle f\rangle$ for the integral over such a density
interval, allowing fixed changes of the absolute constants.
Our bounds also hold for $S^{-1}\sum_i$ of nonnegative terms
sampled at $P(i)$ or at means of $P$ on intervals translated by
$i$. These points are separated by $\gg1/S$. Enlarge each tested
neighborhood by $O(1/S)$ and integrate over disjoint intervals of
length $c'/S$ at the sample points. This applies term by term
even when the sampled means depend on summation indices.
All tested radii are $\gg1/S$.

Call $n$ regular if $n\eta\ge c_0$ for a sufficiently small
absolute $c_0>0$. Otherwise $\|nx\|\asymp n\eta$. Put
\[
 I_{N,u}(x)=\frac1N\sum_{\substack{N\le n<2N\\n\ {\rm regular}}}
            \mathbf1_{\{\|nx\|\le u\}} .
\]
Here all frequency and length scales are dyadic and $O(t)$.
For positive widths $u,v$,
\begin{align}
 \langle I_{N,u}\rangle&\ll \eta u,\nonumber\\
 \langle I_{N,u} I_{Q,v}\rangle
       &\ll \eta\left(uv+L\min(u/N,v/Q)\right).
                                      \label{eq:shortgrids}
\end{align}
If either width exceeds a small constant use only the single
estimate for the other factor. Otherwise the relevant centers
$a/n$ are positive and $O(\eta)$, with $O(n\eta)$ for each
regular $n$. This gives the first bound. For the second, reduce
both fractions and group their denominators by dyadic bands
$D,E$. The first list has $O(\eta D^2)$ centers of separation
$\gg1/D^2$, each of multiplicity $O(N/D)$, and likewise for
the second list. The number of reduced pairs at distance
$O(u/N+v/Q)$ is at most
\[
  C\eta\big(\min(D^2,E^2)+D^2 E^2(u/N+v/Q)\big)
\]
by counting from the shorter list. Multiply by the multiplicities,
divide by $NQ$, and use the shorter intersection length
$O(\min(u/N,v/Q))$. Since
$\sum_{D,E}\min(D/E,E/D)\ll L$ and
$\sum_{D,E}DE\ll NQ$, this gives \eqref{eq:shortgrids}.

Use the regular-frequency averages
\[
 R^{(a)}_{N,u}(x)=
   \frac1N\sum_{\substack{N\le n<2N\\n\ {\rm regular}}}
         \min(1,u/\|nx\|)^a .
\]
For $u\gg1/t$ the integral is $O(\eta u L)$ if $a=1$ and
$O(\eta u)$ if $a=2$. For $u,v\gg1/t$ we need
\begin{equation}\label{eq:mixshort}
 \left\langle
  (I_{N,u}+R^{(2)}_{N,u}) R^{(1)}_{Q,v}
 \right\rangle
 \ll \eta L\left(uv+u/N\right).
\end{equation}
Indeed dominate $R^{(a)}$ by the sum of
$C2^{-ak}I_{N,2^k u}$ up to the first radius exceeding one.
For the second term of \eqref{eq:shortgrids} always bound
the minimum by the radius for the first factor.
Here we need a squared tail on that factor.

Put $K=\min(l,S/l^2)$ and $G=G_{l,i}$ in the interior case.
Nonregular frequencies contribute $O(1/(l\eta))$ pointwise
and the regular ones at most $C\sum_{Q\le K}R^{(1)}_{Q,1/l}$.
Hence
\begin{equation}\label{eq:meanG}
                  \langle G\rangle\ll (1+\eta L^2)/l .
\end{equation}

\paragraph{Reduction to interior scales.}
Take a smooth partition in $j$ using $c_j^{(J)}=c_jw(j/J)$
with a fixed smooth nonnegative $w$ supported on $[1/2,2]$
whose dyadic translates sum to one. Write $F^{(J)}$ for the
corresponding terms of $F$. We need only $l,J\le c_1 d$ with
$c_1>0$ sufficiently small. Indeed for all $i$,
$|B_l F(i)|\ll L/l$ by telescoping the two shifts separately on
each half and summing $j c_j$. There are $O(l)$ starts at distance
$O(l)$ from the endpoints of the bulk. Beyond the bulk a site at
distance $s$ has $|F_i|\ll(1+s)^{-1}$ by discarding all shorter
lengths, and $F_i$ vanishes beyond distance $T$. This costs
$O(L)$ per $l$ away from those starts. For the remaining interior
starts the terms $J>c_1d$ cost $O(1/d)$ per start by summing
the tails of $c_j$, hence $O(1)$ per $d,l$.

\paragraph{Shorter length bands.}
First suppose $J\le\max(l,S/l^2)$. Let $q=\min(l,J)$.
The numerator $l B_l F^{(J)}(i)$ is, for each $j\asymp J$,
a sum of $O(q)$ differences of sawtooths at starts $l$ apart
with weight $c_j^{(J)}$. For $J\ge l$ use the two halves
directly. Otherwise first telescope on each half using
\[
 \sum_{h=0}^{l-1}(z_{i+h-j}-z_{i+h})
    =\sum_{h=1}^j (z_{i-h}-z_{i+l-h}).
\]
Write $x$ for the mean reference density in the first interval
of one difference, reflected if necessary. The absolute difference
is at most
\[
    C\left(Jl/S+\mathbf1_{\{\|jx\|\le C Jl/S\}}\right).
\]
The density at $i$ differs from this mean by $O(\max(l,J)/S)$,
so the regular terms in $G$ may be estimated at $x$ with
a bounded factor, since $k\max(l,J)/S\ll1/l$ for $k\le K$.
For nonregular $j$ the indicator vanishes by $l\le c_1d$.

By \eqref{eq:meanG} the first part contributes at most
$Cq(1+\eta L^2)/l$ after summation over $i,j$. For the
indicator times the nonregular part of $G$ the single-grid
estimate gives the same bound. For each regular $k$ band use
\eqref{eq:mixshort} with $N\asymp J$, $u=C Jl/S$ and $v=1/l$.
Including all $O(L)$ bands and the factor for the sawtooth
differences gives the upper bound
\[
 C\frac{S q}{Jl}\eta L^2
        \left(\frac J S+\frac l S\right)\ll\eta L^2 .
\]
All counting estimates apply with the shifted sample points as
explained above. This case costs $O(1+\eta L^2)$ per $d,l,J$.

\paragraph{Longer length bands.}
Suppose $J>\max(l,S/l^2)$ and set $H=S/(Jl)$. In particular
$H\le J$ and $Jl\ge S^{2/3}$. If $H$ is bounded, use
$|B_l F^{(J)}|\ll1/J$ and \eqref{eq:meanG} giving
$O(1+\eta L^2)$. Otherwise the two sawtooth arguments related
by translation by $l$ differ by at most $C/H$. Their absolute
sawtooth difference is at most $C/H$ plus twice the indicator
that the first argument is within $C/H$ of an integer.
Majorize this indicator by $C'H^{-1}K_m$, with $K_m$ the
Fej\'er kernel of order $m=\lfloor cH\rfloor$ for small $c$.
Majorize the length weights by $C J^{-2}$ times a fixed smooth
nonnegative bump in $j/J$, supported in $[1/4,4]$.
Expanding the kernel yields, with $x=P(i)$ up to reflection,
\begin{equation}\label{eq:longpoint}
 |B_l F^{(J)}(i)|
 \ll \frac1{JH}\left(1+\sum_{1\le n\le H}
 \left[\min(1,(J\|nx\|)^{-2})+
  \frac{\sqrt{S/n}}{J}\mathbf1_{\{\|nx\|\le C nJ/S\}}\right]\right).
\end{equation}

Indeed, for $a\in[i,i+l)$ the phases as functions of $j$ are
$g(j)=n r_{a,j}$ or $n r_{a-j,j}$. Their derivatives are within
$C'nJ/S$ of $nP(i)$, with $|g''|\asymp n/S$ and
$|g'''|\ll n/(Sd)$. When $\|nx\|\le C nJ/S$, use
\eqref{eq:vdc} with smooth weights. After division by $J$ the
bound is $O(\sqrt{S/n}/J)$, since $nJ/S\le1/l$.
Otherwise write $u=\|nx\|$. Two summations by parts give a
normalized bound $O((Ju)^{-2})$. In detail the factor
$(e(g(j+1)-g(j))-1)^{-1}$ has derivatives of orders $r=0,1,2$
bounded by $C/(uJ^r)$ on the support and its enlargement by two
sites, by the derivative bounds and $nJ/S\ll u$.
Each telescoping step takes a first difference of the weight
times this factor. Smooth support leaves no endpoint terms.
This proves \eqref{eq:longpoint}.

We now multiply by $\min(1,G)$ and sum over $i$. The prefactor
in \eqref{eq:longpoint} becomes $S/(JH)=l$ with our integral
normalization. The constant term costs $O(1+\eta L^2)$ by
\eqref{eq:meanG}. For nonregular $n$ the indicator vanishes upon
taking $c_1$ small, and the other terms sum to $O(1/(J\eta))$
pointwise by comparison with the integral of $\min(1,u^{-2})$.
Bounding the clipped discrepancy by one costs $O(l/J)$ here.

For regular $n$ and the nonregular terms of $G$ use the single
estimates and the bound $C/(l\eta)$. The resulting cost is
\[
 \ll \sum_{N\le H}
    \left(N/J+N^{3/2}/\sqrt S\right)\ll1,
\]
as $H\le J$ and $H^3\le S$. For both indices regular use
\eqref{eq:mixshort} over $n\asymp N,k\asymp Q$. In the first
summand of \eqref{eq:longpoint} take $u=1/J$, and in the
second take $u=C NJ/S$, with $v=1/l$ throughout. The contribution
for this pair of bands is bounded by
\[
 C\eta L\left(\frac N J+\frac l J
             +\frac{N^{3/2}}{\sqrt S}+l\sqrt{\frac N S}\right).
\]
After summing over $Q,N$ this is
$O(\eta L^2+\eta L^3 l/J)$ since $l^2H/S=l/J\le1$.
The last term sums geometrically over $J>l$.
In both length regimes we obtain \eqref{eq:residual} by summing
over $O(L)$ choices of each scale and using
$\sum_d d/S=\sum_d\sqrt{d/t}\ll1$.

Combining \eqref{eq:residual} with Lemmas~\ref{lem:split}
and \ref{lem:dual} gives
\[
 \left|\sum_i F_i U_i\right|
 \ll L^4+L^2\sqrt{\mathcal D}.
\]
Absorb half the excess to get
$Q_t\ge\mathcal B+\mathcal D/2-O(L^4)$.
The error in the hook identity is
$O(L^2+L^{3/2}\sqrt{\mathcal D})$ by \eqref{eq:excessheight},
so can be absorbed in the same way.

\subsection{The reference sum and the size correction}

We have
\begin{equation}\label{eq:referenceground}
      \mathcal B=(2d_*-B_0)t+O(L).
\end{equation}
To check this for lengths $j\le t/2$, put $\delta=j/t$ and
$p_\delta(x)=\delta^{-1}\int_{-\delta/2}^{\delta/2}p(x+u)\,du$.
Then $r_{a,j}=j p_\delta((a+j/2)/t)$. The Riemann sum for
$b(jp_\delta)$ differs from $t$ times its integral by $O(j)$
by monotonicity of $p_\delta$ and bounded variation of $b$
on each period. We claim
\[
   \int_{\mathbb R} b(jp_\delta(x))\,dx
       =\int_{-2}^2 b(jp(x))\,dx+O(\delta).
\]
The endpoint layers of width $O(\delta)$ have this cost by
boundedness. On $s=2-|x|\ge\delta$ use the increasing change
of variables $y=2\cos(\pi p_\delta(x))$. We have $|y-x|\le\delta$
by monotonicity. Moreover
\[
 |p_\delta-p|\ll\delta^2s^{-3/2},\qquad
 |p_\delta'-p'|\ll\delta^2s^{-5/2},\qquad
 |y'-1|\ll\delta^2s^{-2}.
\]
The first two bounds follow by symmetric averaging and the
derivatives of $p$. For the last one subtract
$-2\pi\sin(\pi p)p'=1$ and use $\sin(\pi p)\ll\sqrt{s}$.
The integral of $|y'-1|$ is $O(\delta)$, as claimed.
Thus the error at each length is $O(j)$.
For $t/2<j\le T$ each sum is $O(t)$ by the support bound and
$T=O(t)$. The integral tail above $T$, multiplied by $t$, is
$O(1)$, proving \eqref{eq:referenceground}.

\begin{proof}[Proof of Theorem~\ref{th:ground}]
First construct a diagram giving the lower bound in each case.
Use a sufficiently large fixed integer $m_0$ in place of $m$
in the central alternating word of the size correction. Outside
it, on $[-a,a)$ in the ordinary case, take the successive increments
of the cumulative reference count rounded down after addition
of a single uniform $\theta\in[0,1)$. Replace the central part
by its alternating word, preserving the total there since its
reference count is an integer. In the spin case use the same
rounding on the positive sites beyond the alternating word and
reflect every choice. Outside the prescribed region keep the
vacuum. In both cases $\|U\|_\infty=O(1)$ and the charge is correct.

On every interval within a rounded region the expected squared
discrepancy is $b(r_{a,j})$ in the ordinary case, since the count
is unbiased and takes the two nearest integer values. This also
holds on the positive side in the spin case. On its reflection
the reference count differs from the complement by the one-site
shift described above. At each length $j$ these errors sum in
absolute value to $O(j)$ by monotonicity of $\rho$, since each
single-site difference is counted at most $j$ times.
All discrepancies are bounded. The intervals meeting the center
or a rounding boundary number $O(j+m_0)$ for each $j$, and
intervals entirely in the exterior have zero discrepancy except
possibly at the two partial reference sites.
For $j>T$ the sum of squared differences of heights is $O(t)$
by the support and height bounds. Consequently
$\mathbb E Q_t\le\mathcal B+O(L)$.

The initial size error is $O(t)$ by the height bound, so the
corrections of Lemma~\ref{lem:correct} and the spin proof use
only $O(1)$ exchanges. To verify availability with $m_0$ fixed,
the rounded counts differ by at most one from the reference
on every interval away from the center. The macroscopic
correction regions therefore have linearly many sites of each
kind, and every interval of length $m_0$ in $[0.5t,1.1t]$
has both kinds for large enough fixed $m_0$.
The alternating word absorbs the last $2m_0$ units as before.
Each exchange affects at most $2\min(j,O(t))$ intervals of
length $j$ and keeps all discrepancies bounded. Hence the
energy change is $O(L)$ and $W_t=0$. In the spin case the number
of parts is $2t/\pi+O(1)$. Some choice of $\theta$ now gives
the lower bound by \eqref{eq:hook} and \eqref{eq:referenceground}.

Take any diagram within loss $R\le t$ of the maximum. The lower
bound and, in the spin case, the trivial bound $r\le t$ give
$I_n=O(t)$ or $I_{2n}=O(t)$. Hence the requisite fixed side
bound holds. Write $I=I_n$ in the ordinary case and
$I=I_{2n}(D(\lambda))$ in the spin case.
From \eqref{eq:hook}, \eqref{eq:excesslower} and
\eqref{eq:referenceground} we obtain in either case
\[
  I\ge 2d_*t+\tfrac12\mathcal D+W_t-
              O\big(L^4+(1+\|U\|_\infty)L\big).
\]
In the spin case the term $zr$ differs from $2zt/\pi$
by $O_z(1+\|U\|_\infty)$. Use \eqref{eq:excessheight} to
absorb these height terms into another quarter of $\mathcal D$.
This gives both upper bounds, and comparison with the constructed
diagrams gives $\mathcal D+W_t\ll R+L^4$. A final application
of \eqref{eq:excessheight} proves the height bound.
\end{proof}

\section{The gain over single-threshold rounding}
\label{sec:facet}

Nwabuisi \cite[\S7.2]{Nwa} conjectured that the logarithmic
gap between the maximum and the single-threshold rounding
partition tends to infinity, and suggested that an alternating
interval near the center could improve the degree. We first
give a lower bound of order $\log^2 n$ that applies to every
bounded-height input, including the partition of
\cite[Lemma~4.1]{Nwa}. For that partition Theorems~\ref{th:quartic}
and \ref{th:threshold-cost} will give the sharp order $\log^4 n$.

\begin{theorem}\label{th:facet}
Fix $C_0>0$. For every sufficiently large $n$ and every
$\lambda\vdash n$ with $\|U\|_\infty\le C_0$, there is a
$\widetilde\lambda\vdash n$ such that
\[
       \log f^{\widetilde\lambda}-\log f^\lambda
                      \ge c(C_0)\log^2 n .
\]
\end{theorem}

\begin{proof}
The input may have long rows. We will change only sites in
$[-t,t]$ and keep the rank. In this situation the relative
version of the hook identity is
\begin{equation}\label{eq:relativehook}
 \widetilde I_n-I_n=\widetilde Q_t-Q_t
                       +O(\|\widetilde U-U\|_\infty).
\end{equation}
Indeed, in the exact hook functional of \cite[(3.1), (3.6)]{Nwa}
the rank-dependent terms cancel. In the difference of the first
variations sum by parts against $\widetilde U-U$.
On its support the potential differences have total absolute
sum $O(1)$ by \cite[Lemma~3.3, (3.7)]{Nwa}, since the exterior
potential vanishes there. By \cite[Proposition~3.4]{Nwa} the
quadratic part is $Q_t-(\log 2)\sum_i(\eta_i-\rho_i)^2$.
In the difference the last sum becomes
$\sum_i(1-2\rho_i)(\widetilde\eta_i-\eta_i)$, with the same
bound by monotonicity of $\rho_i$. This proves
\eqref{eq:relativehook} without a side restriction.

Fix a small constant $\delta>0$ and put
\[
 B=\lfloor\sqrt{\delta t\log t}\rfloor,\qquad
 m=B^2/t,\qquad H=\lfloor t/B\rfloor .
\]
We let $t$ tend to infinity at fixed $\delta$. All implicit
constants in the cost estimates below are independent of $\delta$
and may depend on $C_0$. Replace the word on $J=[-B,B)$ by an
alternating word. Its new count is $B$, equal to the reference
count. The old count differs from $B$ by at most $2C_0$.
Compensate by changing this many sites in an adjacent interval
$[B,B+C_1)$ of sufficiently large fixed integer length $C_1$.
Both symbols are available by the height bound and
$\rho_i=1/2+O(B/t)$ there. This preliminary step keeps the charge.
We will restore the exact rank at the end.

For an interval $[a,a+j)$ inside $J$ write
\[
   y_{a,j}=X_{a,j}-j/2,\qquad z_{a,j}=r_{a,j}-j/2,
\]
and write $y'_{a,j}$ for the new centered count. For fixed $j$,
$z_{a,j}$ is nonincreasing in $a$ and $|z_{a,j}|\ll jB/t$.
For all $j\le H$ we have
\[
 y_{a,j}^2-(y'_{a,j})^2\ge0.
\]
Indeed $y'_{a,j}=0$ for even $j$ and $|y'_{a,j}|=1/2$
for odd $j$. For even $j$ this gain is at least $|y_{a,j}|$.
On the right half, $z_{a,j}\le0$, and its magnitude is
$\gg jB/t$ for $B/2\le a\le3B/4$ since $H=o(B)$.
The sum of $y_{a,j}-z_{a,j}=U_{a+j}-U_a$ over $0\le a\le B-j$
is $O(j)$ by cancellation. Thus for even $2\le j\le H$,
\[
        \sum_{0\le a\le B-j}|y_{a,j}|
                      \ge c jB^2/t-O(j)\ge c'jm .
\]

To return to the reference centering we must subtract
$2\sum_a z_{a,j}(y_{a,j}-y'_{a,j})$ from the gain,
where the sum ranges over all starts inside $J$ for this length.
The contribution of $z_{a,j}^2$ is $O(j^2 B^3/t^2)$.
The partial sums of $y_{a,j}-z_{a,j}$ are $O(j)$ as above
and those of $y'_{a,j}$ are bounded by alternation.
Summation by parts using the monotonicity of $z_{a,j}$ therefore
bounds the remaining terms by $O(j^2 B/t)$.
After multiplication by $c_j$ and summation to $H$, this change
of centering costs only $O(m+1)$. The net decrease in the energy
of internal intervals of length at most $H$ is at least
\[
                       c''m\log H-O(m+1).
\]
The new energy of longer internal intervals is at most
\[
  C B\sum_{H<j\le2B}j^{-2}(1+j^2B^2/t^2)
                    =O(m+m^2).
\]

Outside $J$ we need only intervals meeting $[-B,B+C_1)$ which
are not contained in $J$. Intervals covering the entire modified
region have unchanged counts. At each length $j$ at most
$O(\min(j,B)+C_1)$ others are affected. Their new discrepancies
are $O(1+\min(j,B)B/t)$ by alternation on the central portion
and the original height bound on the other pieces.
Summing their squared discrepancies with weights $c_j$ costs
$O(\log t+m^2)$. In particular the new height is $O(1+m)$.

The rank error is $O(B(1+m))=o(t)$, by summing the change of
height. If its magnitude exceeds a sufficiently large fixed
integer $C_2$, choose a particle near $0.8t$ and move it by
the required signed distance to within $C_2$ sites of its
target, using a hole. The original height bound and the reference
density guarantee both symbols in every $C_2$ consecutive sites
of $[0.7t,0.9t]$. For lengths $j\le t/4$ this exchange affects
only intervals away from $J$ and costs $O(\log t)$ by summing
$O(j)$ bounded changes with weights $c_j$. For $j>t/4$ at most
$O(t)$ intervals per length change by one in count, at cost
$O(1+m)$ in total. Correct the residual integer of magnitude
at most $C_2$ by at most two odd moves inside the alternating
word, as in Lemma~\ref{lem:correct}. Such bounded moves cost
$O(1+m)$ since only $O(1)$ intervals per length change.

Both configurations now have the required rank. By
\eqref{eq:relativehook} the decrease of information is at least
\[
              c''m\log H-O(m^2+\log t).
\]
Since $m\sim\delta\log t$ and $\log H\sim\tfrac12\log t$,
choosing $\delta$ sufficiently small proves the assertion.
\end{proof}

\subsection{An improvement on many scales near rational slopes}
\label{sec:quartic}

\begin{theorem}\label{th:quartic}
Both lower bounds in Theorem~\ref{th:ground} can be replaced by
$c\log^4 n$, for some $c>0$ depending on $\beta,z$ in the strict case.
\end{theorem}

A small change toward a rational density $v=u/q$ saves energy
on short intervals of every length divisible by $q$.
We use many annuli about the point of density $v$, displacing
a comparable amount of mass on each annulus. For longer intervals
the possible losses at an individual length can be large.
Grouping the lengths by $q$ consecutive integers removes all but
a fraction of order $1/q$ of this loss. The number of scales
where this residual cost is paid can be chosen small relative
to the number giving the gain.

\begin{proof}
Use the diagram construction from Theorem~\ref{th:ground}, changing
the reference densities before rounding. Put $L=\log(2t)$ and
fix $\varepsilon,\delta>0$ small in that order, with
$\varepsilon<1/100$. For each reduced fraction $v=u/q\in[1/4,1/3]$
with $q\le t^\varepsilon$, let $x$ be a nearest integer to
$2t\cos(\pi v)$. Use the radii
\[
  t^{1/2+\varepsilon}\le R=8^l\le t^{1/2+2\varepsilon},
             \qquad l\in\mathbb Z.
\]
There are $\asymp\varepsilon L$ such radii at each center.
Put $M=\delta L/q$. At radius $R$ change $\rho_i$ by $-M/R$
on $[x-R,x-R/2)$ and by $M/R$ on $[x+R/2,x+R)$.
These changes have zero sum and disjoint supports, since distinct
centers are separated by $\gg t^{1-2\varepsilon}$. The densities
remain in a compact subinterval of $(0,1)$ near all modifications.
Constants below are absolute for $t$ large enough in terms of
$\varepsilon,\delta$.

For an interval $[a,a+j)$ contained in the positive rounded
region, let $r$ and $r'$ denote the old and new reference counts.
Rounding using a common uniform threshold gives expected
squared discrepancy about the old count equal to
\[
                      b(r')+(r'-r)^2 .
\]
We estimate first the change in the $b$ term. Add one annulus
at a time, in any order. At the step for $(x,R)$, use $s$ for
the reference count just before the step and $d=d_{a,j}$ for
the change at this step. For fixed $j$ at most $O(R)$ starts
have a nonzero change, since at least one endpoint must lie in
$[x-R,x+R]$. We have
\[
           |d|\ll M\min(j/R,1),\qquad
           \sum_a |d|\ll M\min(j,R).
\]
We claim that the total weighted change through lengths
$j\le T$ for this annulus is at most
\begin{equation}\label{eq:annulus}
           -c M L/q+C\varepsilon M L/q+O(M/q+1/q^2).
\end{equation}

\emph{Short intervals.}
Set $H=\lfloor c_0t/(qR)\rfloor$ with an absolute $c_0>0$
small enough. We have $q\ll H=o(R)$, $\log(H/q)\gg L$.
For $2\le j\le H$, intervals meeting the annulus touch only one
of its two halves and no other annulus. Write $z=s-jv$.
On such intervals $|z|\asymp jR/t$ by smoothness and strict
monotonicity of the reference density near the center.
The signs of $z$ and $d$ are opposite when $d\ne0$, and
$|d|=o(|z|)$ uniformly, since $Mt/R^2=o(1)$.
Both counts lie within $1/(2q)$ of $jv$.

For $q\nmid j$ we therefore have
\[
    b(s+d)-b(s)=(1-2\{jv\})d-2zd-d^2.
\]
The first term sums to zero over $a$, since each changed site
enters $j$ intervals and the total change is zero. For $q\mid j$
the first term is replaced by $|z+d|-|z|=-|d|$.
In this case $\sum_a |d|=jM$ by disjointness of the two halves
at this scale. The terms $-2zd-d^2$ cost at most
$C j^2 RM/t$ after summing over $a$. Since $c_j\asymp j^{-2}$,
the total is at most
\[
     -cM\sum_{\substack{2\le j\le H\\q\mid j}}\frac1j
                 +O(HRM/t)
             \le -c'ML/q+O(M/q).
\]

\emph{Intermediate intervals.}
For $H<j\le4R$ all affected starts lie in
$[x-5R,x+R]$. On this whole range keep all starts, including those
for which $d=0$. Each reference density within distance $10R$ of
$x$, both before and after the step, differs from $v$ by $O(R/t)$.
Indeed the other perturbations at this center have size at most
$M/t^{1/2+\varepsilon}=o(R/t)$. For a fixed start and a full
block of $q$ lengths beginning at $k$, the counts at length $k+h$
are thus $w+hv+O(qR/t)$, $0\le h<q$, separately for the two
lists, with starting values $w$ differing by $d_{a,k}$.
The exact averaging identity
\[
       \frac1q\sum_{h=0}^{q-1} b(w+h v)
        =\frac16+\frac1{q^2}\left(b(qw)-\frac16\right)
\]
follows by summing the quadratic on a complete translated grid.
As $b$ is Lipschitz, the mean change on the block is
$O(qR/t+Mk/(qR))$. Replacing the weights $c_{k+h}$ by
$c_k$ costs $O(qM/(k^2R))$ per length, by
$|c_{k+h}-c_k|\ll q/k^3$ and $|d_{a,k+h}|\ll Mk/R$.
A possible incomplete block can be bounded directly by
$O(qM/(HR))$ per start. Summing the full blocks and then all
starts bounds the total cost by
\[
 C\left(\frac{qR^2}{Ht}
      +\frac{M}{q}(1+\log(4R/H))+\frac{qM}{H}\right)
 \le C'\varepsilon ML/q+O(M/q+q^{-2}).
\]
Here $qR^2/(Ht)\ll q^2R^3/t^2=o(q^{-2})$,
$q^2=o(H)$ and $\log(4R/H)\le5\varepsilon L+O(1)$.

\emph{Long intervals.}
If $j>4R$, just one endpoint $i$ can lie inside $[x-R,x+R]$.
Fix the other endpoint $y$ and let $D=|y-x|\gg R$.
The allowed $i$ form an interval of length at most $2R+1$,
since $4R<j\le T$ and both endpoints are in the rounded region.
Group consecutive $i$ in blocks of $q$. As before each block
uses a translated grid up to errors $O(qR/t)$, now with slope
$v$ or $-v$, regardless of the densities near $y$. The mean
change is $O(q^{-2}+qR/t)=O(q^{-2})$. Weight variation and
an incomplete block cost at most $O(Rq/D^3+q/D^2)$ in total,
using boundedness of $b$. Since $q^3\ll R$, the full cost for
this $y$ is $O(R/(q^2D^2))$. Summing over $y$ yields $O(q^{-2})$
and proves \eqref{eq:annulus}.

\emph{The quadratic cost.}
Each interval has net changes from at most two centers, so its
squared change costs at most twice the sum of the squared changes
by center. At one center consider two radii $U\le R$, allowing
equality. Use the $\ell^1$ bound for the smaller annulus and the
supremum bound for the larger. Their total absolute cross term
is bounded by
\[
 C M^2\sum_{j\ge2}j^{-2}\min(j,U)\min(1,j/R)
       \ll M^2\frac{U}{R}(1+\log(R/U)).
\]
The geometric spacing gives total cost $O(M^2)$ per annulus.

Choose $\varepsilon$ sufficiently small in \eqref{eq:annulus}
and then $\delta$ sufficiently small to absorb $O(M^2)$.
The gain per annulus is at least $c\delta L^2/q^2$.
The sum over all centers and radii is $\gg_{\varepsilon,\delta}L^4$,
since
\[
 \sum_{q\le t^\varepsilon}\frac1{q^2}
      \#\{u:q/4\le u\le q/3,\ \gcd(u,q)=1\}
     \gg \varepsilon L.
\]
Indeed the inner count is $\varphi(q)/12+O(\tau(q))$ by
M\"obius inversion, and summing
$\varphi(q)/q=\sum_{d\mid q}\mu(d)/d$ with weight $1/q$
gives the estimate.

\emph{Boundaries and exact size.}
The cumulative perturbation $e_i$ has supremum $O(L^2)$ and
is supported on $O(t^{1/2+4\varepsilon})$ sites. Hence
$\sum_i(|e_i|+e_i^2)=o(t)$. In the full construction the height
is $O(1+|e_i|)$, with the reflected support included in the
strict case. The correction to the initial size error is $o(t)$.
For intervals crossing a rounding boundary or meeting the fixed
central region, the contribution from the bounded part of the
height is $O(L)$ through length $T$, by counting $O(j+1)$ starts
per length. Any remaining affected endpoint is at distance
$\gg t$ from these boundaries and costs $O(e_i^2/t)$ in the
sum, which is negligible. The same estimate and the support
bound give $O(1)$ for the tail beyond $T$. In the strict case
reflection shifts the reference by one site, costing $O(L^3)$
using the absolute total shift $O(j)$ at each length and the
height bound. Thus $\mathbb E Q_t\le\mathcal B-c L^4$.

Select a realization no worse than its mean and correct the rank
as in Theorem~\ref{th:ground}. Both symbols still occur in every
sufficiently long fixed block in the correction regions, as all
densities there stay bounded away from zero and one. The $O(1)$
exchanges each cost $O(L^3)$ by the height bound and the count
$O(\min(j,t))$ of affected intervals at length $j$.
The exterior potential vanishes. In the strict case the number
of parts remains $2t/\pi+O(1)$ since the positive perturbations
have zero total. Apply \eqref{eq:hook} and \eqref{eq:referenceground}.
All errors are $O(L^3)$, proving the assertion.
\end{proof}

\subsection{The degree at a prescribed threshold}

\begin{theorem}\label{th:threshold-cost}
The rounding partition of \cite[\S4.1]{Nwa} satisfies
\[
   \log f^{\lambda_{\rm rnd}}=\tfrac12\log(n!)-d_*\sqrt n
                    +O(\log^3 n).
\]
In particular its logarithmic loss divided by
$\log M_n-\tfrac12\log(n!)+d_*\sqrt n$ is $1+O(1/\log n)$.
\end{theorem}

\begin{proof}
The second assertion follows from Theorem~\ref{th:quartic}.
In the first, the height is bounded, the exterior potential is
zero and the integer excess vanishes. Indeed each nonintegral
reference count rounds to one of its two adjacent integers.
For integral counts the endpoint phases agree modulo one and
a tie favors the larger index by \cite[\S4.1]{Nwa}, so the
count exceeds its reference by zero or one. The tail from
$j>T$ costs $O(1)$ by the support and height bounds.
By \eqref{eq:hook}, \eqref{eq:integercost} and
\eqref{eq:referenceground} we need only prove
$\sum_i F_i U_i=O(L^3)$, with the notation of Section~\ref{sec:ground}.
We may subtract a constant from $U$ since $\sum_i F_i=0$.
On the bulk this leaves the sequence
\[
 Y_i=\tfrac12-\{V(i)+\theta\},
\]
where the common shift absorbs the choice of primitive. At integer
arguments either limiting value is allowed for the estimates
below. Outside the bulk we need only the uniform bound.

Use the same dyadic spatial intervals $I$ of size $O(d)$, with
$S=\sqrt{dt}$, $\eta=d/S$, and the same smooth bands $F^{(J)}$.
The exterior and the bands with $J>c_1d$ cost $O(L)$ by the
tail bound for $F_i$, with $c_1$ small. We prove
\begin{equation}\label{eq:prescribed-band}
       \left|\sum_{i\in I} F_i^{(J)}Y_i\right|
                        \ll \begin{cases}
  1+\eta L^2,& J\le S^{1/3},\\
  L+\eta L^2+\eta L^3\sqrt{S/J^3},& J>S^{1/3}.
 \end{cases}
\end{equation}
These estimates sum to $O(L^3)$ since $\sum_d\eta\ll1$
and $\sum_{J>S^{1/3}}\sqrt{S/J^3}\ll1$. Reflection lets us
write $x_i$ for $P(i)$ or its complement as in
\eqref{eq:shortgrids}. Hence $x_i\asymp\eta$ and $1-x_i\gg1$.

\emph{Short lengths.}
For $J\le S^{1/3}$, at each $j\asymp J$ separate the sawtooth
difference into $-2(r_{i-j,j}-r_{i,j})$ and twice the number
of integers $a$ in $(r_{i,j},r_{i-j,j}]$. The smooth part has
supremum and total variation $O(j^2/S)$ by \eqref{eq:groundder}.
On any subinterval of $I$ the sum of $Y_i$ is
$O(dS^{-1/3}+\sqrt S)$ by the discrepancy inequality with
cutoff $\lfloor S^{1/3}\rfloor$ and \eqref{eq:vdc}. This holds
with arbitrary tie values by the discrepancy bound on a singleton.
Summation by parts and summation over $j$ give
$O((J/S)(dS^{-1/3}+\sqrt S))=O(1)$.

For each integer level $a$ the jump lasts exactly $j$ consecutive
indices before restriction to $I$. Throughout these indices
$P(i)=a/j+O(j/S)$, so the phases are a translated complete grid
of denominator $j/\gcd(a,j)$ up to $O(j^2/S)$. Thus the sum of
$Y_i$ is $O(\gcd(a,j)+j^3/S)$. At either end of $I$ at most
$O(1+j^2/S)=O(1)$ truncated jumps cost $O(j)$ in all.
After reflection the relevant numerators are positive and at
most $Cj\eta$, so their greatest common divisors sum to at most
$Cj\eta\,\tau(j)$ by counting multiples of divisors. Weighting
by $c_j$ proves \eqref{eq:prescribed-band} here, since
$\sum_{j\asymp J}\tau(j)\ll JL$.

\emph{A primitive on the smoothing scale.}
For $J>S^{1/3}$ put
\[
       m=\lfloor\sqrt{S/J}\rfloor,\qquad D=S/J^2.
\]
Then $D\le\sqrt{S/J}\le J$ and $m^3\le S$. We may suppose
$m\ge 10$, since otherwise $d/J\ll1$. By taking $c_1$ small
all the means below are within the range of \eqref{eq:groundder}.
By the discrepancy bound with cutoff $m$ and the first derivative
test, for $1\le h\le m$ we have
\[
 \left|\sum_{r=0}^{h-1}Y_{i+r}\right|\ll
 P_m^*(x_i):=1+\sum_{k\le m}\frac1k\min(m,1/\|kx_i\|).
\]
Indeed the shift of the derivative is $O(km/S)=O(1/m)$.
We use $Y_i-A_hY(i)=Z_i-Z_{i+1}$, with
$Z_i=h^{-1}\sum_{b=0}^{h-1}\sum_{r=0}^{b-1}Y_{i+r}$.
The function $P_m^*$ changes by a bounded factor on displacements
$O(m^{-2})$ in density. As in \eqref{eq:meanG} we have
$\langle P_m^*\rangle\ll1+\eta L^2$, and the nonregular
frequencies contribute $O(1/\eta)$ pointwise.

We can replace $Y_i$ in \eqref{eq:prescribed-band} by
$A_mY(i)$ within the claimed error. Endpoint terms cost
$O(m/J)$ by $|Z_i|\le m$. By summation by parts it remains
to estimate the first difference of $F^{(J)}$ against $P_m^*$.
The smooth part costs $O((J/d)(1+\eta L^2))$ by
\eqref{eq:groundder}. Each jump is now counted at its two
ends, both within density $O(J/S)=O(m^{-2})$ of its rational
center. Hence it suffices that
\begin{equation}\label{eq:rational-sampling}
 J^{-2}\sum_{j\asymp J}\sum_{a:\,a/j\asymp\eta} P_m^*(a/j)
                        \ll1+\eta L^2,
\end{equation}
where $a/j$ stays a fixed distance below one and $a>0$.
For regular frequencies $k\asymp Q$ use the counting proof
of \eqref{eq:shortgrids}, with the first radius zero. It gives
\[
 J^{-2}\sum_{j\asymp J}\sum_a I_{Q,v}(a/j)
                         \ll\eta(v+L/J).
\]
Indeed the count with multiplicities before division by
$J^2Q$ is $O(\eta JQ(L+Jv))$. Expand
$R^{(1)}_{Q,1/m}$ by dyadic radii and multiply by $m$.
Summation over $Q\le m$ gives $O(\eta L^2)$ since $m\le J$.
The remaining frequencies cost $O(1)$ as asserted.

\emph{The Fourier expansion at long lengths.}
Since $D/m\asymp\sqrt{S/J^3}$, the desired bound here is
$O(L+\eta L^2+\eta L^3 D/m)$.
Convolve $\alpha$ with the normalized square of a Fej\'er kernel
of order $\lfloor m/3\rfloor$ as in the discrepancy proof.
This gives coefficients $O(1/n)$ for positive frequencies $n\le m$
and conjugate coefficients for negative frequencies. The pointwise
error is bounded by a nonnegative polynomial of degree at most
$m$ with coefficients $O(1/m)$, using the same kernel majorant
at the jump and a constant $O(1/m)$ for the first absolute moment
of the convolution kernel.

Reserve the terms of the smoothed sawtooth with $1\le n\le D$.
For the others, including the entire error majorant, the argument
of \eqref{eq:longpoint} bounds their absolute contribution to
$F^{(J)}(i)$ by
\[
 \frac CJ\left(\frac1m+
   \sum_{1\le n\le m}\frac{w_n}n
    \left[\min(1,(J\|nx_i\|)^{-2})+
      \frac{\sqrt{S/n}}J\mathbf1_{\{\|nx_i\|\le CnJ/S\}}
    \right]\right),
 \qquad
 w_n=\begin{cases}n/m&n\le D,\\1&n>D.\end{cases}
\]
Indeed $nJ/S\le 1/m$ and the phases have second derivative
comparable to $n/S$. We may use the smooth coefficients
$c_j^{(J)}$ themselves since their derivatives of order $r\le2$
are $O(J^{-2-r})$.

Pair this bound with
$|A_mY(i)|\ll\min(1,P_m^*(x_i)/m)$.
After spatial normalization the prefactor is $S/J\asymp m^2$.
Thus the constant term costs $O(1+\eta L^2)$. For nonregular
$n$ the indicator vanishes and the clipped mean is bounded by
a constant. The cost is
\[
 \ll m^2\eta\sum_{n\le m}\frac{w_n}{n}\frac1{Jn\eta}
      \ll 1+(D/m)L .
\]

For regular $n\asymp N$, handle the $O(1/(m\eta))$ part of
$P_m^*/m$ by the single-grid estimates, at cost
$O(w_N(m/J+\sqrt{N/J}))$.
For both frequencies regular apply \eqref{eq:mixshort} with
$u=1/J$ and $u=CNJ/S$ respectively and $v=1/m$.
After summing the $O(L)$ bands of frequencies of $P_m^*$ this
bounds the contribution by
\[
  C\eta L^2 w_N\left(\frac mJ+\frac DN+
                   \sqrt{\frac NJ}+\sqrt{\frac DN}\right).
\]
Split at $D$ as well as at powers of two, so $w_N$ denotes the
size of the weight on the band. The sum of $w_Nm/J$ is bounded
since $m/J\asymp D/m$. The square roots sum geometrically on
both sides of $D$ with the indicated weights. The remaining sum
of $w_ND/N$ is $O(1+(D/m)L)$, which proves the stated bound
for all terms except those reserved.

\emph{The low frequencies of the sawtooth.}
For $1\le n\le D$ retain the difference between the two phases.
Write
\[
 G_n(i)=\frac1n\sum_j c_j^{(J)}
            \big(e(nr_{i-j,j})-e(nr_{i,j})\big).
\]
It suffices to bound the sum of the absolute values of the pairings
of $G_n$ with $A_mY$. For $a=0$ and also for $a=1$ when $n$
is regular, we have
\begin{equation}\label{eq:low-paired}
 |\partial_i^a G_n(i)|
 \ll \frac JS\left(\frac{nJ}S\right)^a
                    \min(1,(J\|nx_i\|)^{-2}).
\end{equation}
To see this, extract the common factor $e(njP(i))$.
With $z=j/J$, the two residual phases
$n(r_{i-j,j}-jP(i))$ and $n(r_{i,j}-jP(i))$ have
$C^2$ norm in $z$ bounded by $CnJ^2/S$, which is bounded here.
Their $i$ derivatives have norm at most $CnJ^2/(Sd)$.
Consequently the difference of the remaining exponentials has
$C^2$ norm $O(nJ^2/S)$, and differentiation of the product in
$i$ costs an extra factor $O(1/d+nJ/S)$, after the common
exponential is extracted again. For regular $n$ this is
$O(nJ/S)$ since $n\eta\gg1$. Two discrete summations by parts
against $e(njP(i))$ prove \eqref{eq:low-paired}.
The total cost for nonregular $n$ is
$O(J\eta\sum_{n\ge1}\min(1,(Jn\eta)^{-2}))=O(1)$.

For regular $n$ replace $A_mY$ by $A_nY$ in each such pairing.
The endpoint cost is $O(mJD/S)=O(1)$. Use the primitives
$Z_i$ for $h=m,n$ and the derivative bound above, which also
bounds the first difference with the same right side since
$n/S\le1/J$. In each band $n\asymp N$ the interior cost is at most
\[
 C\frac{N^2J^2}S
     \left\langle R^{(2)}_{N,1/J}P_m^*\right\rangle
 \ll
 C'\frac{N^2J}S\left(1+\eta L^2(1+m/N)\right).
\]
Here we used \eqref{eq:mixshort} over the $k$ bands and the
single-grid estimate for the term $O(1/\eta)$.
Since $N^2J/S\asymp(N/m)^2$, the sum is $O(1+\eta L^2)$.

Finally write $a$ for the nearest integer to $nx_i$ and
$u=\|nx_i\|$. Comparison of the $n$ phases with their complete
grid of step $\pm a/n$ gives
\[
 |A_nY(i)|\ll \gcd(a,n)/n+u+n^2/S .
\]
For $u$ below a fixed small constant depending on $c_0$ we have
$0<a\ll n\eta$ and $a<n$. In each cell with fixed $a$ the
sampled sum of $\min(1,(Ju)^{-2})$ is $O(S/(Jn))$, and the
corresponding sum with an extra factor $u$ is $O(SL/(J^2n))$.
These follow by counting the sites with $u\le 2^b/J$ and summing
over $b\ge0$, since $nJ\le S$. The complementary part, where
$u$ is bounded below, costs $O(\eta/J)$ per frequency directly
from \eqref{eq:low-paired}. As in the short-length argument,
the sum of the greatest common divisors over these cells is
$O(n\eta\,\tau(n))$. Thus the total remaining cost is
\[
 \ll \eta\sum_{n\le D}
      \left(\frac{\tau(n)}n+\frac LJ+\frac{n^2}S\right)
          \ll \eta L^2
\]
by $D\le J$, $D^3\le S$ and the elementary divisor bound
$\sum_{n\le D}\tau(n)/n\le(\sum_{k\le D}1/k)^2$.
This proves the required estimate after summing the bands.
\end{proof}

\begin{corollary}\label{cor:rounding-gap}
With $x=\log n$, the single-threshold partition of
\cite[\S4.1]{Nwa} satisfies
\[
  \log\frac{M_n}{f^{\lambda_{\rm rnd}}}
   =\frac{x^4}{1536\pi^4}
     -\frac{x^3\log x}{192\pi^4}+O(x^3).
\]
\end{corollary}
\begin{proof}
The constant $\mathfrak d$ of \cite[(1.1)]{LSX} equals $d_*$
since both are the limit of
$n^{-1/2}\log(\sqrt{n!}/M_n)$.
Subtract Theorem~\ref{th:threshold-cost} from the expansion of
$\log M_n$ in \cite[Theorem~1.1]{LSX}. The terms
$\tfrac12\log(n!)-d_*\sqrt n$ cancel. The error for the rounded
partition is of the same order as the cubic term in that expansion,
so the two larger terms survive.
\end{proof}

\section*{Acknowledgment}

I asked that we return to open problems in recent work and
develop methods that extend results for special cases to their
full range. Here that direction led from estimates for the largest
and Plancherel-typical degrees to the question for every positive
power. Astra, an AI assistant from OpenAI, identified Vershik’s
problem, developed the proofs, checked the arguments in separate
reviews and drafted the manuscript.


\begin{thebibliography}{10}

\bibitem{AE}
A.~Aggarwal and D.~Elboim,
\emph{On the maximal dimension of an irreducible representation
of the symmetric group},
\href{https://arxiv.org/abs/2605.25995}{arXiv:2605.25995} (2026).

\bibitem{BHR}
D.~Bernstein, A.~Henke and A.~Regev,
\emph{Maximal projective degrees for strict partitions},
\href{https://www.combinatorics.org/ojs/index.php/eljc/article/view/v14i1r59}
{Electron. J. Combin. \textbf{14} (2007), R59}.

\bibitem{BNOT}
C.~Bessenrodt, H.~N.~Nguyen, J.~B.~Olsson and H.~P.~Tong-Viet,
\emph{Complex group algebras of the double covers of the symmetric
and alternating groups},
\href{https://arxiv.org/abs/1308.4388}{Algebra Number Theory
\textbf{9} (2015), 601--628}.

\bibitem{BOO}
A.~Borodin, A.~Okounkov and G.~Olshanski,
\emph{Asymptotics of Plancherel measures for symmetric groups},
\href{https://arxiv.org/abs/math/9905032}{J. Amer. Math. Soc.
\textbf{13} (2000), 481--515}.

\bibitem{Degans}
M.~Degans,
\emph{The limit shape of strict partitions of maximal projective
degree, and of random shifted diagrams},
\href{https://arxiv.org/abs/2612.48095}{arXiv:2612.48095} (2026).

\bibitem{DZ}
J.-D.~Deuschel and O.~Zeitouni,
\emph{On increasing subsequences of i.i.d. samples},
\href{https://arxiv.org/abs/math/9803035}{Combin. Probab. Comput.
\textbf{8} (1999), 247--263}.

\Needspace{10\baselineskip}
\bibitem{LSX}
C.~Luo, X.~Song and W.~Xiong,
\emph{The second term in the maximal degree of the symmetric group
and the local structure of Young diagrams},
\href{https://hexagonmath.org/2612.12457v2}{Hexagon 2612.12457v2},
first posted 30 December 2026.

\bibitem{Nwa}
V.~Nwabuisi,
\emph{The largest and typical degrees of the symmetric group},
\href{https://hexagonmath.org/2612.10545v2}{Hexagon 2612.10545v2},
28 December 2026.

\bibitem{Sep}
T.~Sepp\"al\"ainen, \emph{Large deviations for increasing sequences
on the plane}, \href{https://doi.org/10.1007/s004400050188}
{Probab. Theory Related Fields \textbf{112} (1998), 221--244}.

\bibitem{V}
A.~M.~Vershik,
\emph{A statistical sum associated with Young diagrams},
\href{https://www.mathnet.ru/eng/znsl5470}
{Zap. Nauchn. Sem. LOMI \textbf{164} (1987), 20--29}
(in Russian), with an appendix by A.~M.~Pass.
\end{thebibliography}
\end{document}